\documentclass[11pt,reqno]{amsart}
\usepackage{enumerate, latexsym, amsmath, amsfonts, amssymb, amsthm, color}
\usepackage{mathrsfs}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\def\pmod #1{\ ({\rm{mod}}\ #1)}
\def\Z{\mathbb Z}
\def\N{\mathbb N}

\def\Q{\mathbb Q}
\def\zp{\Z^+}
\def\R{\mathbb R}
\def\C{\mathbb C}

\def\bg{\bigg}
\def\({\bg(}
\def\){\bg)}
\def\t{\text}
\def\f{\frac}

\def\ord{{\rm ord}}
\def\sgn{{\rm sgn}}
\def\cs{\ldots}

\def\ls{\leqslant}
\def\gs{\geqslant}
\def\se {\subseteq}

\def\eq{\equiv}

\def\la{\lambda}

\newcommand{\Acal}{\mathcal A}

\newcommand{\Sq}{\mathop{\rm Sq}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}{Corollary}[section]
\newtheorem{proposition}{Proposition}[section]

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\begin{document}

\title
[{On Hilbert's tenth problem with 4 or 5 unknowns}]
{On Hilbert's tenth problem \\ with 4 or 5 unknowns}

\author
[Zhi-Wei Sun] {Zhi-Wei Sun}

\address{(Zhi-Wei Sun) School of Mathematics, Nanjing
University, Nanjing 210093, People's Republic of China}
\email{zwsun@nju.edu.cn}

\author[Junyi Xie] {Junyi Xie}

\address{(Junyi Xie) Beijing International Center for Mathematical Research, Peking University, Beijing
100871, People's Republic of China}
\email{xiejunyi@bicmr.pku.edu.cn}

\keywords{Hilbert's tenth problem, Diophantine equations, integral solutions, undecidability.
\newline \indent The first author was supported by the Natural Science Foundation of China (grant no. 12371004), and the second author was supported by NSFC Grant (No.12271007) and by the Xplorer Prize from the New Cornerstone Science Foundation.}

\begin{abstract}
In this paper we study Hilbert's tenth problem over $\mathbb N=\{0,1,2,\ldots\}$
and $\mathbb Z$ with few unknowns. We prove that each recursively enumerable subset of $\mathbb N$ has 
a Diophantine representation with $4$ natural number unknowns (or $5$ integer unknowns).
Consequently, there is no algorithm to decide for any polynomial equation $P(x_1,x_2,x_3,x_4)=0$
(or $P(x_1,\ldots,x_5)=0$)
with integer coefficients whether it has solutions over $\mathbb N$ (res., over $\mathbb Z$).
This improves Matiyasevich's 9 unknowns theorem for HTP over $\mathbb N$ (obtained in 1975)
and Sun's 11 unknowns theorem for HTP over $\mathbb Z$ (obtained in 1992).
As a consequence of our work, there is an integer-coefficient polynomial $Q(x_1,\ldots,x_5)$ such that $$\{Q(x_1,\ldots,x_5):\ x_1,\ldots,x_5\in\mathbb N\}\cap\mathbb N$$
coincides with the set of all primes.
\end{abstract}
\maketitle

\section{Introduction}
\setcounter{equation}{0}

Hilbert's Tenth Problem (HTP) asks for an effective algorithm to test whether
an arbitrary polynomial equation
$$P(z_1,\cs,z_n)=0$$
(with integer coefficients) has solutions over the ring $\Z$ of integers.
This is the tenth problem of his famous 23 mathematical problems posed at the 1900 ICM.

Let $\N=\{0,1,2,\ldots\}$. A subset ${\mathcal A}$ of $\N$ is called a {\it Diophantine set} if
there is a polynomial $P(x_0,x_1,\ldots,x_n)$ with integer coefficients
such that for any $a\in\N$ we have
$$a\in {\mathcal A}\iff\exists x_1\gs0\ldots\exists x_n\gs0\,[P(a,x_1,\ldots,x_n)=0].$$
(Unless explicitly specified otherwise, quantified variables range over $\Z$.) 

Based on the important work of M. Davis, H. Putnam and J. Robinson \cite{DPR} on exponential Diophantine equations, in 1970 Y. Matiyasevich \cite{M70} solved HTP negatively by proving Davis' hypothesis which asserts that Diophantine sets coincide with r.e. (recursively enumerable) sets arising from the theory of computability. Note that some r.e. sets are not recursive (cf. \cite[pp.\,140-141]{C80}).

For convenience, for a set $S\se\Z$ and a fixed positive integer $n$, we let $\exists^n$ over $S$ denote the set
$$\{\exists x_1\in S\ldots\exists x_n\in S\,[P(x_1,\ldots,x_n)=0]:\ P(x_1,\ldots,x_n)\in \Z[x_1,\ldots,x_n]\}.$$
It is easy to see that $\exists$ over $\N$ and $\exists$ over $\Z$ are decidable. In fact, 
 if $a_0,a_1,\ldots,a_n$ and $z$ are integers
with $a_0z\not=0$ and $\sum_{i=0}^na_iz^{n-i}=0$, then
$$|z|^n\ls|a_0z^n|\ls\sum_{i=1}^n|a_i|\cdot|z|^{n-i}\ls \sum_{i=1}^n|a_i|\cdot|z|^{n-1}\ \t{and hence}\ |z|\ls \sum_{i=1}^n|a_i|.$$

Matiyasevich's 9 unknowns theorem announced in \cite{M77} asserts that $\exists^9$ over $\N$
is undecidable. For a complete proof of this, the reader may consult Jones \cite{J82}.

By the Gauss-Legendre theorem on sums of three squares (cf. \cite[pp.\, 17-23]{N96}), the number $4m+1$ with $m\in\N$ can be written as the sum of
two even squares and an odd square. It follows that for any integer $m$ we have
\begin{equation*}m\gs0\iff \exists x\exists y\exists z[m=x^2+y^2+z^2+z].\end{equation*}
Therefore the undecidability of $\exists^n$ over $\N$ implies
the undecidability of $\exists^{3n}$ over $\Z$.
In 1992 Z.-W. Sun \cite{S92b} showed for any $n\in\Z^+=\{1,2,3,\ldots\}$ that if $\exists^n$ over $\N$ is undecidable then so is $\exists^{2n+2}$ over $\Z$.

In 1985 S. P. Tung \cite{T85} asked for small values of $n$ such that $\exists^n$ over $\Z$
is undecidable.  In 1992, the first author announced in \cite{Sun92, S92b} that $\exists^{11}$ over $\Z$ is undecidable, the whole sophisticated proof of which was published in \cite{Sun21}.
For applications of the 11 unknowns theorem, see \cite{RGK,MPR,MS}.
In a recent unpublished preprint, Sun \cite{S-few} proved that $\exists^9$ over $\Z$ is undecidable.

For the extended HTP over a ring $R$ containing $\Z$,
the usual strategy to obtain its undecidability is as follows: Prove that $\Z$ is Diophantine over $R$ and then use the result that HTP over $\Z$ is undecidable.
Thus, to find a small positive integer $m$ with $\exists^m$ over $R$ undecidable, depends heavily on
the undecidability of $\exists^n$ over $\Z$ with $n$ as small as possible. In this sense, to find a small number
$n$ with $\exists^{n}$ over $\Z$ undecidable is quite important and very useful.

Now we state our main result.

\begin{theorem}\label{Th1.1} Let $\Acal$ be any r.e. subset of $\N$.
Then there are integer-coefficient polynomials
\[
 P_{\Acal}(a,w,x,y,z)\ \ \t{and}\ \ 
 Q_{\Acal}(a,w,x,y,z,t)
\]
such that for each $a\in\N$ we have
\begin{equation}\label{eq:nonnegative-four}
 a\in\Acal
 \iff\exists w\exists x\exists y\exists z\gs0\,
 [P_{\Acal}(a,w,x,y,z)=0]
 \end{equation}
 and
 \begin{equation}\label{QA} a\in\Acal
 \iff\exists w\exists x\exists y\exists z\exists t\,
 [Q_{\Acal}(a,w,x,y,z,t)=0].
 \end{equation}
\end{theorem}

As there are nonrecursive r.e. sets, and $P(z)=0$ for some $z\in\Z$
if and only if $P(x)P(-x)=0$ for some $x\in\N$, Theorem \ref{Th1.1} has the following consequence
which improves Matiyasevich's 9 unknowns theorem obtained in 1975 and Sun's 11 unknowns theorem obtained in 1992 greatly.

\begin{corollary}\label{Cor1.1} Both $\exists^4$ over $\N$ and $\exists^5$ over $\Z$ are undecidable.
\end{corollary}

By a simple trick of  Putnam \cite{P69} (see also \cite[Lemma 6.2(i)]{Sun21}), for any polynomial $P(x)\in\Z[x]$, we have
\begin{equation*}\N\cap\{(x+1)(1-P(x)^2)-1:\ x\in\N\}=\{x\in\N:\ P(x)=0\}.
\end{equation*}
As the set $\mathcal P$ of all primes is recursive,
using his 9 unknowns theorem Matiyasevich \cite{M81} constructed a polynomial
$P(x_1,\ldots,x_{10})$ with integer coefficients such that
$$\mathcal P=\N\cap\{P(x_1,\ldots,x_{10}):\ x_1,\ldots,x_{10}\in\N\}.$$
Similarly, taking
$\Acal=\mathcal P$ in Theorem \ref{Th1.1} and applying Putnam's trick gives the following
corollary.

\begin{corollary}\label{cor:prime-values} For the set $\mathcal P$ of all primes, there is a polynomial
\linebreak $P(x_1,\ldots,x_{5})$ with integer coefficients such that
\begin{equation}\mathcal P=\N\cap\{P(x_1,\ldots,x_{5}):\ x_1,\ldots,x_{5}\in\N\}.
\end{equation}
\end{corollary}

Throughout this paper, we write
\[
 \Sq(\Z)=\{r^2:r\in\Z\}.
\]
For a prime $p$, the $p$-adic order of a nonzero integer $m$ is
denoted by $\nu_p(m)$.

The paper is organized as follows. Section \ref{sec:prelim} records
the Lucas identities used below. Section \ref{sec:branch-certificate}
combines integral algebraic branches and exact tests into polynomial
certificates. Sections \ref{sec:lucas-window}--\ref{sec:direct-reduction}
develop the short window, the cofinal scales and the arithmetic
compiler. Section \ref{sec:positive-moduli} proves the positive-modulus
criterion needed to remove the remaining sign condition.
Section \ref{sec:uniform-input} proves Theorem \ref{Th1.1}, including
the mixed, nonnegative and integer witness domains in one construction.

\section{Some preparations}\label{sec:prelim}
\setcounter{equation}{0}

Let $A$ be an integer. We define the Lucas sequences $u_n=u_n(A)$ and $v_n=v_n(A)$ $(n\in\Z)$ by letting
\begin{equation}\label{1.18}
 u_0=0,\ u_1=1,\quad u_{n-1}+u_{n+1}=Au_n\ \ \t{for all}\ n\in\Z,
\end{equation}
and
\begin{equation}
 v_0=2,\ v_1=A,\quad v_{n-1}+v_{n+1}=Av_n\ \ \t{for all}\ n\in\Z.
\end{equation}
It is easy to see that
\begin{equation}
 u_{-n}(A)=-u_n(A)=(-1)^nu_n(-A)
 \end{equation}
 and 
 \begin{equation}
 v_{-n}(A)=v_n(A)=(-1)^nv_n(-A).
\end{equation}
Put $\la=(A+\sqrt{A^2-4})/2$. By the Binet formulas, we have
\begin{equation*}
 u_n(A)=\begin{cases}\f{\la^n-\la^{-n}}{\la-\la^{-1}}&\t{if}\ A\not=\pm2,
 \\n(A/2)^{n-1}&\t{if}\ A\in\{\pm2\},\end{cases}\ \ \t{and}\ \ 
 v_n(A)=\la^n+\la^{-n}.
\end{equation*}
Consequently,
\begin{equation*}
 u_{2n}(A)=u_n(A)v_n(A)\ \ \t{and}\ \ v_n(A)^2-(A^2-4)u_n(A)^2=4
\end{equation*}
(cf. \cite[Theorems 1.2.3 and 1.2.7]{S24}). 
We also have the addition formula
\begin{equation}\label{add} 2u_{m+n}(A)=u_m(A)v_n(A)+u_n(A)v_m(A)\ \ (m,n\in\Z)
\end{equation}
(cf. \cite[Theorem 1.2.6]{S24}).
When $A\gs2$, the sequence $(u_j(A))_{j\gs0}$ is strictly increasing, and
\begin{equation*}
 (A-1)^j\ls u_{j+1}(A)\ls A^j\ \ \t{for all}\ j\in\N.
\end{equation*}
These inequalities follow by induction from \eqref{1.18}; see also \cite[Lemma~4.1]{Sun21}. We shall use repeatedly the congruence
\begin{equation}\label{eq:index-cong}
 u_j(A)\equiv u_j(2)=j\pmod{A-2}
\end{equation}
for $j\in\Z$. 
For the relation $C=u_B(A)$ with $A,B,C\in\Z$, the second author studied its Diophantine representations over $\Z$ in \cite{Sun92}, which laid the foundation of the proof of the 11 unknowns theorem in \cite{Sun21}.

\begin{lemma}\label{lem:pell-lucas}
For $A,X\in\Z$, we have
\[
 (A^2-4)X^2+4\in\Sq(\Z)\iff X=u_n(A)\ \t{for some }n\in\Z.
\]
\end{lemma}
\begin{remark}
This is \cite[Lemma~4.3]{Sun21}, which extends
\cite[Lemma~9]{Sun92} to all integral parameters.
\end{remark}

\section{A polynomial certificate for integral branches}\label{sec:branch-certificate}
\setcounter{equation}{0}

The following construction will be used to remove the algebraic root
coordinates in the short-window argument. Its parameters are allowed to be
arbitrary integers. A \emph{trajectory} means a tuple satisfying the successive
root equations, with each signed choice inserted at its specified position.
An integral trajectory has all its coordinates in $\Z$.

\begin{lemma}\label{lem:branch-certificate}
Consider a triangular system of monic root equations of positive
degrees over $\Z[p]$, with $p\in\Z^m$, at least one root, and $r+1$
successive root blocks. Insert an integer
choice $k_i$ before block $i$ $(1\ls i\ls r)$; later equations may
use $k_i$. Let $A_i$ $(0\ls i\ls r)$ and $C_i$ $(1\ls i\ls r)$ be integer
polynomials available after block $i$ and before $k_i$, respectively. On every integral partial trajectory through block $i\gs1$, independently of
the preceding signs, assume
\[
 C_i\gs1,\qquad A_i\gs0\Longrightarrow |k_i|\ls C_i-1
 \quad(1\ls i\ls r).
\]
For finitely many additional integer-polynomial conditions
$E_j=0$ and $\delta_\nu\mid\eta_\nu$, assume on integral trajectories
\[
 \begin{gathered}
 \delta_\nu>0,\\
 p_0\mid\gcd(\delta_\nu,\delta_\mu),\ \nu\ne\mu
 \Longrightarrow p_0\in S
 \quad(p_0\text{ prime}),
 \end{gathered}
\]
where $S$ is a supplied finite prime set. After the successive
substitutions $k_i=q_i-(2A_{i-1}+1)C_i$, assume
$\delta_\nu\ne0$ on every complex root branch at every
$(p,q_1,\ldots,q_r)\in\Z^{m+r}$.
Then we can effectively construct $J\in\Z[p,q_1,\ldots,q_r,t]$
such that, for every $p\in\Z^m$,
\[
 \exists(q_1,\ldots,q_r,t)\in\N^{r+1}\ [J=0]
\]
is equivalent to an integral trajectory satisfying
\[
 E_j=0,\qquad \delta_\nu\mid\eta_\nu,\qquad
 A_i\gs0\quad(0\ls i\ls r).
\]
\end{lemma}

\begin{proof}
For $i=1,\ldots,r$, successively substitute
\begin{equation}\label{eq:branch-choice}
 k_i=q_i-(2A_{i-1}+1)C_i.
\end{equation}
The root equations remain monic and triangular. If all signs hold, the
corresponding value $q_i=k_i+(2A_{i-1}+1)C_i$ is at least one.
Conversely, if all $q_i\gs0$ and $A_r\gs0$, descending induction proves
the preceding signs. Indeed, $A_i\gs0$ gives $|k_i|\ls C_i-1$, whereas
$A_{i-1}<0$ would imply $q_i\ls(C_i-1)-C_i=-1$.
It remains to certify the last sign $A=A_r$ and all side conditions on one
branch of the transformed monic system. When $r=0$, put $A=A_0$.

Write the divisibility conditions as $\delta_\nu\mid\eta_\nu$, for
$1\ls\nu\ls s$, and denote the supplied finite prime set by $S$.
If $s=0$, put $\Pi=1$ and $\Omega=0$. Otherwise define
\[
 \delta=\prod_{\nu=1}^s\delta_\nu,\quad
 \Pi=\delta^s,\quad
 \xi_\nu=\eta_\nu\prod_{\mu\ne\nu}\delta_\mu,\quad
 b_S=\prod_{p\in S}p,\quad
 \Omega=\sum_{\nu=1}^s b_S^{\nu-1}\xi_\nu^s.
\]
On an integral branch, $\delta_\nu\mid\eta_\nu$ is equivalent to
$\delta\mid\xi_\nu$. Hence all the original tests imply $\Pi\mid\Omega$.
If a test fails at a prime $p\in S$, the finite valuations of the summands
of $\Omega$ are $\nu-1+s\nu_p(\xi_\nu)$. They have distinct residues
modulo $s$, so their minimum is unique and smaller than $s\nu_p(\delta)$.
If a test fails at $p\notin S$, only its own denominator can be divisible
by $p$; every other $\xi_\mu$ contains the full $p$-part of $\delta$.
Again a unique summand has valuation smaller than $s\nu_p(\delta)$.
Thus, on integral branches, we have
\begin{equation}\label{eq:branch-divisibilities}
 \Pi\mid\Omega\ \Longleftrightarrow\
 \delta_\nu\mid\eta_\nu\quad(1\ls\nu\ls s).
\end{equation}
The denominator assumption gives $\Pi\ne0$ on every complex branch.

List the transformed roots as $Z_1,\ldots,Z_d$, and let their monic
equations have degrees $e_1,\ldots,e_d$. Put $n=\prod_j e_j$.
One can effectively construct an integer polynomial $\rho$ in the
parameters $p,q_1,\ldots,q_r$, with $\rho\gs2$ on all integer inputs,
which bounds the moduli of every branch coordinate and of $A,\Pi,\Omega$
on every complex branch. For example, if the preceding roots have modulus
at most $\rho_0\gs2$, then
\[
 \sum_\alpha(1+c_\alpha(p,q)^2)\rho_0^{|\alpha|}
\]
bounds the polynomial $\sum_\alpha c_\alpha(p,q)Z^\alpha$.
Apply this bound to the non-leading coefficients of each successive monic
equation and use the usual root bound. This explains, in particular, why
the construction applies to signed parameters.

At fixed integer parameters, every branch coordinate is an algebraic
integer, and the field generated by one branch has degree at most $n$.
A nonzero difference of two coordinates, or of two $A$-values, is an
algebraic integer in a field of degree at most $n^2$. Its conjugates have
modulus at most $2\rho$. Consequently, with
\[
 K=(2\rho)^{n^2}\ \ \t{and}\ \ Q_0=\rho^n,
\]
every such nonzero difference has modulus at least $1/K$.
The norm of the nonzero algebraic integer $\Pi$ also gives
$|\Pi|\gs\rho^{-(n-1)}$, and hence $|\Omega/\Pi|\ls Q_0$.
Set
\begin{gather*}
 B_0=2+4\rho K,\qquad
 \Gamma(Z)=\sum_{j=1}^d B_0^{j-1}Z_j,\qquad
 \Gamma_0=\rho\sum_{j=1}^dB_0^{j-1},\\
 U=1+4K(V\Gamma_0+Q_0+1)\ \ \t{and}\ \ V=1+8KQ_0.
\end{gather*}
If two branches differ, comparison at the largest differing index gives
$|\Gamma(Z)-\Gamma(Z')|\gs1/(2K)$. Thus
\begin{equation*}
 \Theta(Z)=(2A(Z)+1)U+V\Gamma(Z)+\frac{\Omega(Z)}{\Pi(Z)}
\end{equation*}
separates the complex branches. If their $A$-values differ, the first
term separates them; otherwise the $\Gamma$-term does so.

If $\Theta(Z)$ is rational, every embedding of $\Q(Z)$ maps $Z$ to a
branch with the same value of $\Theta$. The separation forces every
embedding to fix all coordinates. They are therefore rational algebraic
integers, hence integers. On an integral branch, $\Theta$ is an integer
exactly when $\Pi\mid\Omega$. Moreover,
\[
 |V\Gamma+\Omega/\Pi|\ls V\Gamma_0+Q_0<U,
\]
so $\Theta>0$ exactly when $A\gs0$.

Let $F_1,\ldots,F_d$ be the monic root equations, and set
\[
 \mathscr O=\Z[p,q_1,\ldots,q_r,t]\ \ \t{and}\ \ 
 \mathscr B=\mathscr O[Z_1,\ldots,Z_d]/(F_1,\ldots,F_d).
\]
Successive monic division makes $\mathscr B$ free of rank $n$ over
$\mathscr O$, with basis $\prod_jZ_j^{\varepsilon_j}$,
where $0\ls\varepsilon_j<e_j$. Let $E_1,\ldots,E_b$ be the additional
equalities, and put
\[
 E_0=\Pi\bigl(t-(2A+1)U-V\Gamma\bigr)-\Omega.
\]
Stack the transposes of the multiplication matrices of
$E_0,E_1,\ldots,E_b$. At an integer specialization, this matrix has rank
less than $n$ if and only if the generated ideal in the specialized
complex algebra is proper. Indeed, its kernel consists of linear
functionals annihilating that ideal. A proper ideal is contained in a
maximal ideal, whose residue field is $\C$, and so gives a common complex
branch on which all $E_j$ vanish. Conversely, evaluation at such a branch
is a nonzero functional of this kind.
Take $J$ to be the sum of the squares of all $n$ by $n$ minors. At integer
inputs, $J=0$ is equivalent to the existence of the required common
branch. Since $\Pi\ne0$, the equation $E_0=0$ is $t=\Theta$.
The preceding arguments and the backwards induction after
\eqref{eq:branch-choice} prove both implications. Every operation is
effective.
\end{proof}

\begin{corollary}\label{cor:unsigned-branch-certificate}
In the case $r=0$, if no sign condition is imposed, the integral root
equations, additional equalities and divisibilities can be certified by
one additional integer variable $t$, with no restriction on its sign.
\end{corollary}
\begin{proof}
Use $A_0=0$ in the proof of Lemma \ref{lem:branch-certificate},
and omit its sign term by taking
\[
 \Theta_0=V\Gamma+\Omega/\Pi\ \ \t{and}\ \ 
 E_0=\Pi(t-V\Gamma)-\Omega.
\]
For distinct branches $Z$ and $Z'$, we have
\[
 |\Theta_0(Z)-\Theta_0(Z')|
 \gs \frac{V}{2K}-2Q_0>0.
\]
Thus rationality of $\Theta_0$ forces the whole branch to be
integral, and its integrality is equivalent to all the divisibilities.
The same multiplication-matrix construction imposes the additional
equalities. Equivalently, translate the original terminal coordinate
by $t\mapsto t+U$, which preserves its unrestricted integer domain.
\end{proof}

\begin{remark}\label{rem:certificate-parameter-domain}
The conclusion of Lemma \ref{lem:branch-certificate} remains valid
after restricting the parameter tuple $p$ to any specified set
$\mathscr D\subseteq\Z^m$, provided its hypotheses hold at the
specializations in $\mathscr D$. The same applies to Corollary
\ref{cor:unsigned-branch-certificate}. Indeed, the polynomial root
bounds and the multiplication matrices are constructed from the fixed
monic equations. The separation, integrality and sign arguments are
then applied separately at each allowed specialization. No condition
on parameters outside $\mathscr D$ is needed for these conclusions
on $\mathscr D$. The restriction to $\mathscr D$ is part of the
stated parameter domain and introduces no new unknown.
\end{remark}

\section{A short Lucas window with measured congruences}\label{sec:lucas-window}
\setcounter{equation}{0}

Throughout this section, $a_0\gs3$ is a fixed integer and
\[
 \begin{aligned}
 &\Delta=a_0^2-1,\qquad \omega=\sqrt\Delta,\qquad \lambda=a_0+\omega,\\
 &D_j=u_j(2a_0),\qquad T_j=\frac{v_j(2a_0)}2\quad(j\in\Z).
 \end{aligned}
\]
Thus $\lambda^j=T_j+\omega D_j$, with $D_{-j}=-D_j$ and $T_{-j}=T_j$.
The slow coordinates satisfy
$R^2-\Delta H^2=1$. An integer fixed from the input polynomial, including
an exponent in a polynomial construction, is not an unknown of the output
equation. We call a set of positive integers \emph{cofinal} if it is unbounded.

For $\alpha\in\Z^+$ and $\beta\in\Z$, write
\[
 \lambda^\beta(R+\omega H)^\alpha
 =T_{\alpha,\beta}(H,R)+\omega D_{\alpha,\beta}(H,R).
\]
These are called slow polynomials of types $T,D$, with slope $\alpha$.

\begin{lemma}\label{lw-interpolation}
Let $N_i$ be a nonempty finite list of type-$T$ slow polynomials,
and put $B=\prod_iN_i$ and
$B_i=\prod_{j\ne i}N_j$. Let $M_j$ be a nonempty finite list of positive
integer powers of slow polynomials of either type, and let $b$ be the sum
of their slopes, counted with these powers. For any integer-coefficient polynomial
weights $w_{ij}(H,R)$, there are effectively computable polynomials
$P_i\in\Z[H,R]$ of degree at most $b$ and a positive integer $C_*$, supported
on the primes dividing $2\Delta$, such that at every integral conic point
with all $M_j\ne0$,
\begin{equation*}
 \sum_i V_iB_i d_i\equiv
 C_*B\prod_{k\ne j}M_k\sum_iw_{ij}d_i\pmod{M_j}
\end{equation*}
for arbitrary integers $d_i$ and $V_i\equiv P_i\pmod{\prod_jM_j}$.
\end{lemma}

\begin{proof}
Put $A=\Z[\omega,(2\Delta)^{-1}]$ and $z=R+\omega H$. The formulas
$R=(z+z^{-1})/2$ and $H=(z-z^{-1})/(2\omega)$ identify
\[
 A[H,R]/(R^2-\Delta H^2-1)=A[z,z^{-1}].
\]
Conjugating $\omega$ and sending $z$ to $z^{-1}$ defines an involution
$\sigma$ fixing $H$ and $R$. For $Z=\lambda^\beta z^\alpha$, the corresponding
polynomials are $(Z+Z^{-1})/2$ and $(Z-Z^{-1})/(2\omega)$. Both have
integer-coefficient representatives in $H$ and $R$, since $\lambda$ and $z$ are
integral units over $\Z[\omega]$ in the conic algebra.

Set $M=\prod_jM_j$. Its extreme Laurent exponents are $\pm b$, with unit
coefficients in $A$. Thus $q(z)=z^bM$ has degree $2b$ and unit leading and
constant coefficients. The class of $z$ is a unit in $A[z]/(q)$, and
division by the leading coefficient gives
\[
 A[z]/(q)=A[z,z^{-1}]/(M).
\]
For a fixed $i$, put $L_i=N_i\sum_jw_{ij}\prod_{k\ne j}M_k$. Reduce
$z^bL_i$ modulo $q$ and multiply the remainder by $z^{-b}$. The result
$L_i'$ has exponents between $-b$ and $b-1$, and it is congruent to $L_i$
modulo $M$. The average $L_i''=(L_i'+\sigma(L_i'))/2$ is invariant; it has
exponents between $-b$ and $b$, and has the same residue. Also,
$(L_i''-L_i)/M$ is invariant. Replacing $z^{\pm v}$ by
$(R\pm\omega H)^v$ and averaging coefficients with their conjugates
gives representatives over $\Z[(2\Delta)^{-1}]$; that of $L_i''$ has
degree at most $b$. A common power $C_*$ of $2\Delta$ clears all
coefficients and gives polynomials $P_i,G_i\in\Z[H,R]$ with $\deg P_i\ls b$ such that
\[
 P_i-C_*L_i\equiv MG_i\pmod{R^2-\Delta H^2-1}.
\]
At an integral conic point, this is the equality $P_i-C_*L_i=MG_i$.
Reduction modulo $M_j$, multiplication by $B_i d_i$, and summation over
$i$ prove the assertion.
\end{proof}


\begin{theorem}\label{thm:window-core}
Fix at least two labelled rows, finitely many requests
\[
 r_j=1+b(r_i-1)+c(s-1),\qquad r_ir_j=1+b(s-1),
\]
ordinary ports at distinct positive row labels, and at least one pure port.
At each port prescribe a linear form $\mathcal L_P$ in the ordinates
$D_{r_i}$, with integer-polynomial slow weights. There is an effective
polynomial certificate in $h,x,\ell^*,t\in\N$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Its finite row list and strictly decreasing depths $d_i$ are
fixed before the numerical coefficients. Put
\[
 \begin{gathered}
 \tau_i=1+2^i(s-1),\quad L_i=2^{d_i}\tau_i,\quad N_i=T_{L_i},\\
 B=\prod_iN_i,\qquad B_i=B/N_i,\qquad Q=2^{2+\max_i d_i}.
 \end{gathered}
\]
At every zero, there are $s,n\in\Z^+$ with $s\equiv n\equiv1\pmod4$
such that
\[
 \begin{gathered}
 H=D_s=1+18c_0(h+h_0),\qquad R=T_s,\\
 X=2x+1=u_n(S),\qquad S\in2\Z^+,
 \end{gathered}
\]
where $a_0\equiv9\pmod{18}$ and $c_0,h_0>0$ are fixed.
\item The $r_i$ are centered representatives of $n$ modulo $2L_i$.
The coordinate $\ell^*$ encodes
one signed integer $\ell$ satisfying
\[
 \begin{gathered}
 n\equiv r_i\pmod{4L_i},\qquad
 E=X\sum_iV_iB_i-B\ell=\sum_iV_iB_iD_{r_i},\\
 16E^2H^{2(\kappa-J)-1}\ls B^2.
 \end{gathered}
\]
Here the $V_i$ are effective integer slow polynomials, $S$ is determined
by the slow data and $E$, and the fixed constants satisfy $\kappa>J$.
All prescribed bindings and products hold, and $|r_i|\ls s/2+C$
for a fixed $C$.
\item The port moduli and residues are
\[
 \begin{gathered}
 P=\begin{cases}
 D_{\tau_i}^2&\text{at an ordinary port},\\
 T_{2^fs}^2&\text{at a pure port},
 \end{cases}\\
 S/2\equiv a_0\pmod P,\qquad E\equiv F_P\mathcal L_P\pmod P,
 \end{gathered}
\]
where $F_P>0$ is a slow factor, $\gcd(F_P,P)=1$, and each pure
depth $f\gs2$ is at least two below every main depth.
An additional test $P\mid A_P$ at each port introduces no coordinate
if $A_P$ is an integer polynomial in the parameters, slow root,
signed choice and scaled fast root.
\item On a fixed effective progression $s\equiv1\pmod L$, all
sufficiently large $s$ admit the slow parameter. Every tuple satisfying
the prescribed bindings and products, and
\[
 |r_i|\ls s/2-C\ \ \t{with}\ \ r_i\equiv1\pmod Q
\]
has cofinal positive fast lifts before the added port tests. This
remains true with those tests if one positive index in the oriented
row class passes them at the trace determined by the exact residual.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Rows and supports.} Number the prescribed rows first. For every
binding add two copies of its input, and for every product add three copies
of its first operand. Number all rows $0,\ldots,m-1$. Give every row an
orientation support, every copy an equality support, the two copies of
each binding binding supports, and the three copies of each product mixed
supports. A support at row $i$ is $T_{2^f\tau_i}$; choose all such depths
$f\gs2$ distinct. Give the pure ports further distinct depths at row zero
and square their halftraces. Ordinary ports are $D_{\tau_i}^2$.

Let $b_*$ be the sum of the slopes of the shallow supports and ports,
counting squared supports twice. Choose
\[
 J>b_*,\ \ G_0=2J+4\ \ \t{and}\ \ K_0=J+1+(m-1)G_0.
\]
Choose $d_*$ at least two above every shallow depth and so large that
\[
 \kappa=2^{d_*+m-1}>2J+3K_0+4.
\]
Put $d_i=d_*+m-1-i$. Then
\begin{equation}\label{lw-common-slope}
 L_i=2^{d_i}\tau_i=\kappa s+2^{d_i}(1-2^i).
\end{equation}
All these choices depend only on the layout. Choose $a_0\equiv9\pmod{18}$
such that
\begin{equation}\label{lw-large-unit}
 \lambda=a_0+\sqrt{a_0^2-1}>64(2^m+1).
\end{equation}
The parent unit at row $i$ is
\begin{equation*}
 \lambda^{1-2^i}(R+\omega H)^{2^i}.
\end{equation*}
At $(H,R)=(D_s,T_s)$ it is $\lambda^{\tau_i}$, so all supports are
integer polynomials in $H$ and $R$.

For an odd $u$ and $f\gs2$, $T_{2^fu}$ is odd. If an odd prime $p$
divides it, then $p\nmid\Delta$ and, in the quadratic algebra modulo $p$,
\[
 \lambda^{2^{f+1}u}=-1.
\]
The $2$-part of the order of $\lambda$ is exactly $2^{f+2}$. Thus
halftraces of distinct depths are coprime. A prime dividing $D_v$ for odd
$v$ instead has $\lambda^{2v}=1$ and cannot divide any of these
halftraces. Note that for $u,v\in\Z^+$ we have
\begin{equation}\label{lw-basic-divisibility}
 \gcd(D_u,D_v)=D_{\gcd(u,v)}\ \ \t{and}\ \ 
 D_v\equiv va_0^{v-1}\pmod\Delta.
\end{equation}
 The first follows from Lucas' theorem (cf. \cite[Theorem 1.4.2]{S24}), and binomial expansion proves the second.

Require $s\equiv1$ modulo $4$, every prime dividing $\Delta$, every
nonzero difference $2^i-2^j$, and every occurring $2^i-1$.
Then the parents are pairwise coprime: any common prime divides a slope
difference, at which both parents are $1$. The ordinary ports are therefore
pairwise coprime and coprime to $2\Delta$ and all halftrace supports.
Before imposing this condition, any common prime of two ordinary ports
still belongs to a fixed finite set, since their signed parent indices
have gcd dividing a fixed nonzero slope difference.

These index conditions can be imposed by a coordinate congruence. If
$j>0$ and $T_j$ is odd, $\lambda$ has exact order $4j$ modulo
$T_j\Z[\omega]$. Indeed $\lambda^{2j}=-1$ and $\lambda^{4j}=1$;
a smaller order would have the form $4d$ with $j/d>1$ odd, and would
give $T_j\mid T_d$, contrary to $0<T_d<T_j$. If $M_0$ is a common
multiple of the desired index moduli, choose a fixed $\mu$ divisible by
$T_{4M_0}$. Then
\begin{equation*}
 H\equiv1\pmod\mu\ \ \t{and}\ \ R\equiv a_0\pmod\mu
\end{equation*}
imply $16M_0\mid s-1$ on the positive slow branch. Choose $c_0$
divisible by $\mu$ and the fixed clearing factors introduced below, and put
\begin{equation*}
 H=1+18c_0(h+h_0).
\end{equation*}
The positive cutoff $h_0$ may be increased finitely often. Both roots of
$R^2-\Delta H^2=1$ are real. Halftrace denominators are positive on both
roots, being halftraces of positive even powers of real norm-one units.
The ordinate ports are squared and do not vanish once $h_0$ is sufficiently
large. Thus all denominators are nonzero on complex trajectories, positive
on integral trajectories, and have only a fixed finite set of possible
common prime divisors.

\emph{Masked measurements.} Let $M_1,\ldots,M_q$ be all shallow supports
and ports with their specified powers, and put $M=\prod_\nu M_\nu$.
At an orientation support request its own ordinate, at a copy equality
support its source ordinate, at a binding support its output ordinate,
and at a mixed support the second operand's ordinate. At a port request
its prescribed linear form on genuine rows, with zero weights on auxiliary
rows. Lemma \ref{lw-interpolation} gives polynomials $P_i$ of degree at
most $b_*$ and a clearing $C_*$. Increase $c_0$ if necessary and put
\begin{equation*}
 V_i=P_i+2^iMH^{J-b_*}.
\end{equation*}
For $E_0=\sum_iV_iB_iD_{r_i}$, this gives
\begin{equation}\label{lw-masked-residual}
 E_0\equiv F_\nu\sum_iw_{i\nu}D_{r_i}\pmod{M_\nu}\ \ \t{and}\ \  F_\nu=C_*B\prod_{\eta\ne\nu}M_\eta.
\end{equation}
On the locked positive branch, $F_\nu>0$ and $F_\nu$ is a unit modulo
$M_\nu$. Since $M/H^{b_*}$ tends to a positive constant, Binet's formula
gives an effective $\gamma>0$ such that
\begin{equation}\label{lw-weight-limit}
 V_i/H^J\longrightarrow2^i\gamma\qquad(s\longrightarrow\infty).
\end{equation}

\emph{The window.} Assume for now that $S/2\equiv a_0\pmod B$ and
$X=u_n(S)$ with $n$ odd. Let $t_i$ represent $n$ modulo $2L_i$ in
$[-L_i,L_i-1]$, and put
\[
 \varepsilon_i=(-1)^{(n-t_i)/(2L_i)}\ \ \t{and}\ \  r_i=\varepsilon_i t_i.
\]
Every $r_i$ is odd and nonzero. Since $\lambda^{2L_i}=-1\pmod{N_i}$,
we have \[
 X\equiv D_{r_i}\pmod{N_i}.
\]
Consequently, if $Z=X\sum_iV_iB_i$, then
$\ell_0=(Z-E_0)/B$ is an integer. Put
\[
 f_i=L_i-|r_i|,\qquad \sigma_i=\sgn(r_i),\qquad
 \beta_i=\frac{1-\lambda^{-2|r_i|}}{1+\lambda^{-2L_i}}.
\]
Binet's formula gives the exact identity
\begin{equation}\label{lw-binet-residual}
 Y:=\frac{E_0}{B}=\frac1\omega\sum_i\sigma_iV_i\lambda^{-f_i}\beta_i.
\end{equation}
For every nonempty subset of rows, every choice of signs, and arbitrary
integer exponents $v_i$, put $v=\max_i v_i$. Uniformly in these choices,
for sufficiently large $s$,
\begin{equation}\label{lw-dominance}
 \frac\gamma2\lambda^v\ls
 \left|\sum_i\sigma_i\frac{V_i}{H^J}\lambda^{v_i}\right|
 \ls\gamma(2^m+1)\lambda^v.
\end{equation}
The same estimates hold with the factors $\beta_i$ inserted. To prove the
lower bound, group the terms of maximal exponent. Their limiting
coefficient is a signed sum of distinct powers of two and hence is a
nonzero integer. The coefficient error is eventually at most $1/8$;
the smaller exponents contribute at most $(2^m+1)/\lambda$ after
normalization, and the $\beta_i$ change this by at most
$2(2^m+1)/\lambda^2$. Now use \eqref{lw-large-unit}. The upper bound
follows from the same estimates.

Let $\ell$ satisfy the window and set $k=\ell-\ell_0$. Then
\begin{equation}\label{lw-window-tolerance}
 |Y-k|\ls\tfrac14H^{-\kappa+J+1/2}.
\end{equation}
If $|Y|<1/2$, the right side, made at most $1/4$, forces $k=0$.
Otherwise \eqref{lw-dominance} and $H\asymp\lambda^s$ imply
$f_{\min}\ls(J+1)s$ for sufficiently large $s$. Order the deficits,
retaining terms through the first gap exceeding $G_0s$, or all terms if
there is no gap. If $I_0$ is the retained set and $f_*=\max_{i\in I_0}f_i$,
then
\[
 f_*\ls K_0s\ \ \t{and}\ \  f_i>f_*+G_0s\quad(i\notin I_0).
\]
Consider $T=\omega^{-1}\sum_{i\in I_0}\sigma_iV_i\lambda^{-f_i}$.
Its conjugate has modulus at least a fixed positive multiple of
$H^J\lambda^{f_*}$, while $|T|=O(H^J\lambda^{-f_{\min}})$.
Here $f_i\gs1$, since $L_i$ is even and $r_i$ is odd. Our choice of
$\lambda$ makes the former strictly larger, so $T\notin\Q$.
Moreover $\Delta(T-k)$ is a nonzero algebraic integer. Since
$|k|\ls|Y|+1/4$, its quadratic norm gives
\begin{equation}\label{lw-norm-bound}
 |T-k|\gs c_1\lambda^{-Js-f_*}
\end{equation}
for an effective fixed $c_1>0$. The omitted terms of
\eqref{lw-binet-residual} are $O(\lambda^{Js-f_*-G_0s})$.
Replacing the retained $\beta_i$ by $1$ costs
$O(\lambda^{(J-2\kappa+2K_0)s})$, because
$|r_i|\gs(\kappa-K_0)s+O(1)$ there. Relative to
\eqref{lw-norm-bound}, these errors and the tolerance in
\eqref{lw-window-tolerance} have exponent differences bounded above by
\[
 (2J-G_0)s,\qquad(2J-2\kappa+3K_0)s,\qquad
 (-\kappa+2J+K_0+1/2)s,
\]
respectively. They are all negative. Thus the case $|Y|\gs1/2$ is
impossible after increasing $h_0$. We have proved $k=0$, hence $E=E_0$.
Finally, \eqref{lw-dominance} and \eqref{lw-common-slope} compare
$|Y|$ with $H^J\lambda^{-f_{\min}}$, where
$f_{\min}=\kappa s+O(1)-\max_i|r_i|$. It follows that the window implies
$|r_i|\ls s/2+C$. Enlarging $C$ makes the converse hold whenever
$|r_i|\ls s/2-C$. The tolerance is at most $1/4$, so the window choice
is unique. All cutoffs are effective.

\emph{Programming the fast trace.} Put $U=BM$. The integer $a_0+4U$
is congruent to $a_0$ modulo all raw supports and modulo $4$, and is
$1$ modulo $3$. Indeed $a_0\equiv0\pmod3$, $\lambda^2\equiv-1\pmod3$,
every halftrace of depth at least two is $1$ modulo $3$, and every
squared odd-index ordinate is $1$ modulo $3$.
For a mixed support $K$, put
\[
 G_K=12B\prod_{M_\nu\ne K}M_\nu.
\]
There are integer slow polynomials $A_K,C_K$ and a fixed $\delta_K>0$
such that in the conic ring we have
\begin{equation}\label{lw-bezout}
 G_KA_K\equiv\delta_K\pmod K\ \ \t{and}\ \ 
 F_KC_K\equiv\delta_K\pmod K.
\end{equation}
To verify this, pass to the Laurent coordinate $z$ over $\Q(\omega)$.
A support at row $i$ and depth $f$ is the halftrace of
$(\lambda^{1-2^i}z^{2^i})^{2^f}$. Supports at the same row and different
depths have no common zero, by their exact dyadic orders. A common zero
at distinct rows would make a nonzero power of the real number $\lambda$
a root of unity. An ordinate and a halftrace support at the same row also
have no common zero. Thus $K$ has no common zero with $G_K$ or $F_K$.
Laurent Bezout, coefficient conjugation and a fixed clearing give
\eqref{lw-bezout}.

Let $\rho_K$ be the full part of $K(1,a_0)$ supported on the primes
dividing $\delta_K$. Enlarge $\mu$ so that the coordinate lock makes
$K'=K/\rho_K$ a positive integer coprime to $\delta_K$, of a fixed
unit residue modulo $\delta_K$. Choose $\alpha_K$ with
$\alpha_KK'\equiv1\pmod{\delta_K}$ and put
\[
 I_K=\frac{1-\alpha_KK'}{\delta_K}.
\]
This rational-coefficient slow polynomial is integer-valued on locked
integral branches, and $\delta_KI_K\equiv1\pmod{K'}$. If $K$ measures
the second product operand $r_j$, define
\begin{equation*}
 Y_K=A_KI_K\bigl(1-a_0+2\Delta(C_KI_KE)^2\bigr),
\end{equation*}
and set
\begin{equation}\label{lw-fast-trace}
 \frac S2=a_0+4U+
 \sum_{K\ {\rm mixed}}G_K\bigl(Y_K+K'(Y_K^2+1)\bigr).
\end{equation}
This is integer-valued under the lock and at least $a_0$, because
$y+K'(y^2+1)>0$ for real $y$ and integer $K'\gs1$.
It remains congruent to $a_0$ modulo $B$, every nonmixed shallow support,
every port and $4$, and remains $1$ modulo $3$. At the exact residual,
\eqref{lw-masked-residual} and \eqref{lw-bezout} give
\begin{equation}\label{lw-mixed-trace-residue}
 S/2\equiv1+2\Delta D_{r_j}^2=T_{2r_j}\pmod{K'}.
\end{equation}
The two inverses in \eqref{lw-bezout} are needed here; no nonunit factor
has been cancelled modulo the raw support.

Choose a fixed $F_0>0$ clearing all coefficients of \eqref{lw-fast-trace}.
The second root equation is monic:
\begin{equation*}
 W^2=F_0^2+\bigl((F_0S/2)^2-F_0^2\bigr)X^2.
\end{equation*}
On a locked integral trajectory, $W/F_0$ is a rational number whose
square is an integer, and hence is an integer. Impose
\begin{equation}\label{lw-fast-sign}
 3F_0\mid W-F_0.
\end{equation}
By Lemma \ref{lem:pell-lucas}, the positive slow root has
$(R,H)=(T_s,D_s)$ with $s>0$, and the fast equation gives
$X=u_n(S)$ and $W/F_0=\pm v_n(S)/2$ with $n>0$.
Since $S/2\equiv1\pmod3$, condition \eqref{lw-fast-sign} selects the
positive sign. Parity makes $s,n$ odd, and the slow lock makes
$s\equiv1\pmod4$. Impose also $4\mid X-1$. Since $S\equiv2\pmod4$,
this gives $n\equiv1\pmod4$.

\emph{Orientation and bindings.} At an orientation support $K$ on row
$i$, impose $K\mid F_KX-E$. Modulo its full period, the fold gives
$n\equiv\varepsilon_i r_i$, so this is
\[
 K\mid F_K(\varepsilon_i-1)D_{r_i}.
\]
The factor $F_K$ is a unit. The outer box gives $|D_{r_i}|<H^{2/3}$
for sufficiently large $s$, while $K$ grows as a higher power of $H$.
Since $D_{r_i}\ne0$, this forces $\varepsilon_i=1$, and hence
\begin{equation*}
 n\equiv r_i\pmod{4L_i}.
\end{equation*}
At a copy support the same test compares the copy ordinate with its
source. The difference is smaller than the support, so the signed indices
are equal.

For a binding $r_j=1+b(r_i-1)+c(s-1)$ and one of its two copy rows,
form the ordinate of
\begin{equation}\label{lw-binding-unit}
 \lambda\bigl(\lambda^{-1}(W/F_0+\omega X)\bigr)^b
 \bigl(\lambda^{-1}(R+\omega H)\bigr)^c.
\end{equation}
For negative exponents use conjugates, which are inverses modulo that
binding support. Multiplication by $F_0^{|b|}$ makes the ordinate an
integer polynomial $\widetilde D_v$, where
$v=1+b(r_i-1)+c(s-1)$. Impose
\[
 F_0^{|b|}K\mid F_K\widetilde D_v-F_0^{|b|}E.
\]
On an integral fast branch this is equivalent to
$K\mid D_v-D_{r_j}$. Both indices are $1$ modulo $4$, and
\[
 D_v-D_{r_j}=2T_{(v+r_j)/2}D_{(v-r_j)/2}.
\]
The halftrace factor is a unit modulo $K$ by its dyadic order, so the
parent of this copy divides $v-r_j$. The two copy parents are coprime
and grow linearly with $s$, whereas $|v-r_j|=O(s)$. Their product thus
forces $v=r_j$. Exact equality conversely satisfies both tests.

\emph{Products.} For $r_ir_j=1+b(s-1)$ put
$k=1+b(s-1)$ and $P_0=r_ir_j$. The halftrace $T_{2k}$ is an integer
slow polynomial, using the conjugate when $b<0$. At each of the three
mixed supports on copies of row $i$, impose
\[
 F_0K\mid\rho_K(W-F_0T_{2k}).
\]
By \eqref{lw-mixed-trace-residue}, trace composition and the oriented
copy congruence, this becomes
\[
 K'\mid T_{2P_0}-T_{2k}=2\Delta D_{P_0+k}D_{P_0-k}.
\]
Here $P_0\equiv k\equiv1\pmod4$, so $2\Delta D_{P_0+k}$ is a unit
modulo $K$. Hence $\lambda^{2(P_0-k)}=1$ modulo $K'$. The order modulo
the raw support $K=T_{2^f\tau}$ is $4\cdot2^f\tau$. The fixed factor
$\rho_K$ is coprime to $K'$ and has unit order dividing a fixed
$v_K^*>0$. Taking the least common multiple of the two orders gives
\[
 \frac{\tau}{\gcd(\tau,v_K^*)}\mid P_0-k.
\]
For the three copies the least common multiple of these divisors is
bounded below by a positive constant times $s^3$. On the other hand,
$|P_0-k|\ls(s/2+C)^2+|1+b(s-1)|=O(s^2)$. Thus $P_0=k$ after a
fixed increase of $h_0$. The converse is immediate. All identities used
here allow negative operands.

\emph{Ports and the four coordinates.} Formula
\eqref{lw-masked-residual} gives the claimed port measurement, with
$F_P=C_*B\prod_{M_\nu\ne P}M_\nu$ positive and coprime to $P$.
Since ports are nonmixed, $S/2\equiv a_0\pmod P$. One may append
$P\mid A_P$ after clearing the fixed factor $F_0$.
Apply the bounded-choice certificate of Lemma
\ref{lem:branch-certificate} on the parameter domain
$(h,x)\in\N^2$, using Remark \ref{rem:certificate-parameter-domain}.
The first root is $R$, the first sign is $R\gs0$, the signed choice
is $\ell$, the second root is $W$, and the final sign is
$B^2-16E^2H^{2(\kappa-J)-1}\gs0$.
On this parameter domain $H\gs1$, and $B$ is a positive integer
on either integral slow-root choice. Hence the final sign, without
assuming the first sign, gives
\[
 |\ell|\ls |Z|/B+1/4\ls Z^2+1.
\]
Thus $Z^2+2$ is an admissible pre-choice bound on the entire
allowed parameter domain. All coordinate locks,
orientation, binding, product and port tests are divisibilities with the
verified denominator properties. The certificate therefore leaves exactly
$h,x,\ell^*,t$.

\emph{Coverage.} Choose $L$ divisible by $Q$, the order of $\lambda$
modulo $18c_0\mu$, and the primes of all nonzero slope differences.
For every sufficiently large $s\equiv1\pmod L$, the slow coordinate
exists and all locks hold. Fill the auxiliary rows of an admissible inner
tuple with their required copies, evaluate $E_0$, and then evaluate
\eqref{lw-fast-trace} at $E_0$. The congruences
$n\equiv r_i\pmod{4L_i}$ are compatible: their dyadic parts agree
modulo $Q$, and their odd parents are pairwise coprime. For any positive
solution $n$, set
\[
 X=u_n(S),\qquad x=(X-1)/2,\qquad \ell=(Z-E_0)/B.
\]
The main congruences make $\ell$ integral. The inner estimate proves the
window, and substituting the resulting residual returns the trace already
used to define $X$. All exact tests pass. The fast coordinates are cofinal.
If one index also passes the added port tests, add a common multiple of
the row periods and the periods of the invertible Lucas recurrence modulo
twice $B$ times all port moduli. Then $x,W,\ell$ repeat modulo all port
moduli, so the port tests continue to hold cofinally. This proves (iv).
\end{proof}

\section{Cofinal scales for the congruences}\label{sec:cofinal-scales}
\setcounter{equation}{0}

We retain $D_j,T_j,\Delta,\lambda$ from Section \ref{sec:lucas-window}.
The addition and norm identities give the well known formulas
\begin{equation*}
 D_{r+u}=T_uD_r+T_rD_u,\qquad T_u^2-\Delta D_u^2=1,
 \qquad T_{2u}=2T_u^2-1,
\end{equation*}
and, for nonzero signed indices, we have
\begin{equation*}
 \gcd(|D_r|,|D_u|)=D_{\gcd(|r|,|u|)}
\end{equation*}
by Lucas' theorem.
If $u$ is odd, $D_u$ is odd and coprime to every $T_r$. Indeed, a common
odd prime would give $\lambda^{2u}=1$ and $\lambda^{2r}=-1$, whose
$r$-th and $u$-th powers contradict one another. If also
$\gcd(u,\Delta)=1$, then $\gcd(D_u,2\Delta)=1$ by
\eqref{lw-basic-divisibility}. Halftraces $T_{2^fu}$ with distinct
$f\gs2$ are odd and pairwise coprime. We also use $T_r\mid T_{hr}$
for every odd $h$, which follows from the recurrence along multiples
of $r$.

\begin{lemma}\label{sch-rank-bounds}
Let $p$ be an odd prime not dividing $\Delta$. Choose
$\omega_p\in\mathbb F_{p^2}$ with $\omega_p^2=\Delta$, put
$\lambda_p=a_0+\omega_p$, and write
\[
 h_p=\ord(\lambda_p^2),\qquad
 \ord(\lambda_p)=2^{q_p}k_p\quad(k_p\text{ odd}).
\]
For every nonzero $v\in\Z$,
\[
 p\mid D_v\iff h_p\mid v,\qquad
 \gcd(p,h_p)=1,\qquad h_p>\frac{\log p}{\log\lambda}.
\]
For odd $v$ and $f\gs2$,
\[
 p\mid T_{2^fv}\iff q_p=f+2\ \text{and}\ k_p\mid v.
\]
When $q_p=f+2$, one has $k_p>\log p/(2^f\log\lambda)$.
These assertions do not depend on the choice of $\omega_p$.
\end{lemma}
\begin{proof}
The order of $\lambda_p$ divides $p-1$ if $\Delta$ is a square modulo
$p$, and divides $p+1$ otherwise, since then
$\lambda_p^p=a_0-\omega_p=\lambda_p^{-1}$. The identity
$\lambda_p^v-\lambda_p^{-v}=2\omega_pD_v$ gives the rank criterion.
Since $p\mid D_{h_p}$ and $0<D_{h_p}<\lambda^{h_p}$, the first lower
bound follows. The halftrace criterion is
$\lambda_p^{2^{f+1}v}=-1$, which is equivalent to the stated conditions
on the order. Then $p\mid T_{2^fk_p}<\lambda^{2^fk_p}$ gives the second
bound. Conjugation replaces $\lambda_p$ by its inverse.
\end{proof}

We shall use the elementary estimates
\begin{equation}\label{sch-prime-tail}
 \sum_{p\ {\rm prime}}\frac1{p\log p}<\infty\ \ \t{and}\ \ 
 \pi(BN)=o(N)\quad(B>0\text{ fixed}).
\end{equation}
For completeness, the primes in $(2^k,2^{k+1}]$ divide
$\binom{2^{k+1}}{2^k}\ls2^{2^{k+1}}$, so their number is at most
$2^{k+1}/k$. This proves the convergence; summing the same estimate
above a fixed dyadic cutoff and then letting the cutoff tend to infinity
gives $\pi(x)=o(x)$ which is a well known result. Two compatible classes modulo $b,u$ have at most
$N\gcd(b,u)/(bu)+1$ positive representatives up to $N$.

\begin{proposition}\label{sch-two-scales}
Let $A_1,\ldots,A_m$ be distinct positive even integers. Fix a nonempty
set $I\subseteq\{1,\ldots,m\}$ and distinct nonzero integers $c_i$ for
$i\in I$, each divisible by every prime at most $m+1$. Let $\mathcal F$
be a nonempty finite set of distinct integers $f\gs2$. Let $L$ be
divisible by $2\Delta$ and the primes dividing all $A_j-1$, let $Q\gs2$
be a power of two dividing $L$, and let $V>0$ be coprime to $L$. Put
\[
 R_j(s)=1+A_j(s-1),\quad K_f(s)=T_{2^fs},\quad e_i(g)=1+c_i g.
\]
There are arbitrarily large positive $g\equiv1\pmod Q$, with
$|e_i(g)|\gs3$, such that for each such $g$ there are cofinally many
positive $s\equiv1\pmod L$ satisfying
\[
 gV\mid s\ \ \t{and}\ \ e_i(g)\mid R_i(s)\quad(i\in I),
\]
for which the odd integers $R_j(s)D_{R_j(s)}$ are pairwise coprime and
each is coprime to $s\prod_{f\in\mathcal F}K_f(s)$. Every $R_j(s)$ is
coprime to $\Delta$, and the $K_f(s)$ are odd and pairwise coprime.
\end{proposition}

\begin{proof}
We use two successive sieves. In either sieve, each excluded event has a
prime $p$ dividing one of finitely many fixed nonzero affine forms in the
sieved variable. For variables at most $N$, apart from finitely many
zeros, $p\ls BN$ for a fixed $B$. There are only boundedly many events
per prime, so the $+1$ counting errors total $O(\pi(BN))=o(N)$.
For a fixed progression of modulus $b$, one class modulo $u$ has relative
upper density at most $\gcd(b,u)/u$.

\emph{The gauge.} Put $G=gV$. Choose $Y>m+1$ above every prime divisor of
\[
 LV\prod_jA_j(A_j-1)\prod_{j<k}(A_j-A_k)
 \prod_{i\in I}c_i\prod_{i<j,\ i,j\in I}(c_i-c_j),
\]
and above every prime divisor of $h_p$ for $p\mid V$.
Require $g\equiv1\pmod Q$ and, at every odd prime $p\ls Y$, choose
a class making $g$ and all $e_i(g)$ units. If $p\ls m+1$, only the zero
class for $g$ is excluded. Otherwise at most $1+|I|\ls m+1<p$ classes
are excluded. The Chinese remainder theorem gives a progression
$\mathcal G$ of modulus $b_g$, at whose prime divisors all $g,e_i(g)$
are units. We will enlarge $Y$ before fixing this progression.

On $\mathcal G$, the $|e_i(g)|$ are pairwise coprime, since a common
prime divides $c_j e_i-c_i e_j=c_j-c_i$. They are also coprime to
$V,L$, all slopes, offsets and slope differences. Since
$\gcd(e_i(g),g)=1$, the product $E=\prod_{i\in I}|e_i(g)|$ is coprime
to $GL$, and $G$ is coprime to $L$. For $p\mid V$, all prime divisors
of $h_p$ have been locked, so $h_p\nmid e_i(g)$ and
$p\nmid D_{e_i(g)}$.

For $p>Y$, exclude
\[
 \begin{array}{ll}
 p\mid e_j(g),\ h_p\mid e_i(g)&(i\ne j),\\
 p\mid g,\ h_p\mid e_i(g),&\\
 p\mid e_i(g),\ p\mid T_{2^fG}&(f\in\mathcal F).
 \end{array}
\]
In the first two lines, the condition modulo $h_p$ is impossible unless
$c_i$ is a unit modulo $h_p$. If $h_p$ has a prime divisor in $b_g$, it
is also impossible because $e_i(g)$ is a unit there. Otherwise the event
is at most one class modulo $ph_p$, coprime to $b_g$.
The third line requires $q_p=f+2$. Put $k_p'=k_p/\gcd(k_p,V)$; the
second condition is $k_p'\mid g$. If $k_p'$ meets $b_g$, this is
impossible; otherwise the event is at most one class modulo $pk_p'$,
again coprime to $b_g$. By Lemma \ref{sch-rank-bounds},
\[
 \frac1{h_p}<\frac{\log\lambda}{\log p}\ \ \t{and}\ \ 
 \frac1{k_p'}\ls\frac V{k_p}<\frac{V2^f\log\lambda}{\log p}.
\]
Thus the relative upper density of the bad union is at most
\[
 C_1\sum_{p>Y}\frac1{p\log p}\ \ \t{with}\ \ 
 C_1=\log\lambda\bigg(|I|^2+|I|V\sum_{f\in\mathcal F}2^f\bigg),
\]
apart from the vanishing counting error. Choose $Y$ large enough to make
this less than $1/2$, and then form $\mathcal G$. Cofinally many gauges
remain; discard finitely many to ensure $|e_i(g)|\gs3$.
For every remaining gauge,
\begin{align}
 \gcd(e_i(g),D_{e_j(g)})&=1\quad(i\ne j),\label{sch-gauge-crossed}\\
 \gcd(G,D_{e_i(g)})&=1,\label{sch-gauge-rank}\\
 \gcd(e_i(g),T_{2^fG})&=1\quad(f\in\mathcal F).
 \label{sch-gauge-pure}
\end{align}

\emph{A seed progression for the scale.} Fix such a $g$. Write
$e_i=e_i(g)$ for $i\in I$, and $e_j=1$ otherwise. Every prime of $E$
has a unique owner. Impose $s\equiv1\pmod L$. For $p\mid G$, impose
\[
 s\equiv G\pmod{p^{\nu_p(G)+1}},
\]
which fixes $\nu_p(s)=\nu_p(G)$. If $p\mid E$ is owned by $i$, impose
\[
 R_i(s)\equiv|e_i|\pmod{p^{\nu_p(|e_i|)+1}}.
\]
Since $p\nmid A_i$, this is one class for $s$ and fixes the valuation
of $R_i(s)$. It makes $s$ and all other $R_j(s)$ units, because
$p\nmid A_i-1$ and $p\nmid A_i-A_j$. At every still unlocked prime
of a slope difference, impose $s\equiv1$. The supports of conflicting
conditions are disjoint, so they define a seed progression. At a prime
of $G$, all ranks are congruent to $1-A_j$ and are units, since every
prime of $A_j-1$ belongs to $L$.

These locks imply $G\mid s$, $e_i\mid R_i(s)$,
$\gcd(R_i,R_j)=1$ for $i\ne j$, $\gcd(R_j,\Delta)=1$, and
$\gcd(s,R_j)=1$. The first gcd follows from
$A_iR_j-A_jR_i=A_i-A_j$; the last follows because a common prime
would divide $A_j-1$, while $s\equiv1\pmod L$. Strong divisibility
also makes the $D_{R_j}$ pairwise coprime.

\emph{Crossed overlaps at forced primes.} If $p\mid E$ is owned by $i$
and $j\ne i$, \eqref{sch-gauge-crossed} gives $h_p\nmid e_j$.
Choose a prime $\ell$ with $\nu_\ell(h_p)>\nu_\ell(|e_j|)$.
If $\ell$ is owned by $j$, the fixed valuation of $R_j$ prevents
$h_p\mid R_j$. If it is owned by another row, divides $G$, or is a
unit lock, then $R_j$ is a unit there. In all other cases add
$s\equiv1\pmod\ell$. Thus $p\nmid D_{R_j}$.
For $p\mid G$, the same argument using \eqref{sch-gauge-rank} excludes
$p\mid D_{R_j}$ for every $j$.
For an owner prime $p\mid e_i$ and a pure depth $f$, only the case
$q_p=f+2$ matters. By \eqref{sch-gauge-pure}, $k_p\nmid G$.
Choose $\ell$ with $\nu_\ell(k_p)>\nu_\ell(G)$. If $\ell\mid G$,
the fixed valuation of $s$ excludes $k_p\mid s$. At an owner prime or
unit lock, $s$ is a unit; otherwise add $s\equiv1\pmod\ell$.
This excludes $p\mid K_f(s)$. Each new lock sets $s$ and every rank to
units at a previously unlocked prime, so the locks are compatible.
Write the resulting progression as $s\equiv s_0\pmod{b_0}$.
Among primes of $b_0$, only primes of $G$ divide $s$ and only owner
primes divide ranks; all prohibited overlaps at these primes have been
removed.

\emph{The remaining prime tail.} Choose $Y'$ above every prime divisor
of $b_0$. For each prime $\rho\ls Y'$ not dividing $b_0$, add
$s\equiv1\pmod\rho$. Let $W'$ be their product, so the new progression
has modulus $b=b_0W'$. For $p>Y'$, the remaining bad events are
\[
 \begin{array}{ll}
 p\mid R_j(s),\ h_p\mid R_i(s)&(i\ne j),\\
 p\mid s,\ h_p\mid R_i(s),&\\
 p\mid R_j(s),\ k_p\mid s&(q_p=f+2,\ f\in\mathcal F).
 \end{array}
\]
The first condition cuts out at most one class modulo $p$. A rank
condition modulo $h_p$ is impossible if $\gcd(A_i,h_p)>1$, and is
otherwise one class. The condition modulo $k_p$ is also one class.
If the second modulus meets $W'$, the event is empty because its target
rank or $s$ is a unit at that locked prime. Otherwise it is at most one
class modulo $ph_p$ or $pk_p$, with
\[
 \gcd(b,ph_p)\ls b_0,\qquad \gcd(b,pk_p)\ls b_0.
\]
The relative upper density is therefore at most
\[
 C_2\sum_{p>Y'}\frac1{p\log p}\ \ \t{with}\ \ 
 C_2=b_0\log\lambda\bigg(m^2+m\sum_{f\in\mathcal F}2^f\bigg),
\]
again apart from the vanishing counting error. Since $b_0$ was fixed
before $Y'$, choose $Y'$ to make this less than $1/2$ and only then
form $W'$. Thus cofinally many scales survive.
The exclusions give $\gcd(R_j,D_{R_i})=1$ for $i\ne j$,
$\gcd(s,D_{R_i})=1$, and $\gcd(R_j,K_f)=1$.
Odd-index ordinates are coprime to every halftrace, and halftraces of
distinct pure depths are pairwise coprime. Together with the seed locks
these are exactly the asserted coprimalities.
\end{proof}

\section{Compiling direct and reciprocal arithmetic}\label{sec:wire-compiler}
\setcounter{equation}{0}

A \emph{wire request} consists of signed direct integers
$y_0=g,y_1,\ldots,y_{m-1}$, a subset $I$ containing $0$ of direct wires
with reciprocal partners $q_i$, and two finite lists of homogeneous linear
equations with integer coefficients and at most three positions, one on
each kind of wire. Repeated operands and zero coefficients are permitted.
The layout records labels, partner choices and ordered positions, but not
numerical coefficients. The normalized values are $v_i=y_i/g$ when
$g\ne0$. The normalized equations are the direct equations on $v_i$
and the reciprocal equations on $1/v_i$, for $i\in I$.

\begin{lemma}\label{wire-window-extensions}
Theorem \ref{thm:window-core} admits the following extensions without
changing its ranks, depths or four coordinates.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A binding may be
$r_j=1+b(r_i-1)+c(s-1)+b_0$ when $4\mid b_0$.
\item Put $Q_j=2^{d_j+2}$. In the forward assertion, the common
condition $r_j\equiv1\pmod Q$ may be replaced by
$r_j\equiv1\pmod{Q_j}$, provided every auxiliary copy lies in its own
rowwise class.
\end{enumerate}
The numerical coefficients may be chosen after the layout.
\end{lemma}
\begin{proof}
For (i), multiply \eqref{lw-binding-unit} by the fixed unit
$\lambda^{b_0}$. This introduces neither a denominator nor a support.
The two binding supports again make the difference of exponents divisible
by two coprime parents, whose product grows quadratically, while the
difference is $O(s)$. The hypothesis $4\mid b_0$ preserves the class
modulo $4$. For (ii), the oriented periods are
$4L_j=2^{d_j+2}\tau_j$. Their odd parts are pairwise coprime; their
dyadic residues agree modulo $2^{\min(d_i,d_j)+2}$. This is exactly
the compatibility needed for the row Chinese remainder theorem.
\end{proof}

\begin{lemma}\label{wire-affine-read}
Let $r\in\Z$, and let $k,b\in\Z$ be fixed. Put
$v=1+k(r-1)$, $w=2-v$, and $c=k+b-1$. Then
\begin{align*}
 D_2T_{kr+b}&=T_cD_w+(T_cT_2+\Delta D_cD_2)D_v,\\
 D_2D_{kr+b}&=D_cD_w+(T_cD_2+D_cT_2)D_v.
\end{align*}
\end{lemma}
\begin{proof}
The addition formula gives $D_2T_v=D_w+T_2D_v$. Substitute this
in $T_{v+c}=T_cT_v+\Delta D_cD_v$ and
$D_{v+c}=T_cD_v+D_cT_v$.
\end{proof}

\begin{lemma}\label{wire-direct-detector}
Let $\delta=c_1y_1+c_2y_2+c_3y_3$. For each position $i$, choose a
positive even $b_i>1+\sum_j|c_j|$, put $e_i=1+b_i y_i$, and let
$\tau_i$ be a positive odd multiple of $e_i$ with
$\gcd(\tau_i,\Delta)=1$. Put $H_i=D_{\tau_i}$. For the other positions
$j<k$, set
\[
 u_i=2b_i c_jy_j+1\ \ \t{and}\ \ 
 w_i=-2b_i c_ky_k+2c_i+1.
\]
Let $S$ be even, $S/2\equiv a_0\pmod{H_i^2}$ for every $i$,
$X=u_n(S)$, and $n\equiv e_i\pmod{2\tau_i}$. If
\begin{equation*}
 H_i^2\mid1+2\Delta X^2-T_{2e_i}-H_i(D_{u_i}-D_{w_i})
 \qquad(i=1,2,3),
\end{equation*}
then $\delta=0$. Conversely, if $\delta=0$, the test at position $i$
cuts out one class of $n$ modulo $2\tau_iH_i/|D_{e_i}|$ extending
$n\equiv e_i\pmod{2\tau_i}$.
\end{lemma}
\begin{proof}
Omit the subscript and write $n=e+2\tau z$, where $z\in\Z$.
Modulo $H^2$ the fast ordinate is $D_n$, and
\[
 \lambda^{2\tau}\equiv1+2\omega HT_\tau\pmod{H^2},\qquad
 T_{2n}\equiv T_{2e}+4\Delta HT_\tau D_{2e}z\pmod{H^2}.
\]
These expansions also hold for negative $z$, since the square of the
nilpotent term is zero modulo $H^2$. Thus the local test is equivalent to
\[
 H\mid4\Delta T_\tau D_{2e}z-(D_u-D_w).
\]
Strong divisibility and oddness give
$\gcd(H,4\Delta T_\tau D_{2e})=|D_e|$.
Since $u,w,e$ are odd,
$D_u-D_w=2T_{(u+w)/2}D_{(u-w)/2}$, whose halftrace factor is coprime
to $D_e$. Hence the local congruence is soluble exactly when
$e\mid(u-w)/2$. Here
\[
 (u_i-w_i)/2=b_i\delta-c_i e_i,
\]
and $\gcd(b_i,e_i)=1$, so a passing test gives $e_i\mid\delta$.
If not all $y_i$ vanish, choose $|y_i|=M=\max_j|y_j|$. Then
$|e_i|\gs b_iM-1>(\sum_j|c_j|)M\gs|\delta|$, so $\delta=0$.
The all-zero case is immediate. If $\delta=0$, division of the local
linear congruence by $|D_e|$ leaves a unit coefficient modulo
$H/|D_e|$, proving the stated class and period.
\end{proof}

\begin{lemma}\label{wire-reciprocal-detector}
Let $s$ be positive and odd, and let $y_i$ be nonzero signed odd divisors
of $s$, with $q_i=s/y_i$ for $i=1,2,3$. Put
$\delta=c_1q_1+c_2q_2+c_3q_3$. For each position choose a positive even
$B_i>2+\sum_j|c_j|$. For each $b\in\{B_i,2B_i\}$ choose a positive
even $A_{i,b}\mid b$, and put
\[
 \tau_{i,b}=1+A_{i,b}(s-1),\qquad e_{i,b}=1+by_i,
 \qquad H_{i,b}=D_{\tau_{i,b}}.
\]
Assume $e_{i,b}\mid\tau_{i,b}$ and
$\gcd(\tau_{i,b},s\Delta)=1$. For the other positions $j<k$, put
\[
 u_{i,b}=2c_jq_j+1\ \ \t{and}\ \ 
 w_{i,b}=-2c_kq_k+2c_i\left(b-\frac b{A_{i,b}}\right)+1.
\]
Let $S$ be even with $S/2\equiv a_0\pmod{H_{i,b}^2}$, let
$X=u_n(S)$, and impose $n\equiv e_{i,b}\pmod{2\tau_{i,b}}$.
If all six tests
\begin{equation*}
 H_{i,b}^2\mid1+2\Delta X^2-T_{2e_{i,b}}
             -H_{i,b}(D_{u_{i,b}}-D_{w_{i,b}})
\end{equation*}
hold, then $\delta=0$. Conversely, if $\delta=0$, each test cuts out
one class modulo $2\tau_{i,b}H_{i,b}/|D_{e_{i,b}}|$, extending its
synchronization class.
\end{lemma}
\begin{proof}
The local calculation in Lemma \ref{wire-direct-detector} says that the
test is soluble exactly when $e_{i,b}\mid(u_{i,b}-w_{i,b})/2$.
The difference between this half-difference and
$c_jq_j+c_kq_k-c_i bs$ is $c_i(b/A_{i,b})\tau_{i,b}$.
Also
\[
 c_jq_j+c_kq_k-c_i bs
 =\delta-c_i(q_i+bs)=\delta-c_iq_ie_{i,b}.
\]
Thus the local condition is $e_{i,b}\mid\delta$.
Put $N=c_1y_2y_3+c_2y_1y_3+c_3y_1y_2$. Then
$\delta y_1y_2y_3=sN$, and $\gcd(e_{i,b},s)=1$, so every passing
test gives $e_{i,b}\mid N$. For a fixed $i$, the two centers
$1+B_iy_i$ and $1+2B_iy_i$ are coprime, hence their product divides
$N$. Choose $|y_i|=M=\max_j|y_j|$. Then
\[
 |N|\ls M^2\sum_j|c_j|
 <(B_i-1)(2B_i-1)M^2
 \ls|(1+B_iy_i)(1+2B_iy_i)|.
\]
Hence $N=0$ and $\delta=0$. The converse and the periods follow from
the same unit linear congruence as in Lemma \ref{wire-direct-detector}.
\end{proof}

\begin{lemma}\label{wire-normalizer}
Let $s$ be positive and odd, $g\ne0$ a signed divisor of $s$, and
$g\equiv y\equiv1\pmod4$. For $f\gs2$, put
\[
 J=2^fs,\quad C=2^{f+1},\quad K=T_J,\quad k=T_{2^fg}.
\]
Define $\Phi_0(Z)=1+2\Delta Z^2$ and
$\Phi_{r+1}(Z)=2\Phi_r(Z)^2-1$. Let $S$ be even with
$S/2\equiv a_0\pmod{K^2}$, put $X=u_n(S)$, and assume
$n\equiv g\pmod{4J}$. Then
\begin{equation*}
 K^2\mid\Phi_f(X)-T_{Cg}-KD_{Cy}
\end{equation*}
implies $g\mid y$. If $g\mid y$, this test cuts out one class of $n$
modulo $4JK/k$, extending $n\equiv g\pmod{4J}$.
\end{lemma}
\begin{proof}
Write $n=g+4Jz$. Repeated doubling gives
$\Phi_f(X)\equiv T_{Cn}\pmod{K^2}$. Since
\[
 \lambda^{2J}=2K\lambda^J-1\ \ \t{and}\ \ 
 \lambda^{4J}\equiv1-4K\omega D_J\pmod{K^2},
\]
the test is equivalent to
\[
 K\mid-4C\Delta D_JD_{Cg}z-D_{Cy}.
\]
The quotient $s/g$ is odd, so $k\mid K$. Since
$D_{Cg}=2T_{2^fg}D_{2^fg}$ and $K$ is coprime to $2\Delta D_J$,
strong divisibility gives
$\gcd(K,4C\Delta D_JD_{Cg})=k$. Thus the local congruence is soluble
exactly when $k\mid D_{Cy}$.
If $g\mid y$, the quotient is odd and this divisibility follows from
the halftrace divisibility along odd multiples. Conversely put
$b=\gcd(|g|,|y|)$. Since $k$ divides $D_{Cg}$ and $D_{Cy}$, it divides
$D_{Cb}$. If $b<|g|$, write $|g|=hb$ with odd $h\gs3$ and put
$r_0=2^fb$. Binet's formula gives
\[
 0<D_{2r_0}<\lambda^{2r_0}/2<\lambda^{hr_0}/2<T_{hr_0}=k,
\]
a contradiction. Thus $g\mid y$. Division by $k$ leaves a unit linear
congruence modulo $K/k$, giving the asserted class.
\end{proof}

\begin{lemma}\label{wire-layout-primes}
The layout in Theorem \ref{thm:window-core} determines an effective
finite prime set $\Pi_0$ such that, for every later choice of binding
coefficients, measurement weights and port numerators, its slow
progression modulus $L$ can be chosen with
\[
 p\mid L\Longrightarrow p\in\Pi_0\qquad(p\text{ prime}).
\]
\end{lemma}
\begin{proof}
We may include in $\Pi_0$ the prime divisors of the parent offsets
$A_j-1$, of $2\Delta$, and of the largest dyadic row modulus.

The supports, their products and the masked-measurement degree are fixed
by the layout. Lemma \ref{lw-interpolation} introduces only primes of
$2\Delta$, regardless of the degrees and coefficients of the measurement
weights. At a mixed support $K$, the product $F^0$ of all main and other
shallow supports has no common zero with $K$ in the Laurent coordinate:
different parents would make a nonzero power of $\lambda$ a root of
unity, while supports at the same parent have different dyadic depths or
are of different ordinate and halftrace types. Laurent Bezout therefore
gives an inverse of $F^0$ modulo $K$ with a fixed integer clearing
$D_{\rm pre}>0$ depending only on the layout. The inversions of
$12F^0$ and $C_*F^0$ in \eqref{lw-bezout} may use the common clearing
$12C_*D_{\rm pre}$. Thus the prime support of every discarded constant
factor is fixed by the layout.

The remaining index locks are fixed by the depths. The modulus $\mu$
can use the preceding primes and those of the fixed halftrace enforcing
the parent-index congruences. Its exponents, and the exponents in $c_0$,
may increase with numerical data, but their prime support does not.
It remains to impose $s\equiv1$ modulo the order of $\lambda$ in the
quadratic coefficient algebra modulo $18\mu^2$. For a fixed prime $p$,
the kernel of reduction of units from modulus $p^u$ to modulus $p$ is
a $p$-group. Therefore the prime-to-$p$ part of the order modulo $p^u$
divides the order modulo $p$. The primes in all these orders lie in a
fixed finite effective set. Scalar coefficients and port numerators only
enter numerators and impose no new slow lock. Enlarge the set by the
specified parent offsets and dyadic primes to finish the proof.
\end{proof}

\begin{theorem}\label{wire-compiler}
For every wire-request layout with at least two direct rows there are
effective powers of two $Q_i\gs4$, with $Q_0=\max_iQ_i$, and a finite
effective prime set $\Pi$, all fixed before the numerical coefficients.
After specifying the coefficients, one can effectively construct a
nonempty finite list of polynomials in $\Z[h,x,\ell^*,t]$ such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every nonnegative zero of a list member induces signed integers
$y_i,q_i$ and a positive integer $s$ satisfying the requested equations,
with $g=y_0\ne0$,
\[
 g\mid y_i,\qquad y_i/g\equiv1\pmod{Q_i},\qquad
 y_iq_i=s\quad(i\in I).
\]
\item Let $v_i\in\Z$, $v_0=1$, and $v_i\equiv1\pmod{Q_i}$.
Assume $v_i$ is coprime to every prime in $\Pi$ for $i\in I$ and that
the normalized direct and reciprocal equations hold. Then one list
member realizes
\[
 y_i=gv_i,\qquad q_i=s/(gv_i)\quad(i\in I)
\]
at arbitrarily large positive $g\equiv1\pmod{Q_0}$, on cofinally many
slow scales at each such gauge, and with cofinal positive fast coordinates
at each such scale.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The layout and its finite gain choices.} Place the direct rows
$y_0=g,y_1,\ldots,y_{m-1}$ first, followed by the reciprocal rows $q_i$,
and request $y_iq_i=s$ for $i\in I$. Pad shorter equations to three
positions with repeated zero-coefficient copies of $g$ or $q_0$.
For each position of a direct equation allocate a center $e=1+by_i$
and a partner $p$, requesting $ep=\tau$ at the center's parent.
For each reciprocal position allocate the two centers of gains $b,2b$,
each with its own parent partner. Place centers, partners, affine-read
copies from Lemma \ref{wire-affine-read}, and the window's auxiliary
copies after the direct and reciprocal rows. If necessary, add
$g-g+0g=0$ so that at least one center occurs.

Reserve an ordinary port $D_\tau^2$ at each center and a distinct pure
port $T_{2^fs}^2$ for each direct row $y_i$ with $i>0$. The numbers of
rows and supports are fixed by the layout before coefficients. The window
therefore fixes decreasing depths $d_j$. Put $Q_i=2^{d_i+2}$ for the
direct rows. Because they occur first, $Q_0=\max_iQ_i$.

Choose a fixed $M_0>0$ divisible by $Q_0$, every center-parent slope,
and every prime at most one more than the number of nonzero parent rows.
After the coefficients have been supplied, choose a finite menu of more
than twice as many distinct positive multiples of $M_0$ as there are
center rows, all exceeding $2+\sum_j|c_j|$ for every requested equation.
A chart chooses one base gain at each equation position; a reciprocal
position uses that gain and twice it. The binding
$e=1+b(y_i-1)+b$ is allowed by Lemma \ref{wire-window-extensions}.

In each chart enlarge the slow lock to impose $s\equiv1$ modulo $Q_0$,
$2\Delta$ and all primes dividing parent offsets. Lemma
\ref{wire-layout-primes} shows that this changes only exponents within
the fixed prime support. On every admitted branch, each nonzero parent
$\tau=1+A(s-1)$ then satisfies
\[
 \gcd(\tau,\Delta)=1,\qquad\gcd(\tau,s)=1.
\]
For a fixed affine read $D_{kr+b_0}$ or $T_{kr+b_0}$, bind
$v=1+k(r-1)$ and $2-v$. Lemma \ref{wire-affine-read} expresses $D_2$
times that read as a linear measurement. Ordinary port moduli are coprime
to $D_2=2a_0$ by the odd-index ordinate properties. Pure ports are
coprime to $D_2$ as well: at a prime dividing $a_0$, the halftrace
recurrence gives $T_2=-1$ and $T_{2^f}=1$ for $f\gs2$.
Thus this fixed multiplier does not change the port test.

At a direct center use Lemma \ref{wire-direct-detector}; at a reciprocal
center of slope $A$ use Lemma \ref{wire-reciprocal-detector}, with
$A\mid b$ built into $M_0$. At the pure port for $y_i$, use the
measurement
\[
 T_{2^{f+1}g}+T_{2^fs}D_{2^{f+1}y_i}
\]
and the fast polynomial $\Phi_f(X)$ from Lemma \ref{wire-normalizer}.
Each compiled numerator compares $D_2F_P$ times the appropriate fast
expression with the measured value of $E$, so it is equivalent to the
displayed local test. This is one numerator per port. Centers, partners
and affine copies are row phases, and require no new coordinates.
Theorem \ref{thm:window-core} now gives one polynomial in
$h,x,\ell^*,t$ for every chart. Let $\Pi$ contain the layout-dependent
set from Lemma \ref{wire-layout-primes} and the primes of $M_0$.

\emph{Soundness.} A nonnegative zero yields genuine signed row phases
and $s>0$. The products $y_iq_i=s$ give $g\ne0$ because $0\in I$.
Every normalization port passes, so Lemma \ref{wire-normalizer} gives
$g\mid y_i$. The three direct tests and the six reciprocal tests give
their requested equations by Lemmas \ref{wire-direct-detector} and
\ref{wire-reciprocal-detector}; the latter uses
$\gcd(\tau,s\Delta)=1$. Repeated operands and zero coefficients cause
no change. Finally, the oriented row classes give
$y_i\equiv n\equiv g\pmod{Q_i}$. Since $g$ is odd, division by its
unit class gives $y_i/g\equiv1\pmod{Q_i}$.

\emph{Choosing the gains.} Now fix normalized values satisfying (ii).
They are all nonzero. A center at operand $y_i$ with base gain $b$ has
slope $bv_i$ as a function of the gauge. A reciprocal position has
slopes $bv_i,2bv_i$. Each previously chosen slope excludes at most one
menu value for a new direct center, or two for a reciprocal position.
The menu size therefore permits all center slopes to be nonzero and
pairwise distinct. Fix a chart with this choice.

Choose its slow modulus $L$ as in Lemma \ref{wire-layout-primes},
enlarging powers within its prime support to include $Q_0$, $2\Delta$
and all parent-offset primes. Put $V=\prod_{i\in I}|v_i|$. Then
$\gcd(V,L)=1$. For a center of gain $b$ on $y_i$, put $c=bv_i$.
These slopes are distinct and divisible by all required small primes.
Apply Proposition \ref{sch-two-scales} to all nonzero parent rows,
the subset of centers, and the nonempty set of pure depths. It gives
cofinally many positive gauges $g\equiv1\pmod{Q_0}$ and, at each,
cofinally many $s\equiv1\pmod L$ with
\[
 gV\mid s\ \ \t{and}\ \ 1+bgv_i\mid1+A(s-1)
\]
at every center of slope $A$. Moreover,
\begin{equation}\label{wire-scheduled-coprimalities}
 \tau_jD_{\tau_j}\text{ are pairwise coprime for }j>0\ \t{and}\ 
 \gcd\bigg(\tau_jD_{\tau_j},s\prod_fT_{2^fs}\bigg)=1.
\end{equation}
Every $\tau_j$ is coprime to $\Delta$, and the pure halftraces are
pairwise coprime.

Set $y_i=gv_i$ and $q_i=s/(gv_i)$, and fill each center by $e=1+by_i$
and its partner by $p=\tau/e$. Homogeneity gives the requested direct
and reciprocal equations. All values are integers. With $g$ fixed, direct
rows, centers and their affine copies are bounded as $s$ grows.
Reciprocal phases have slopes in absolute value at most $1/g$, and a
center partner has slope $A/|1+bgv_i|$. Their finitely many affine copies
have corresponding fixed multiples of these slopes. Taking $g$ large
and then $s$ large puts every row in $|r_j|\ls s/2-C$.

The rowwise dyadic conditions also hold. Direct rows satisfy them because
$g\equiv1\pmod{Q_0}$ and $v_i\equiv1\pmod{Q_i}$. A reciprocal row
is later than its direct row and its factors $s,g,v_i$ are all $1$
modulo its own dyadic modulus. Centers are $1$ modulo $Q_0$, as are
the appropriate parent and center residues for their partners. The copies
$1+k(r-1)$ and $1-k(r-1)$ inherit the classes of their later rows.
Lemma \ref{wire-window-extensions} therefore gives the oriented row class.

\emph{A common fast class.} Each direct or reciprocal equation is true,
so the local winding classes exist by the detector lemmas. Each
normalization class exists because $g\mid y_i$. We check their joint
compatibility explicitly. At an ordinary center with parent $\tau$,
center $e$ and $H=D_\tau$, the winding and main periods are
\[
 \frac{2\tau H}{|D_e|}\ \ \t{and}\ \ 2^{d+2}\tau.
\]
Their gcd is $2\tau$, and their residues agree modulo $2\tau$.
For different centers, or a center and a different nonzero main row,
\eqref{wire-scheduled-coprimalities} makes the odd parts coprime.
A center winding period is also coprime in its odd part to the row-zero
period. The common dyadic residues agree by the rowwise conditions.

At a pure depth $f$, put $K_f=T_{2^fs}$ and $k_f=T_{2^fg}$. Its period
is $2^{f+2}sK_f/k_f$ and its class extends
$n\equiv g\pmod{2^{f+2}s}$. It agrees with the row-zero class on
their full gcd. For two pure depths $f,f'$, the halftraces $K_f,K_{f'}$
are coprime, so the gcd of their periods is
$2^{\min(f,f')+2}s$, on which both residues are $g$.
Finally \eqref{wire-scheduled-coprimalities} makes the odd part of each
pure period coprime to all nonzero main and winding periods, and the
dyadic residues again agree. The generalized Chinese remainder theorem
therefore gives one class, with cofinally many positive $n$, satisfying
every main, winding and normalization condition.

All these classes depend only on the slow data and row phases, since
the detector lemmas use only the prescribed trace residues at their
ports. At the trace determined by the exact residual, every local port
test holds for $n$ in the common class. The extra-port coverage in
Theorem \ref{thm:window-core} now supplies cofinal fast coordinates and
their single ordered choice and terminal certificate. This proves (ii).
\end{proof}

\section{A direct arithmetic reduction}\label{sec:direct-reduction}
\setcounter{equation}{0}

We now apply the preceding compiler directly to a polynomial equation of
arbitrary finite arity. The source variables are signed integers. All the
auxiliary quantities in the arithmetic construction below are normalized
wire values; they are encoded by row phases and are not additional
unknowns of the final polynomial.

\begin{proposition}\label{arith-direct-reduction}
For every nonconstant $F\in\Z[Z_1,\ldots,Z_m]$, $m\in\zp$, one can
effectively construct a finite nonempty list of wire requests to
Theorem \ref{wire-compiler} such that
\[
 \text{an integral trajectory passes a request}
 \Longrightarrow F(Z_1,\ldots,Z_m)=0
\]
for its recovered integers $Z_i$. Conversely, every integral zero of
$F$ supplies admissible normalized values for one request. This request
has realizations at arbitrarily large positive gauges and, at each
sufficiently large admissible gauge, at cofinally many slow scales, with
\[
 |r_i|\ls s/4\qquad\text{for every row }i.
\]
\end{proposition}

\begin{proof}
Let $d$ be the positive total degree of $F$.

\medskip
\noindent{\it Choosing the layout before the numerical coefficients.}
Reserve a normalized gauge of value $1$. Reserve raw and promoted input
wires $R_i,X_i$ for $1\ls i\ls m$, and enough multiplication blocks to
compute every monomial of degree at most $d$ in the promoted inputs.
The constant monomial uses the normalized gauge. Reserve the square,
midpoint, shifted-term and accumulator wires described below. Only the
three denominator wires of each square block, together with the gauge,
are marked for reciprocal use. This specifies the labels, reciprocal
partners and ordered positions of the wire equations, without specifying
their numerical coefficients.

Apply the layout assertion of Theorem~\ref{wire-compiler}. Let $Q_j$
be the power of two assigned to each direct wire, let $Q$ be their
maximum, and let $\Pi$ be the resulting finite set of primes. Choose
$M\in\zp$ such that
\[
 2Q\mid M\ \ \t{and}\ \ 2p\mid M\quad(p\in\Pi).
\]
In particular, $8\mid M$, and $M/2$ is divisible by every $Q_j$ and
every prime in $\Pi$. The symbol $Q_{R_i}$ denotes the period assigned
to the raw input wire $R_i$.

For each input, impose
\begin{equation}\label{arith-input}
 Q_{R_i}(X_i-1)=M(R_i-1).
\end{equation}
All equations in this proof are equations on normalized values.
Replacing each occurrence of the constant $1$ by the gauge makes them
homogeneous equations on direct wires. Each such equation has at most
three positions. The reciprocal equations are homogeneous from the
outset.

\medskip
\noindent{\it Square and multiplication blocks.}
A square block with input $A$ has wires $U,V,W,B$ and equations
\begin{equation}\label{arith-square-direct}
 U=A-M,\qquad V=A+M,\qquad B=W+M^2,
\end{equation}
together with
\begin{equation}\label{arith-square-reciprocal}
 \frac1U-\frac1V-\frac{2M}{W}=0.
\end{equation}
The wires $U,V,W$ have reciprocal partners and hence are nonzero on
every compiler trajectory. Multiplying
\eqref{arith-square-reciprocal} by $UVW$ gives
\[
 (V-U)W=2MUV.
\]
Since $V-U=2M\ne0$, we obtain
\[
 W=UV=A^2-M^2,\qquad B=A^2.
\]
Thus the square block is exact in the reverse direction without any
congruence hypothesis.

For inputs $U_0,V_0$, a multiplication block has a midpoint $A$,
square outputs $S_U,S_V,S_A$, an average $B_0$ and an output $P_0$.
Use three square blocks and impose
\begin{equation*}
 2A=U_0+V_0,\qquad
 2B_0=S_U+S_V,\qquad
 P_0+B_0=2S_A.
\end{equation*}
Then
\[
 P_0=2\left(\frac{U_0+V_0}{2}\right)^2
       -\frac{U_0^2+V_0^2}{2}=U_0V_0.
\]

\medskip
\noindent{\it Computing the source polynomial.}
Define
\begin{equation*}
 F_M(X_1,\ldots,X_m)
 =M^d F\left(\frac{X_1-1}{M},\ldots,
             \frac{X_m-1}{M}\right).
\end{equation*}
This polynomial has integer coefficients. In the fixed list
$\mu_1,\ldots,\mu_J$ of all monomials of degree at most $d$, write
\[
 F_M=\sum_{j=1}^J a_j\mu_j,
\]
retaining zero coefficients. Use the multiplication blocks to compute
the monomial wires. Put $S_0=1$ and impose, for $1\ls j\ls J$,
\begin{equation}\label{arith-accumulators}
 A_j^{\rm term}=1+a_j(\mu_j-1),\qquad
 2B_j^{\rm mid}=S_{j-1}+A_j^{\rm term},\qquad
 2B_j^{\rm mid}=S_j+1.
\end{equation}
The final equation is
\begin{equation}\label{arith-final-accumulator}
 S_J=1-\sum_{j=1}^J a_j.
\end{equation}
Indeed, \eqref{arith-accumulators} gives
\[
 S_J=1+\sum_{j=1}^J a_j(\mu_j-1),
\]
so \eqref{arith-final-accumulator} is equivalent to $F_M=0$.
All numerical coefficients have now been specified, after the layout,
the periods and the exceptional prime set were fixed.

\medskip
\noindent{\it Forward admissibility.}
Let $Z=(Z_1,\ldots,Z_m)\in\Z^m$ satisfy $F(Z)=0$. Set
\[
 R_i=1+Q_{R_i}Z_i\ \ \t{and}\ \  X_i=1+MZ_i.
\]
The raw input lies in its assigned residue class, and each promoted
input is $1$ modulo $M$.

Suppose the inputs of a multiplication block are $1$ modulo $M$.
Its midpoint $A$ is integral and is $1$ modulo $M/2$. The squares
$S_U,S_V$ are $1$ modulo $2M$, so $B_0$ is integral and is $1$ modulo
$M$. Also $S_A=A^2$ is $1$ modulo $M$. Consequently the product output
$P_0=U_0V_0$ is $1$ modulo $M$, and every auxiliary value of the block
is $1$ modulo $M/2$. In each square block, its input is $1$ modulo
$M/2$, so the values in \eqref{arith-square-direct} and
$W=A^2-M^2$ are also $1$ modulo $M/2$. In particular, $U,V,W$ are
nonzero and are coprime to every prime of $\Pi$.

Induction over the multiplication blocks shows that every monomial
wire is $1$ modulo $M$. The shifted terms and the accumulators are
$1$ modulo $M$, and each $B_j^{\rm mid}$ is integral and is $1$ modulo
$M/2$. Thus every nonraw wire belongs to its assigned $Q_j$-class,
and every marked reciprocal wire is coprime to all primes in $\Pi$.
Since
\[
 F_M(X)=M^dF(Z)=0,
\]
the final accumulator equation holds. The forward assertion of
Theorem~\ref{wire-compiler} therefore applies.

We record the stronger size assertion needed later. Fix these normalized
wire values and select an admissible gauge $g$ as in the proof of the
compiler. As the slow scale $s$ grows, direct wires and center phases
are bounded for fixed $g$. Reciprocal phases have absolute slope at most
$1/g$. A center partner with parent slope $A_0$ has slope
$A_0/|1+bgv_i|$, where $b$ is its fixed nonzero gain and $v_i$ its
fixed nonzero normalized operand. The finitely many affine copies have
the corresponding fixed multiples of these slopes. All these slopes
tend to zero as $g$ tends to infinity. We may consequently first take
an admissible $g$ sufficiently large and then a permitted $s$
sufficiently large to obtain $|r_i|\ls s/4$ for every row. Cofinality
in the compiler gives arbitrarily large such gauges and cofinally many
such scales.

\medskip
\noindent{\it Reverse exactness.}
Suppose one of the resulting requests is realized on an integral
compiler trajectory. Divide the induced direct wires by their
nonzero gauge. Homogeneity gives all the displayed direct equations
on normalized integers. A marked reciprocal partner is a common
nonzero factor times the reciprocal of its normalized direct wire.
Thus the homogeneous reciprocal equations yield
\eqref{arith-square-reciprocal}.

The raw-wire residue condition makes
\[
 Z_i=\frac{R_i-1}{Q_{R_i}}
\]
an integer, and \eqref{arith-input} gives $X_i=1+MZ_i$. Exactness of
the square and multiplication blocks identifies all monomial wires
with $\mu_j(X)$. The accumulator equations give $F_M(X)=0$, so
$M^dF(Z)=0$ and $F(Z)=0$. This proves the asserted equivalence.
\end{proof}

\begin{remark}\label{arith-finite-alternative}
For a fixed finite list of polynomial certificates $C_1,\ldots,C_r$
on the same witness domain, the product $\prod_{j=1}^r C_j$ has a
zero exactly when at least one certificate has a zero. Thus a finite
alternative introduces no additional unknown. We use this observation
for both witness domains in the uniform construction below.
\end{remark}

\section{Positive moduli with an odd parameter}\label{sec:positive-moduli}
\setcounter{equation}{0}

We shall use arithmetic purity of strong approximation in the precise
form of Cao and Huang \cite[Theorem~1.7]{CH20}: a semisimple simply
connected $\Q$-simple group containing a three-dimensional semisimple
simply connected subgroup with noncompact real points satisfies
arithmetic purity of strong approximation off the real place. Thus an
open subset whose complement has codimension at least two has strong
approximation off that place. In the application below the subgroup is
the group itself.

\begin{lemma}\label{lem:primitive-quadric}
Let $c,P\in\Z^+$ with $64\mid c$. There are integers $\alpha,\beta,q$
such that
\begin{equation}\label{eq:primitive-quadric}
\begin{gathered}
 \alpha^2+\beta^2=1+cq^2,\qquad q\equiv1\pmod2,\\
 \gcd(\alpha,\beta)=1\ \ \t{and}\ \ \gcd(1+cq^2,P)=1.
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Consider the nondegenerate quadratic form
$Q(A,B,T)=A^2+B^2-cT^2$, the affine quadric $X:Q=1$, and
$e=(1,0,0)\in X(\Q)$. Let $G=\operatorname{Spin}(Q)$, with its
usual action on $X$, and write $\pi(g)=ge$. This is a smooth surjective
morphism of varieties over $\Q$ with one-dimensional geometric fibres.
The group $G$ is three-dimensional, semisimple, simply connected and
$\Q$-simple. The real signature of $Q$ is $(2,1)$, so $G(\R)$ is
noncompact.

Let $Z\subset X$ be given by $A=B=0$. It consists of two geometric
points. Thus $D=\pi^{-1}(Z)$ has codimension two in $G$. The theorem
just cited applies to $G^\circ=G\setminus D$.

We specify a local lift at $2$ whose image has odd third coordinate.
Write $c=64k$. Hensel's lemma applied to
$s+16s^2=k$ gives $s\in\Z_2$. Then
\[
 u=1+32s,\qquad u^2=1+c,\qquad w=(u,0,1)\in X(\Z_2).
\]
For a vector $v$ with $Q(v)\ne0$, let $\tau_v$ be its orthogonal
reflection. The isometry $\tau_w\tau_{e+w}$ sends $e$ to $w$.
Its spinor norm is
\[
 Q(w)Q(e+w)=2(u+1)=4\frac{u+1}{2}.
\]
The last factor belongs to $1+16\Z_2$ and is a square in $\Q_2$.
Hence this isometry lifts to $G(\Q_2)$. More explicitly, in the even
Clifford algebra choose $r\in\Q_2$ with $r^2=2(u+1)$; the element
$w(e+w)/r$ is a spin lift. Choose a sufficiently small open
neighborhood of this lift whose images have integral coordinates,
$A\in\Z_2^*$ and $T\in1+2\Z_2$.

At each odd prime $p\mid P$, choose a neighborhood of the identity
whose images have integral coordinates, $A\in\Z_p^*$ and
$T\in p\Z_p$. The resulting norm $A^2+B^2=1+cT^2$ is $1$ modulo
$p$. Choose a finite set $S$ containing these primes and all primes
dividing $2c$. Enlarge $S$ so that $G,G^\circ,X,X\setminus Z$ have
compatible smooth models over $\Z[S^{-1}]$, the open embeddings and
$\pi$ extend to these models, and the latter open model is the
complement of the locus $A=B=0$. In particular, outside $S$ the orbit
map sends $G^\circ(\Z_p)$ into $(X\setminus Z)(\Z_p)$.
At any remaining prime of $S$, use a small identity neighborhood whose
image is integral and has $A$ a unit. Outside $S$, require membership
in $G^\circ(\Z_p)$ in these models. These sets are nonempty: the
identity lies in $G^\circ(\Z_p)$ at every such prime. Their product,
together with any nonempty real neighborhood in $G^\circ(\R)$, is
a nonempty adelic open set.

Strong approximation for $G^\circ$ off the real place supplies a
rational point in all the prescribed finite-place neighborhoods.
Its image $(\alpha,\beta,q)$ is integral at every prime and therefore
belongs to $\Z^3$. At every prime the pair $(\alpha,\beta)$ generates
the unit ideal: this follows from the unit condition at $S$ and, outside
$S$, from membership in $(X\setminus Z)(\Z_p)$. Hence
$\gcd(\alpha,\beta)=1$. The condition at $2$ makes $q$ odd and
$1+cq^2$ odd, and the conditions at the odd primes dividing $P$ give
the remaining assertion of \eqref{eq:primitive-quadric}.
\end{proof}

\begin{proposition}\label{prop:positive-modulus}
Let $A\in\Z$ and $U\in\Z^+$, with $24\mid U$. Put
\begin{equation*}
 D=4A+2,\qquad q=2v+1,\qquad N=1+4DU^2q^2.
\end{equation*}
Then
\[
 A\gs0\quad\Longleftrightarrow\quad
 \exists v\exists r\,[N\mid r^2+1].
\]
If $A\gs0$, the integers $v,r$ can in addition be chosen so that
$\gcd(N,P)=1$ for any prescribed $P\in\Z^+$.
\end{proposition}

\begin{proof}
If $A\gs0$, then $c=4DU^2$ is positive and divisible by $64$.
Apply Lemma \ref{lem:primitive-quadric}. With $N=1+cq^2$,
the equality $\alpha^2+\beta^2=N$ and
$\gcd(\alpha,\beta)=1$ imply $\gcd(\beta,N)=1$.
Choose $r\equiv\alpha\beta^{-1}\pmod N$ and put $v=(q-1)/2$.
Then $N\mid r^2+1$, with the requested coprimality.

If $A<0$, then $D\ls-2$ and $q$ is a nonzero odd integer. Thus
$N<0$ and $|N|\equiv3\pmod4$. If $N\mid r^2+1$, every prime
dividing $|N|$ would be $1$ modulo $4$, since $|N|$ is odd and $-1$
is a square modulo each such prime. This would give
$|N|\equiv1\pmod4$, a contradiction.
\end{proof}

\section{Uniform representations with a free input}\label{sec:uniform-input}
\setcounter{equation}{0}

We keep the represented integer $a$ free throughout the construction.
We use a fixed arithmetic source with an internal input, a polynomial
Lucas base $A(a)$, and a condition which forces the internal input to
equal a prescribed polynomial in $a$. All unit powers used to build
the output have fixed exponents. Parameter-dependent periods are used
only to choose witnesses in the forward proof.

\subsection{Polynomial bases and integral branch certificates}


\begin{lemma}\label{uni-rational-certificate}
For $r=0$ in Lemma \ref{lem:branch-certificate}, retain monic root
equations over $\Z[p]$ and allow
\[
 \mathfrak A,E_j,\delta_\nu,\eta_\nu
 \in\Z[p,\mathbf Z,D(p)^{-1}],\qquad
 D(p)\ne0\quad(p\in\Z^m),
\]
where $\mathbf Z$ denotes the root coordinates and all powers of $D$
are fixed. On integral root trajectories, assume
\[
 \mathfrak A,E_j,\delta_\nu,\eta_\nu\in\Z\ \ \t{with}\ \ \delta_\nu>0,
\]
and assume that common prime divisors of distinct $\delta_\nu$ lie
in a supplied finite set. On every complex root trajectory at integer
parameters require $\delta_\nu\ne0$. Then that lemma and Corollary
\ref{cor:unsigned-branch-certificate} apply with the same final variables.
\end{lemma}

\begin{proof}
The valuation argument merging the divisibilities in
\eqref{eq:branch-divisibilities} uses only their integer values on
integral trajectories and is unchanged.  Denote the resulting expressions
by $\Pi,\Omega$, and the terminal sign by $\mathfrak A$.  Choose a fixed
power $D_0$ of $D$ which clears $\mathfrak A,\Pi,\Omega$.  The roots
are still algebraic integers.  If the rank of the monic algebra is $n$,
choose an integer polynomial $\rho\gs2$ bounding the moduli of the roots,
$\mathfrak A,\Pi,\Omega,D_0\mathfrak A,D_0\Pi,D_0\Omega,D_0$ on every
complex branch.  The recursive polynomial root bound in the proof of
Lemma \ref{lem:branch-certificate} gives such a $\rho$.

A nonzero difference of root coordinates is an algebraic integer.
A nonzero difference of two $\mathfrak A$-values becomes one after
multiplication by $D_0$.  Their field degrees are at most $n^2$.
The norm bounds therefore permit
\[
 K=(2\rho)^{n^2+2}.
\]
The nonzero algebraic integer $D_0\Pi$ also gives
\[
 |\Pi|\gs\rho^{-n}\ \ \t{and}\ \ |\Omega/\Pi|\ls\rho^{n+1}.
\]
Use $Q_0=\rho^{n+2}$ in the original formulas for $B_0,\Gamma,V,U$.
They are still integer polynomials in the parameters.  The expression
\[
 \Theta=(2\mathfrak A+1)U+V\Gamma+\Omega/\Pi
\]
separates all complex root trajectories by exactly the same two
comparisons as in the original proof.  Its rationality forces every
root coordinate to be rational and hence integral.  On an integral
trajectory all the side expressions are integers by hypothesis.
Consequently integrality of $\Theta$ certifies the divisibilities, and
its sign certifies $\mathfrak A\gs0$.

Multiply the terminal equation and each additional equality by a
sufficient fixed power of $D$.  This does not change their zero sets
at any integer parameter value.  Their multiplication matrices in the
original monic finite free algebra now have integer-polynomial entries.
The sum of squares of their maximal minors is the required polynomial.
For the unsigned conclusion, use $\mathfrak A=0$ and
$\Theta_0=V\Gamma+\Omega/\Pi$, as in Corollary
\ref{cor:unsigned-branch-certificate}. The same separation and
clearing argument applies. 
\end{proof}

\begin{lemma}\label{uni-rank-four-norm}
In Lemma \ref{uni-rational-certificate}, suppose the root equations are
\[
 Y^2=f(p)\ \ \t{and}\ \ W^2=g_0(p)+g_1(p)Y,
\]
with no additional equalities. If the cleared terminal equation is
\[
 E_0=\alpha+\beta Y+(\gamma+\delta Y)W,
\]
one may take the certificate
\[
 J=\det(m_{E_0})=A_0^2-fA_1^2,
\]
where $m_{E_0}$ is multiplication by $E_0$ in the rank-four root
algebra and
\begin{align*}
 A_0&=\alpha^2+\beta^2f-(\gamma^2+\delta^2f)g_0
                          -2\gamma\delta g_1f,\\
 A_1&=2\alpha\beta-(\gamma^2+\delta^2f)g_1
                          -2\gamma\delta g_0.
\end{align*}
\end{lemma}

\begin{proof}
The algebra is free with basis $1,Y,W,YW$.  Let $E_0$ be the terminal
equation after clearing its fixed parameter denominator.  The
determinant of multiplication by $E_0$ vanishes at a parameter
specialization exactly when $E_0$ is not a unit in the specialized
finite complex algebra.  This holds exactly when $E_0$ vanishes on
one of its complex root branches.  The separation and integrality
argument of Lemma \ref{uni-rational-certificate} then applies
unchanged.  There are no additional equalities, so the maximal-minor
construction in that lemma gives $\det(m_{E_0})^2$. Replacing this
square by $\det(m_{E_0})$ preserves its zero set.
Taking the norm first in $W$ gives $A_0+A_1Y$, and taking the norm
in $Y$ gives the displayed expression for $J$.  These are polynomial
identities, so they also hold at specializations with repeated roots.
\end{proof}

\begin{lemma}\label{uni-support-specialization}
The support layout in Theorem \ref{thm:window-core} can be chosen so
that there is a nonzero polynomial $V_0(A)\in\Z[A]$ with
$V_0(0)\ne0$ having the following properties.  Its prime factors include
all factors needed for the symbolic mixed-support Bezout clearings,
the seed halftraces, $\Delta=A^2-1$, and all fixed layout constants.
For all sufficiently large integer $A$, it is nonzero.  There is a
fixed positive integer $N$ such that, for every fixed positive integer
$e$, a fixed power of $V_0(A)$ times $N$ is a period of
$\lambda=A+\sqrt{A^2-1}$ modulo $V_0(A)^e$ in the quadratic coefficient
algebra.  All prime factors of that period divide $V_0(A)$.
The polynomial $V_0$ and its prime support are chosen before numerical
binding coefficients or measurement weights.
\end{lemma}

\begin{proof}
Fix all rows first, with labels $0,\ldots,m-1$.  In addition to making
the shallow depths $f\gs2$ distinct, make their effective depths $f+i$
distinct and greater than $m$.  These finitely many restrictions can be
met successively.  Choose the common main effective depth
$d_i+i=d_*+m-1$ larger than all of them, and choose every main actual
depth larger than every shallow actual depth.  Increase $d_*$ further
as required by the original window inequalities.

In the Laurent coordinate $z=R+\omega H$, a halftrace support at
$(i,f)$, up to an invertible factor, is
\[
 z^{2^{f+i+1}}+\lambda^{2^{f+1}(2^i-1)};
\]
an ordinary ordinate support at row $i$ is
\[
 z^{2^{i+1}}-\lambda^{2(2^i-1)}.
\]
At $A=0,\omega=\mathrm i,\lambda=\mathrm i$, the former becomes
$z^{2^{f+i+1}}+1$.  Its roots have exact order $2^{f+i+2}$.
For $i\gs1$ the latter becomes $z^{2^{i+1}}+1$, with root order
$2^{i+2}$; row zero gives $z^2-1$.  Thus each mixed target support
has no common root at $A=0$ with any other shallow support, any main
support, or any ordinary support.  Powers of a support do not affect
this assertion.  No inverse between two main supports is needed, and
we do not include their resultant.

For binomials $z^r-u,z^t-v$, with $d=\gcd(r,t)$, the resultant is,
up to sign,
\[
 (u^{t/d}-v^{r/d})^d.
\]
Here its nonconstant factors, up to units, are $1-\lambda^b$ or
$1+\lambda^b$ for fixed nonzero integers $b$.  Their norms have the
form $2\pm2T_b(A)$.  Laurent division, conjugation and multiplication
by a fixed power of $2\Delta$ give the required integer-polynomial
Bezout identities.  Since the relevant specialized resultants are
nonzero at $A=0$, their norm clearings can be chosen nonzero there.
The interpolation clearing introduces only powers of $2\Delta$,
regardless of the numerical weights.  These powers may be increased
after the weights are specified.

Collect these factors, all seeds $T_{2^f}(A)$, $\Delta$, and the
fixed layout factors in $V_0$.  At a good prime dividing a resultant
factor, the order of $\lambda$ divides $2|b|$ for one of the fixed
integers $b$.  Indeed the two components in the split quadratic algebra
are inverse, so a relation in one component gives the same relation
in the other.  At a prime dividing a seed, the order divides
$2^{f+2}$.  Choose a fixed $N$ containing these bounds.  For every
fixed constant prime $p$ also include $p(p^2-1)$ in $N$.
The prime factors thereby added admit a finite closure: take all primes
up to a fixed bound at least $3$ containing the initial primes;
the factors of $p-1$ and $p+1$ introduce no larger prime.
Include this finite constant set in $V_0$.

At a prime dividing $2\Delta$, the order modulo that prime divides
$2p$, apart from an inessential fixed factor at $p=2$.  The latter
factor can be included in $N$.  Lifting a unit from modulus $p$ to
$p^k$ adds only a power of $p$, since $(1+pv)^{p^{k-1}}=1$
modulo $p^k$.  Consequently a fixed sufficiently high power of
$V_0(A)$ times $N$ is the asserted period.  The fixed prime factors
of $N$ have already been inserted in $V_0$.

Finally, the symbolic Bezout relations have no real specialization
zero for $A>1$ except zeros of their chosen clearing polynomials;
these polynomials have only finitely many integer zeros.  A fixed
lower bound on $A$ avoids them.  Squaring factors if necessary makes
the chosen clearings positive there and preserves $V_0(0)\ne0$.
\end{proof}

\begin{lemma}\label{uni-slow-parameter}
Let $A=A(a)\in\Z[a]$ satisfy $A(a)\gs3$ at every integer $a$.
Let $V(a)>0$ be an integer polynomial, divisible by
$\Delta=A(a)^2-1$.  Fix an even integer $C\gs2$.  With one integer
parameter $h$ and one monic root $Y$, put
\[
 U=V(a)h,\qquad Y^2=1+\Delta U^2,\qquad
 \lambda(Y+\omega U)^C=R+\omega H.
\]
Then $H,R$ are integer polynomials in $a,h,Y$, and on every integral
trajectory
\[
 (R,H)=(T_s,D_s),\ \ s=1+Cj\quad(j\in\Z),
 \ \ R\equiv A\pmod V,\ \ H\equiv1\pmod V.
\]
On every complex trajectory at integer parameters, $R>0$, $H\ne0$,
all halftrace supports are positive and all ordinary ordinate supports
are nonzero.

If $C$ contains the fixed parent congruences and $V$ is a sufficiently
high fixed power of $V_0(A(a))$ from Lemma
\ref{uni-support-specialization}, then all parent coprimalities and
slow locks hold automatically on every integral trajectory.
There is an effective positive parameter polynomial $L(a)$ whose
prime factors divide $V_0(A(a))$, such that every positive
$s\equiv1\pmod{L(a)}$ is represented by this parameterization.
\end{lemma}

\begin{proof}
The norm is $R^2-\Delta H^2=1$.  On an integral trajectory the Pell
description gives
\[
 Y+\omega U=\varepsilon\lambda^j\ \ \t{with}\ \varepsilon\in\{1,-1\}.
\]
The even power removes $\varepsilon$.  Also, $U\eq0\pmod V$ and
$Y^2\eq1\pmod{V^2}$, so $(Y+\omega U)^C\eq1\pmod V$ in the
quadratic coefficient algebra.  This proves the asserted locks.

At arbitrary integer parameters both roots $Y$ are real and
$Y+\omega U$ is a nonzero real unit.  Its even power is positive, so
$R>0$.  If $H=0$, that positive unit would give
$\lambda(Y+\omega U)^C=1$, and hence
\[
 |U|=\frac{\lambda^{1/C}-\lambda^{-1/C}}{2\omega}<1.
\]
The integer $U$ would be zero, whereas $U=0$ gives
$\lambda(Y+\omega U)^C=\lambda$, a contradiction.
For row $i$ the parent unit equals
\[
 \lambda^{1-2^i}(R+\omega H)^{2^i}
 =\lambda(Y+\omega U)^{C2^i}.
\]
If its ordinate vanished, positivity would again make it $1$ and
give the same contradiction with $C2^i$ in place of $C$.
Every halftrace used is the halftrace of a positive even power of
a real nonzero unit and is positive.

Take $C$ divisible by $4$, the required fixed dyadic periods, all
nonzero slope differences and all parent offsets.  Since $s$ is odd,
$D_s\equiv s\pmod\Delta$; the automatic lock gives
$s\equiv1\pmod\Delta$.  The indices
$\tau_i=1+2^i(s-1)$ are therefore pairwise coprime and are coprime
to $s\Delta$ for $i>0$.  The usual dyadic-order argument separates
all halftrace depths from each other and from odd-index ordinates.
These statements hold for negative $s$ as well, using absolute
indices for gcds.

Choose $V=V_0(A)^{2e}$ sufficiently large for all clearings and locks.
Lemma \ref{uni-support-specialization} supplies a period
$P(a)=N V_0(A(a))^{e'}$ divisible by the required fixed modulus,
with $V\mid D_j$ whenever $P(a)\mid j$.  Put $L=CP$,
including the fixed primes of $C$ in $V_0$ beforehand.  Given
$s=1+CPk>0$, take $j=Pk$, $h=D_j/V$ and $Y=T_j$.
This gives the asserted representation.  All exponents are fixed.
\end{proof}

\begin{lemma}\label{uni-whole-seed}
With the automatic locks of Lemma \ref{uni-slow-parameter}, the
mixed-support construction can use the full seed
\[
 \rho_K(A)=T_{2^f}(A)
\]
at every mixed support $K=T_{2^f\tau}$.  It then has a single
fixed rational expression for its inverse, and loses no odd part
of the parent index.  All parameter denominators can be handled
by Lemma \ref{uni-rational-certificate}.
\end{lemma}

\begin{proof}
Choose integer-polynomial Bezout data
\[
 G_KA_K\equiv\delta_K(A)\pmod K\ \ \t{and}\ \ 
 F_KC_K\equiv\delta_K(A)\pmod K,
\]
with $\delta_K(A)>0$ in the chosen range.  Make $V$ divisible by
$\rho_K^2\delta_K$ for every mixed $K$.  Since the locked conic
point is $(H,R)=(1,A)$ modulo $V$, we have
\[
 K\equiv\rho_K\pmod{\rho_K^2\delta_K}.
\]
Thus, on every integral slow trajectory,
\[
 K'=K/\rho_K\in\Z^+,\qquad K'\equiv1\pmod{\rho_K\delta_K},
 \qquad I_K=\frac{1-K'}{\delta_K}\in\Z.
\]
In particular $\delta_K I_K\equiv1\pmod{K'}$ and
$\gcd(K',\rho_K)=1$.  The expression for $I_K$ has only a
known parameter denominator and fixed exponents.

The order of $\lambda$ modulo $\rho_K$ is exactly $2^{f+2}$;
its order modulo $K$ is exactly $2^{f+2}|\tau|$.
The exact-order argument in the original window proof applies to
every integer base in the chosen range.  Chinese remaindering gives
\[
 |\tau|\mid\operatorname{ord}_{K'}(\lambda).
\]
Consequently $\lambda^{2(P-k)}=1$ modulo $K'$ implies
$\tau\mid P-k$, since $\tau$ is odd.  This replaces the old
parameter-dependent loss from a discarded constant factor by the
full odd parent.

Keep the raw supports in interpolation and in the window.  Only the
mixed product test uses $K'$.  Use the same formulas for $Y_K$ and
the fast halftrace $T_0$, with the inverse $I_K$ just defined.
They are rational functions with known parameter denominators and
are integers on all integral slow trajectories.  Moreover $K'\gs1$
there, so
$y+K'(y^2+1)>0$ for real $y$, and the positive lower bound for
the programmed halftrace is unchanged.

Let $F_0(a)>0$ clear the fixed parameter denominators of $T_0$.
Keep the monic fast equation
\[
 W^2=F_0^2+\bigl((F_0T_0)^2-F_0^2\bigr)X^2.
\]
On an integral trajectory $(W/F_0)^2$ is an integer.
The rational number $W/F_0$ is therefore an integer.  Use it
directly in the side expressions.  For example the fast sign test
is $3\mid W/F_0-1$, and a mixed product test is
$K'\mid W/F_0-T_{2k}$.  Binding tests similarly use the
integer-valued rational ordinates of their fixed unit powers.
The old powers of $F_0$ no longer occur in divisibility denominators.

On every integral slow trajectory the raw supports of distinct
depths are coprime, and the ordinary ports are pairwise coprime by
the automatic parent locks.  The new $K'$ divides its raw support.
All additional constant denominators contribute only fixed primes.
Nonvanishing on complex trajectories follows from Lemma
\ref{uni-slow-parameter} and $\rho_K,\delta_K,F_0\ne0$.
Thus Lemma \ref{uni-rational-certificate} applies.  In particular
the variable prime factors of $F_0(a)$ cause no new intersection
between divisibility denominators.
\end{proof}

\begin{lemma}\label{uni-source-units}
Fix $F(a,Z_1,\ldots,Z_r)\in\Z[a,Z]$.  Its source arithmetic
program can be chosen so that, for every fixed source solution
$(a,Z)$ and every finite set of primes, its marked normalized
reciprocal operands are simultaneously units at those primes.
This choice leaves the external input represented by
$u=1+M(a+1)$ and does not add final variables.
\end{lemma}

\begin{proof}
Use the fixed source polynomial
\[
 F(A^+-A^--1,Z_1^+-Z_1^-,\ldots,Z_r^+-Z_r^-).
\]
Given a source solution, write
\[
 A^+=t_0+a+1,\quad A^-=t_0,\qquad
 Z_i^+=t_i+Z_i,\quad Z_i^-=t_i.
\]
All $t_i$ are free internal translations.  Apply the raw and promoted
input construction to all these variables.  If the promoted input
pair is denoted by $X_0^\pm$, append
\[
 2b=X_0^++1,\qquad 2b=X_0^-+u.
\]
These are three-position equations, $b$ is unmarked, and they give
$X_0^+-X_0^-+1=u$.  Conversely $u=1+M(a+1)$ recovers the
original input $a$ from the difference of the two raw source
coordinates.

The constant monomial uses the gauge $1$.  Compute every positive
degree monomial using positive degree factors, without a multiplication
block having $1$ as an operand.  The only marked values are $1$ and,
for each square input $B$,
\[
 B-M,\qquad B+M,\qquad B^2-M^2.
\]
Here $B$ is a positive degree monomial value or the midpoint of two
such values.  Fix a monomial ordering on the translations.
A monomial in promoted inputs has leading coefficient a power of $M$.
A midpoint has leading coefficient such a power or half such a power:
if its two leading monomials agree, their degrees and coefficients
agree, and otherwise the larger leading monomial survives.
No leading coefficient depends on $a,Z$.  If there are no square
blocks, the sole marked value is $1$ and the conclusion is immediate.
Otherwise the product of all nonconstant marked values has positive
degree and a leading coefficient whose prime factors divide $2M$.
Let $D$ bound its total translation degree.

Choose $M/2$ divisible by the required row periods and all primes
at most $D$, as well as the fixed layout factors.
At $p\mid M$, every marked value is $1$ modulo $M/2$.
At $p\nmid M$, the product is a nonzero polynomial modulo $p$
of total degree at most $D<p$.  In $r+1$ translation variables
it has at most $Dp^r<p^{r+1}$ zeros.  There is therefore a
translation class making every marked value a unit.  Chinese
remaindering over the prescribed finite prime set completes the
choice.  The translations are internal source values encoded by
the existing rows; none is a new final coordinate.
\end{proof}

\begin{proposition}\label{uni-variable-base}
The fixed constants can be chosen so that
$c(a)=1+M(a+1),A(a)\in\Z[a]$ satisfy
\[
 \begin{gathered}
 A(a)\equiv9\pmod{18},\ \ A(a)\equiv1\pmod Q
 \quad(a\in\Z),\\
 A(a)>c(a)>1\quad(a\in\N),
 \end{gathered}
\]
and $A(a)$ is in the nondegenerate range of the preceding lemmas
for all $a\in\Z$. With
$e_j(c)=1+\eta_jc$ and $E_c=\prod_{j=1}^4e_j(c)$, one has
\[
 \begin{gathered}
 \gcd(e_i(c),e_j(c))=1\ (i\ne j),\qquad \gcd(c,E_c)=1,\\
 c(a)E_c(c(a))\mid A(a),\qquad
 \gcd(c(a)E_c(c(a)),L(a))=1,\\
 p\mid cE_c,\ p\text{ odd prime}\Longrightarrow
 \operatorname{ord}(\lambda_p^2)=2.
 \end{gathered}
\]
\end{proposition}

\begin{proof}
Choose the support layout and $V_0$ first.  The two raw multiplication
modules have the four constant positions $u,2-u$, one pair in each
module.  At $u$ use the center $1+\eta u$; at $2-u$ use
$(1+2\eta)-\eta(2-u)$.  Both are $1+\eta c$ on the true branch,
and the constant and linear coefficients are coprime.
Take
\[
 \eta_j=B_0j\quad(1\ls j\ls4),
\]
where $B_0$ is a sufficiently large positive multiple of $18Q$,
the relevant parent slopes, all prime divisors of $V_0(0)$ and
the fixed small primes required by the raw menu.
Choose it also to meet the fixed detector bounds and to make all
constant-center partner slopes, including their fixed copies,
less than $1/8$ for $c\gs1$.
A common prime divisor of $1+\eta_ic$ and $1+\eta_jc$ would
divide $B_0(i-j)$ and hence $B_0$, which is impossible.
Also each center is coprime to $c$.

Fix the finite raw menus next.  Finally choose $M$ with $18Q\mid M$,
including all their fixed content primes, the prime divisors of
$V_0(0)$ and the factors required in Lemma \ref{uni-source-units}.
There is no requirement that the already fixed $\eta_j$ be
multiples of this final $M$.  The source arithmetic coefficients
and source center menus are fixed after $M$; their affine centers
have constant term $1$ and introduce no further raw content
requirement.  Increasing fixed powers of $V_0$ afterwards handles
all remaining clearings without changing its prime support.

Choose a fixed $A_{\rm seed}\gs64(2^m+1)$ in the nondegenerate
range with
\[
 A_{\rm seed}\equiv9\pmod{18}\ \ \t{and}\ \ 
 A_{\rm seed}\equiv1\pmod Q,
\]
and choose a fixed positive $K_{\rm base}$ divisible by $Q$.
Put
\[
 A(a)=A_{\rm seed}c(a)^2E_c(c(a))^2
       \bigl(1+18K_{\rm base}(a+1)^2\bigr).
\]
No integer $a$ makes $c(a)$ zero.  No integer $c$ makes
$1+\eta_jc$ zero, since $\eta_j\gs2$.
Thus $A(a)\gs A_{\rm seed}$ for every integer $a$.
All squared factors are odd, giving the congruence modulo $18$.
The congruence modulo $Q$ follows from
$c\equiv E_c\equiv1\pmod Q$.  If $a\gs0$, then
$A\gs A_{\rm seed}c^2>c>1$.

Since $c\equiv1$ at every prime dividing $V_0(0)$, and
$\eta_j\equiv0$ at these primes, $cE_c$ is coprime to $V_0(0)$.
But $A=0$ modulo $cE_c$, so
\[
 V_0(A)\equiv V_0(0)\pmod{cE_c}.
\]
It follows that $\gcd(cE_c,V_0(A))=1$, hence
$\gcd(cE_c,L)=1$.  At an odd prime $p\mid cE_c$, the quadratic
algebra has $A=0$, $\omega^2=-1$ and $\lambda=\omega$.
Thus $\lambda_p^2=-1$ and its order is exactly $2$.

After fixing $a$ and a source solution, Lemma
\ref{uni-source-units} may in particular be applied to the prime
divisors of
\[
 cE_cL\prod_{j=1}^4|D_{e_j(c)}|.
\]
These Lucas values are used only in choosing internal witnesses
on the true branch.  Their input-dependent indices are never
used as exponents or coefficients in the output polynomial.
This supplies the constant-prime interface required by the
two-scale selection.
\end{proof}

\begin{lemma}\label{uni-polynomial-window}
After the preceding choices, the short-window construction admits
a cutoff of the form
\[
 H_\star(a)=C_\star(1+A(a)^2+a^2)^{D_\star},
\]
where $C_\star,D_\star$ are fixed positive integers.
The centered-index bound $|r_i|\ls s/2+C_{\rm box}$ and its
inner-box converse can use a constant $C_{\rm box}$ independent
of $a$.  In particular no input-dependent cutoff is used as a
Lucas index or a polynomial exponent.
\end{lemma}

\begin{proof}
All supports are fixed powers of $T_{\alpha s+\beta}$ or
$D_{\alpha s+\beta}$, with fixed integers $\alpha>0,\beta$.
Write $\mathcal M$ for their shallow product.  Let $b$ be its
total slope, $q$ its total factor multiplicity, $d$ the
multiplicity of ordinate factors, and $\beta_0$ its total
offset, all counted with the prescribed powers.  Binet's formula gives
\[
 \frac{\mathcal M}{H^b}\longrightarrow
 \Gamma(A)=2^{b-q}\omega^{b-d}\lambda^{\beta_0}>0.
\]
Since $A\ls\lambda<2A$ and $A/2\ls\omega<A$ for $A\gs3$,
there are fixed constants $C,L>0$ such that
\[
 C^{-1}(1+A)^{-L}\ls\Gamma(A)\ls C(1+A)^L.
\]
After a fixed index cutoff, expanding the finitely many factors
$1\pm\lambda^{-2(\alpha s+\beta)}$ gives
\[
 \left|\frac{\mathcal M}{H^b\Gamma(A)}-1\right|
 \ls C(1+A)^L H^{-2}.
\]

Interpolation takes place over
$\Z[A,a,(2\Delta)^{-1}]$.  Its degree bound remains
$\deg_{H,R}P_i\ls b$; clearing a fixed power of $2\Delta$
makes all coefficients fixed integer polynomials in $A,a$.
On a positive slow branch $R\ls AH$ for $H\gs1$.
For the original fixed choice $J>b$ we obtain
\[
 \frac{|P_i|}{H^J\Gamma(A)}
 \ls C(1+A+|a|)^L H^{-(J-b)}.
\]
Thus a fixed polynomial cutoff gives the total error bound
\[
 \sum_i\left|\frac{V_i}{\Gamma(A)H^J}-2^i\right|<\frac18.
\]
The limiting weights are still the distinct
powers $2^i$, and the original signed dominance estimates apply.
The choice of $A_{\rm seed}$ makes their large-base condition
uniform.

In the quadratic norm step, $\Delta(T-k)$ is a nonzero algebraic
integer.  Its conjugate bound consists of finitely many fixed
powers of $\lambda,\omega$ and the preceding weight bounds.
Consequently the constant in the original lower bound may be
chosen at least $C^{-1}(1+A+|a|)^{-L}$.
The three ratios of error terms to that lower bound have the
fixed positive exponent margins
\[
 G_0-2J,\qquad
 2\kappa-2J-3K_0,\qquad
 \kappa-2J-K_0-\tfrac12.
\]
Since $\lambda^s=R+\omega H\gs2\omega H\gs H$,
each ratio is bounded by a fixed finite sum of
$C(1+A+|a|)^L H^{-\delta}$ with fixed $\delta>0$.
Increasing $C_\star,D_\star$ therefore makes the original
norm contradiction uniform.

For the final index box,
$\log_\lambda\Gamma(A)$, $\log_\lambda\omega$ and all fixed
offsets are bounded independently of $A\gs A_{\rm seed}$.
Comparison of the dominant residual with
$H^{J-\kappa+1/2}/4$ therefore gives
$|r_i|\ls s/2+C_{\rm box}$ with a fixed constant.
The same calculation proves the inner-box converse.

Binding exactness compares a fixed multiple of $s$ with the
product of two coprime parents.  Product exactness compares a
fixed multiple of $s^2$ with three coprime parents.
Lemma \ref{uni-whole-seed} retains the entire odd parent, so
these comparisons need only a fixed index cutoff $s_0$.
The quantity $D_{s_0}(A(a))$ is a fixed-degree polynomial and
can be absorbed in $H_\star$.

Finally use the integer-polynomial terminal sign
\[
 A_\star=(H-H_\star(a))B^2-16E^2H^{2(\kappa-J)}.
\]
Its nonnegativity gives $H\gs H_\star(a)>0$ and
\[
 16E^2H^{2(\kappa-J)-1}
 \ls\left(1-\frac{H_\star(a)}H\right)B^2<B^2,
\]
which is the required short window. The automatic parameterization
already gives $R>0$.

Conversely, fix $a$ and consider true tuples with $|r_i|\ls s/4$
along the permitted slow progression. Put
\[
 E_0=\sum_iV_iB_iD_{r_i}.
\]
There are finitely many rows, $L_i=\kappa s+O(1)$, and the
weight estimates just proved give
\[
 \frac{E_0}{B}
   =O\bigl(\lambda^{(J-\kappa+1/4)s}\bigr)\ \ \t{and}\ \ 
 \frac{16E_0^2H^{2(\kappa-J)-1}}{B^2}
   =O(\lambda^{-s/2}).
\]
The constants in these estimates may depend on the fixed input and
chart; the exponents are fixed by the layout. At the exact residual
$E=E_0$ one therefore has
\[
 \frac{A_\star}{HB^2}
  =1-\frac{H_\star(a)}H
       -\frac{16E_0^2H^{2(\kappa-J)-1}}{B^2}>0
\]
for every sufficiently large permitted slow scale. The slow
progression is unbounded, so this proves the inner-box converse
with the displayed fixed polynomial cutoff.
\end{proof}

\begin{lemma}\label{uni-positive-phase}
Any fixed finite list of conditions
\[
 v_1>0,\ \ldots,\ v_k>0
\]
on labelled phases can be imposed in the uniform window with the same
final variables and monic roots. Cofinal forward realization is preserved
if the $v_i$ are positive and independent of the slow scale after the
first scale is fixed.
\end{lemma}

\begin{proof}
Reserve a new row for every required positivity test and two binding
copies of its operand.  Give these rows the usual distinct parents,
depths and supports.  At each new binding support measure the ordinate
of its new row.  The guard rows and their auxiliary copies carry only
orientation, equality and binding tests.  In particular they receive
no normalization port, reciprocal partner or center.

The limiting window weights depend only on this enlarged support
layout.  There are fixed constants $C_{\rm out},C_{\rm in}>0$ such that
the terminal window implies
\[
 |r_i|\ls s/2+C_{\rm out},
\]
and every true tuple with $|r_i|\ls s/2-C_{\rm in}$ satisfies
\[
 \frac{16E_0^2H^{2(\kappa-J)-1}}{B^2}\ls\frac14
\]
at sufficiently large permitted slow scales.  For the latter estimate
write $L_i=\kappa s+\delta_i$, with fixed $\delta_i$.  Beyond a fixed
polynomial cutoff,
\[
 |V_i|\ls2^{i+1}\Gamma(A)H^J,\qquad
 N_i\gs\lambda^{L_i}/2,\qquad
 |D_{r_i}|\ls\lambda^{|r_i|}/(2\omega).
\]
Thus the same Binet estimate as in Lemma
\ref{uni-polynomial-window} gives
\[
 \frac{16E_0^2H^{2(\kappa-J)-1}}{B^2}
 \ls C(A)\lambda^{-2C_{\rm in}}\ \ \t{and}\ \ 
 C(A)=\frac{16\Gamma(A)^2}{\omega^2(2\omega)^{2\kappa-1}}
       \left(\sum_i2^{i+1}\lambda^{-\delta_i}\right)^2.
\]
Here we used $H\ls\lambda^s/(2\omega)$.  The formula for
$\Gamma(A)$ involves only fixed powers of $2,\omega,\lambda$.
Consequently $\log_\lambda C(A)$ is bounded above by a fixed
constant for $A\gs A_{\rm seed}$.  A fixed sufficiently large
$C_{\rm in}$ makes this upper bound at most $1/4$.
Numerical binding coefficients affect the eventual polynomial cutoff,
but not these limiting weights or the choice of the two margins.

Let $Q$ be the largest rowwise dyadic modulus.  Choose fixed positive
integers $\beta,k$ with
\[
 \beta\equiv2\pmod Q,\qquad k\equiv1\pmod Q,\qquad
 \beta>C_{\rm out}+1,\qquad k-\beta>C_{\rm in}+1.
\]
Increase the fixed slow multiplier $C$ in Lemma
\ref{uni-slow-parameter} so that $2Q\mid C$.
For an operand phase $v$, its new row $r_v$ is to satisfy
\begin{equation}\label{uni-positive-guard}
 r_v=\frac{s-1}{2}+\beta-kv.
\end{equation}
We first implement this equality with the existing two roots.

Write $\mathscr Z=Y+\omega U$ for the slow unit, so that
$R+\omega H=\lambda\mathscr Z^C$.  Because $4\mid C$, the unit
\[
 \lambda^\beta\mathscr Z^{C/2}
\]
has integer-polynomial coordinates in the parameters and the existing
slow root.  On an integral trajectory it is
$\lambda^{(s-1)/2+\beta}$, including either sign of $Y$.
Write $\mathscr F=W/F_0+\omega X$ for the fast expression; the
same denominator $F_0$ is used in both representations.  At either of the new binding supports on a copy of $v$,
the oriented class and the programmed trace give
$\mathscr F\equiv\lambda^v$.  Its norm is therefore $1$ modulo
that support, and its conjugate represents its inverse there.
Consequently, the ordinate of
\[
 \lambda^\beta\mathscr Z^{C/2}(W/F_0-\omega X)^k
\]
is congruent to $D_{v_*}$, where
$v_*=(s-1)/2+\beta-kv$.  The actual expression uses only fixed
nonnegative powers of the displayed coordinates.  This ordinate is
an integer-valued rational expression with a fixed power of the
nonzero parameter denominator $F_0$.

Use precisely the usual binding test, comparing this ordinate with
the measurement of $D_{r_v}$.  The rational-side certificate of
Lemma \ref{uni-rational-certificate} permits its parameter
denominator without changing the support modulus.  Both $v_*$ and
$r_v$ are $1$ modulo $4$.  At a binding support the identity
\[
 D_{v_*}-D_{r_v}
 =2T_{(v_*+r_v)/2}D_{(v_*-r_v)/2}
\]
and the usual dyadic-order argument imply that its odd parent divides
$v_*-r_v$.  The two binding parents are coprime and their product
grows quadratically in $s$, whereas $v_*-r_v=O(s)$ on the outer box.
A fixed increase of the polynomial cutoff therefore proves
\eqref{uni-positive-guard} exactly.  Exact equality conversely
satisfies both tests.  No additional root equation has been used.

If $v\ls0$, then \eqref{uni-positive-guard} gives
\[
 r_v\gs s/2+\beta-1/2>s/2+C_{\rm out},
\]
contrary to the outer box.  Thus every passing trajectory has $v>0$.
Conversely, fix a positive $v$ after choosing the first scale.
For all sufficiently large permitted $s$,
\[
 0<r_v=s/2+\beta-1/2-kv\ls s/2-C_{\rm in}.
\]
Every new guard row lies after its operand.  Its dyadic modulus
divides $Q/2$, so the operand is $1$ modulo this modulus even when
the gauge uses the class $1+Q/2$ modulo $Q$.  Since
$s\equiv1\pmod{2Q}$, formula \eqref{uni-positive-guard} gives the
required rowwise class $r_v\equiv1$.  More generally, if the operand
uses $\gamma=1+Q/2$ modulo $Q$, then
$r_v\equiv2-\gamma\equiv\gamma\pmod Q$.
The new copies inherit the
operand's class.  Hence the generalized Chinese remainder argument
for the oriented main rows still applies.

The guards are not reciprocal operands or centers.  They impose no
new prime-avoidance or winding condition; their new parents are simply
included in the existing finite support layout and the two-scale
coprimality schedule.  The ordinary, pure and cubic port classes
therefore retain their compatibility.  All original rows may still
be placed in $|r_i|\ls s/4$.  The guards satisfy the enlarged inner
box just proved.  Choosing $H\gs2H_\star(a)$ also gives
\[
 \frac{A_\star}{HB^2}
 =1-\frac{H_\star(a)}H
   -\frac{16E_0^2H^{2(\kappa-J)-1}}{B^2}
 \gs\frac14>0.
\]
This supplies the strict terminal sign needed in both forward
constructions and proves cofinality.
\end{proof}

\begin{lemma}\label{uni-dyadic-and-five}
The construction may enforce
\[
 g\equiv\gamma:=1+Q/2\pmod Q,\qquad Q=2^{d_0+2}\gs8,
\]
and hence $g\ne1,-1$, without adding a variable.
The five-integer trace change preserves this condition and all
previous support residues.  The affine-reading multiplier
$D_2=2A$ remains a unit at every ordinary or pure port, including
the new input port.
\end{lemma}

\begin{proof}
Choose a fixed power of two $Q'$ with $Q\mid Q'$ and
$Q'\equiv1\pmod3$.  Replace $4U$ in the fast-halftrace formula
by $Q'U$, and replace the coefficient $12$ in $G_K$ by $3Q'$.
All raw supports are odd.  At $A\equiv0\pmod3$, halftraces of
depth at least two are $1$ modulo $3$, and squared odd-index
ordinates are also $1$ modulo $3$.  Thus the programmed
integer halftrace satisfies
\[
 T_0\equiv1\pmod Q\ \ \t{and}\ \ T_0\equiv1\pmod3.
\]
Its positivity proof is unchanged.  Impose $Q\mid X-\gamma$.
The index congruence gives $n\equiv X\equiv\gamma\pmod Q$,
and the oriented zeroth row gives $g\equiv\gamma\pmod Q$.
Every other row period divides $Q/2$, on which $\gamma=1$.
The actual raw row ordering puts every midpoint at least two
rows after the special gauge row and after its other operand;
thus its required halved congruence is compatible as well.
In the forward direction $c\equiv1\pmod Q$ permits
$w\equiv\gamma\pmod Q$ and $g=cw$.

At a prime dividing $A$, every odd-index ordinate is $\pm1$
and every halftrace of depth at least two is $1$ modulo that
prime.  All these supports are odd.  Therefore $2A$ is a unit
at each ordinary, pure or odd-index input port.
No input-dependent inverse of $2A$ is used in a coefficient.

For the five-integer construction, we use the following affine
change of the programmed halftrace. Let $M_\nu$ be the complete
raw support and port list, with its prescribed powers, and put
\[
 \mathcal U=24Q B\prod_\nu M_\nu,\qquad
 q_*=2v+1,\qquad
 N=1+4(4A_\star+2)\mathcal U^2q_*^2.
\]
Replace the programmed halftrace by
\[
 T'=1+N(T_0-1).
\]
Only raw supports occur in $\mathcal U$, so Lemma
\ref{uni-slow-parameter} gives $\mathcal U>0$ on every integral
slow trajectory. The new modulus $N$ is not included in the
interpolation list. Thus the weights and all their exponents
remain fixed.

The quantities $A_\star$ and $\mathcal U$ are integer polynomials
in the parameters and monic roots. On any complex root trajectory
at integer parameters, $N=0$ would make the algebraic integer
\[
 (4A_\star+2)\mathcal U^2q_*^2
\]
equal to $-1/4$. Hence $N\ne0$ on all such trajectories, and $N^2$
is positive on every integral trajectory. On an integral trajectory,
$N\equiv1\pmod{\mathcal U}$ makes $N$ coprime to every raw support,
every stripped mixed support $K'$, and $Q$. Any other common prime
introduced by constant clearing factors belongs to the same fixed
finite set as before.

By Lemma \ref{uni-whole-seed}, $T_0$ and hence $T'$ are integers
on every integral slow trajectory. Moreover,
\[
 T'-T_0=(N-1)(T_0-1)\equiv0\pmod{\mathcal U}\ \ \t{and}\ \ 
 T'\equiv1\pmod N.
\]
This preserves the prescribed trace residues at every main modulus,
raw support and full port. It also preserves the mixed residue
modulo $K'$, since $K'$ divides its raw support, and the residues
modulo $3$ and $Q$.

Let $F_0(a)>0$ be the fixed parameter polynomial clearing $T_0$.
The identity
\[
 F_0T'=F_0+N(F_0T_0-F_0)
\]
shows that the same $F_0$ clears $T'$. Use the monic fast equation
\[
 W^2=F_0^2+\bigl((F_0T')^2-F_0^2\bigr)X^2.
\]
On every integral root trajectory the rational number $W/F_0$
has integer square and hence is an integer. Use this coordinate
directly in the side expressions, retain
\[
 3\mid W/F_0-1,\qquad Q\mid X-\gamma,\qquad X=2x+1,
\]
and append
\[
 N^2\mid N(X^2+1).
\]
No inequality is imposed. On an integral trajectory the new test
is equivalent to $N\mid X^2+1$. Proposition
\ref{prop:positive-modulus}, with $A=A_\star$ and
$U=\mathcal U$, gives $A_\star\gs0$. Hence
$ N>0$ and $H\gs H_\star(a)>0$.
The required short window follows, and the automatic slow
parameterization gives $R>0$. The original positivity estimate now
applies to $T_0$, so
\[
 T_0\gs A>1\ \ \t{and}\ \ T'=1+N(T_0-1)\gs T_0>1.
\]
Since $T'\equiv1\pmod3$, the first congruence selects the positive
fast halftrace. Lemma \ref{lem:pell-lucas} gives a signed nonzero
integer $n$ with
\[
 X=u_n(2T')\ \ \t{and}\ \ W/F_0=v_n(2T')/2.
\]
The index congruence and $T'\equiv1\pmod Q$ give
$n\equiv\gamma\pmod Q$.

The root equations and denominator conditions
have been checked on every integer parameter specialization,
before this sign is recovered. Lemma \ref{uni-rational-certificate}
can therefore be used in its unsigned form. The added factor $Q$
is fixed and introduces neither a new coordinate nor a
parameter-dependent exponent.
\end{proof}

\subsection{Raw multiplication of encoded phases}


\begin{lemma}\label{uni-offset-detectors}
Fix an integer $A\gs3$, put $\Delta=A^2-1$, and use the corresponding
sequences $D_j,T_j$. Let $\tau>0$ be odd, let $e\mid\tau$, and suppose
that $\gcd(\tau,\Delta)=1$. Put $H=D_\tau$. At a fast trace satisfying
$S/2\equiv A\pmod{H^2}$, with $X=u_n(S)$ and
$n\equiv e\pmod{2\tau}$, the test
\begin{equation*}
 H^2\mid 1+2\Delta X^2-T_{2e}-H(D_U-D_V)
\end{equation*}
for odd $U,V$ is soluble exactly when $e\mid(U-V)/2$. If soluble,
it gives one class of $n$ modulo $2\tau H/|D_e|$, extending the
prescribed class modulo $2\tau$.

The following two choices are therefore admissible.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $\delta=c_1z_1+c_2z_2+c_3z_3$, and, at position $i$, put
$e_i=\alpha_i+b_i z_i$, where $\alpha_i$ is odd, $b_i$ is nonzero
and even, and $\gcd(\alpha_i,b_i)=1$. For the other two positions
$j,k$, take
\[
 U_i=2b_ic_jz_j+1\ \ \t{and}\ \ 
 V_i=-2b_ic_kz_k+2\alpha_ic_i+1.
\]
Then the local condition is exactly $e_i\mid\delta$.
\item Let $s>0$ be odd, let $z_i$ be signed odd divisors of $s$,
put $q_i=s/z_i$, and let $\delta=\sum_i c_iq_i$. For the same
fixed offsets and gains, choose a positive even $a_i\mid b_i$ and put
\[
 \tau_i=1+a_i(s-1)\ \ \t{and}\ \ e_i=\alpha_i+b_i z_i.
\]
Assume $e_i\mid\tau_i$ and $\gcd(\tau_i,s\Delta)=1$. Take
\[
 U_i=2\alpha_ic_jq_j+1\ \ \t{and}\ \ 
 V_i=-2\alpha_ic_kq_k+2b_ic_i(1-1/a_i)+1.
\]
Then the local condition is again exactly $e_i\mid\delta$.
\end{enumerate}
All offsets, gains and coefficients in these statements are fixed
integers; either sign is allowed for $\alpha_i$ and $b_i$.
\end{lemma}

\begin{proof}
The local calculation and the period are those of Lemma
\ref{wire-direct-detector}. For \textup{(i)}, the exact identity is
\[
 (U_i-V_i)/2=b_i\delta-c_i e_i.
\]
Since $\gcd(b_i,e_i)=1$, the asserted equivalence follows.
For \textup{(ii)}, one has
\[
 (U_i-V_i)/2
 =\alpha_i\delta-c_i e_iq_i+(b_ic_i/a_i)\tau_i.
\]
Moreover $\gcd(\alpha_i,e_i)=1$: a common prime, being coprime to
$b_i$, would divide $z_i$ and hence $s$, contrary to
$e_i\mid\tau_i$ and $\gcd(\tau_i,s)=1$. This proves the second
equivalence. Negative gains and offsets do not affect either identity.

These $U_i,V_i$ are affine reads, not additional row phases. For a
read at $kr+b$, Lemma \ref{wire-affine-read} uses only the two later
rows $v=1+k(r-1)$ and $2-v$. Both retain the required rowwise
dyadic class. Multiplication by $D_2=2A$ clears the read denominator.
For odd $j$, $D_j$ is odd and $D_j\equiv\pm1\pmod A$.
The pure supports $T_{2^fs}$, $f\gs2$, are also odd and are $1$
modulo every prime dividing $A$. Thus $D_2$ is coprime to the
ordinary, pure and cubic port moduli, so this multiplication does not
change a test.
\end{proof}

\begin{lemma}\label{uni-raw-square}
Let $s>0$ be odd, let $r\equiv Z_0\equiv1\pmod4$, and fix
$T\in\Z^+$ divisible by the required dyadic moduli. Put
\begin{equation*}
 d_-=r-T,\qquad d_+=r+T,\qquad z=Z_0-T^2,
\end{equation*}
and impose $d_-q_-=d_+q_+=zq_z=s$. The request
\begin{equation}\label{uni-square-reciprocal}
 q_--q_+-2Tq_z=0
\end{equation}
can be detected by six fixed-offset ordinary ports. No condition
$g\mid r$, $g\mid Z_0$, $g\mid d_-$, $g\mid d_+$ or $g\mid z$
is required. Subject to the parent
and coprimality hypotheses of Lemma
\ref{uni-offset-detectors}\textup{(ii)}, passage through all six ports
forces $Z_0=r^2$. Conversely, if $Z_0=r^2$, each port admits its
prescribed local winding class.
\end{lemma}

\begin{proof}
At each of $d_-,d_+$ use centers $1+bd,1+2bd$, with a sufficiently
large fixed positive even $b$. At $z$ use
\begin{equation*}
 e_1=1-B^2Z_0\ \ \t{and}\ \ e_2=1-4B^2Z_0,
\end{equation*}
where $B$ is a sufficiently large fixed positive multiple of $3$,
the relevant parent slopes and the required dyadic moduli.

The numerator after clearing the three denominators is
\begin{equation*}
 N=d_+z-d_-z-2Td_-d_+=2T(Z_0-r^2).
\end{equation*}
Put $L=\max(|d_-|,|d_+|,|z|)$ and $C=2+2T$, so $|N|\ls CL^2$.
By Lemma \ref{uni-offset-detectors}, every passing center divides
the reciprocal relation. Since it is coprime to $s$, it divides
$N$. At either of the first two positions the centers are coprime,
and their product has absolute value at least
$(b-1)(2b-1)|d|^2$. Choose this coefficient larger than $C$.

At the third position, the fixed offsets and gains are
\[
 (\alpha_1,b_1)=(1-B^2T^2,-B^2)\ \ \t{and}\ \ 
 (\alpha_2,b_2)=(1-4B^2T^2,-4B^2).
\]
Each offset is coprime to its gain. Also $4e_1-e_2=3$ and
$e_1\equiv1\pmod3$, so $\gcd(e_1,e_2)=1$.
Already before proving the square identity, $Z_0\equiv1\pmod4$
gives $Z_0\ne0$. Consequently,
\[
 |z|\ls(T^2+1)|Z_0|\ \ \t{and}\ \ 
 |e_1e_2|\gs
 \frac{(B^2-1)(4B^2-1)}{(T^2+1)^2}|z|^2.
\]
Choose the last coefficient larger than $C$. Whichever operand
attains $L$, the corresponding pair supplies a divisor of $N$
whose absolute value is larger than $|N|$. Thus $N=0$, proving
$Z_0=r^2$. Conversely that identity makes
\eqref{uni-square-reciprocal} true, so the local classes exist by
Lemma \ref{uni-offset-detectors}.

On a true square branch, the special centers factor as
\[
 e_1=(1-Br)(1+Br)\ \ \t{and}\ \ e_2=(1-2Br)(1+2Br),
\]
and $z=(r-T)(r+T)$. Thus if $r$ is affine in a forward free
integer, every prime factor used here belongs to an affine factor.
\end{proof}

\begin{lemma}\label{uni-raw-multiplication}
There is a fixed layout $\operatorname{Mul}(x,u,z)$ such that
\[
 \text{all its local arithmetic tests hold}\Longrightarrow z=xu.
\]
All row phases are $1\pmod4$. The layout adds no external integer
choice and imposes no normalization on its auxiliary phases.
Conversely, a true product fills its rows by integer phases and makes
every local port soluble whenever its marked and center-parent
divisibilities, coprimality hypotheses and rowwise dyadic conditions hold.
\end{lemma}

\begin{proof}
Choose a fixed odd $K\gs3$ with $3K\equiv1\pmod Q$, where $Q$
is a sufficiently large dyadic modulus for its binding below.
The layout consists of the following bindings and four direct
three-position equations:
\begin{gather}
 u^\vee=2-u,\ 
 x+u-2m_+=0,\ x+u^\vee-2m_-=0,\notag
\\
 a_+=2m_+-1,\ a_-=2m_--1,\ 
 S_+=a_+^2,\ S_-=a_-^2,\notag
\\
 R=K(S_++2),\ R-KS_--2KP=0,\label{uni-raw-polarization}\\
 G'=2x-1,\ P+G'-2z=0.\label{uni-raw-output}
\end{gather}
The two square requests are implemented by Lemma
\ref{uni-raw-square}. In particular, their only marked operands
are $a_\pm-T,a_\pm+T,S_\pm-T^2$.

At the positions of the four direct equations, use sufficiently
large fixed gains in the following centers:
\[
\begin{array}{c|c}
 \text{operand}&\text{center}\\ \hline
 x,\ m_+,\ z&1+bv\\
 G'&1+bG'\\
 u&1+\eta u\\
 u^\vee&(1+2\eta)-\eta u^\vee\\
 m_-,\ P&1+B(v-1)\\
 S_-&1-B^2S_-\\
 R&(1+2K^2B^2)-KB^2R .
\end{array}
\]
Every occurrence has its own parent. The displayed base gains
$b,B,\eta$ are fixed positive even integers satisfying the required
dyadic and parent divisibilities; actual center slopes have the
signs shown in the table. Every center has the form $\alpha+bv$ with
$\gcd(\alpha,b)=1$, so Lemma \ref{uni-offset-detectors}\textup{(i)}
applies.

Prove the two raw square identities first. They give
$S_\pm=a_\pm^2\gs1$ independently of the direct equations.
For a direct equation $\delta=\sum_i c_iv_i$, put
$C_{\rm lin}=\sum_i|c_i|$ and $L=\max_i|v_i|$.
Each passing center divides $\delta$. An ordinary center satisfies
$|1+bv|\gs(b-1)|v|$. Since $|2-u|\ls3|u|$ for a nonzero
integer $u$, the center at $u^\vee$ has absolute value at least
$(\eta-1)|u^\vee|/3$. The square-output center has absolute value
at least $(B^2-1)S_-$.

For the center at $R$, the established square and the binding give
\[
 R=K(S_++2)\ls3KS_+\ \ \t{and}\ \ 
 (1+2K^2B^2)-KB^2R=1-K^2B^2S_+.
\]
Its absolute value is therefore at least
$(K^2B^2-1)|R|/(3K)$. This coefficient can be made larger than
$1+3K$, which is the coefficient sum of
\eqref{uni-raw-polarization}.

For a shifted center at $v=m_-$ or $v=P$, if $v\ne1$ and
$v\equiv1\pmod4$, then
\[
 |v-1|\gs\tfrac45|v|\ \ \t{and}\ \ 
 |1+B(v-1)|\gs(4B/5-1)|v|.
\]
All these coefficients are chosen strictly larger than the
corresponding $C_{\rm lin}$. Thus a maximum position forces
$\delta=0$, except possibly when a shifted operand equals $1$.
The exceptions are exhausted as follows. If $m_-=1$ is maximal
in the second midpoint equation, every operand has absolute value
at most $1$ and is $1$ modulo $4$, hence every operand is $1$
and the equation holds. If $P=1$ is maximal in
\eqref{uni-raw-polarization}, then $|R|\ls1$, contrary to
$R\gs3K$. If $P=1$ is maximal in \eqref{uni-raw-output}, all
three operands again equal $1$ and the equation holds. If such
an operand is not maximal, another maximal position supplies the
required strict bound.

All four direct equations therefore hold. The first two give
$a_+=x+u-1$ and $a_-=x-u+1$, so
$S_+-S_-=4x(u-1)$. Dividing the third direct equation by $K$
gives
\[
 P=1+2x(u-1).
\]
The last equation then gives $z=xu$. This argument allows every
sign of the raw phases.

Conversely, for $z=xu$ fill
\[
 m_+=(x+u)/2,\quad m_-=(x-u+2)/2,\quad
 a_\pm=x\pm(u-1),\quad S_\pm=a_\pm^2,
\]
and then use the displayed bindings and the formula for $P$.
These phases are integers because $x,u$ are odd. All four direct
and both reciprocal equations are true. Lemma
\ref{uni-offset-detectors} gives the stated local classes.

The bindings are of the permitted form
$r_j=1+b(r_i-1)+b_0$ with $4\mid b_0$. In particular,
\[
 R=1+K(S_+-1)+(3K-1).
\]
The midpoint rows occur after both input rows. Their dyadic
moduli are at most half those of either input, so division of
the sum by $2$ retains the later row class. All remaining
bindings preserve their later row classes; the offsets
$\pm T,-T^2,3K-1$ are divisible by the corresponding moduli.
The two-input formulas for $a_\pm$ have thus been implemented
by actual three-position equations and single-input bindings.
\end{proof}

\begin{lemma}\label{uni-raw-forward}
For the two layouts
 $\operatorname{Mul}(g,u,y)$ and $\operatorname{Mul}(w,u,g)$,
choose $M$ after the raw menus, and set
$u=c=1+M(a+1)>1$ and $g=cw$. All nonconstant marked operands and centers
factor into integer affine polynomials in $w$. The four constant
centers, at $u$ and $u^\vee$, can be chosen as
\begin{equation}\label{uni-constant-centers}
 e_j(c)=1+\eta_jc,\qquad \eta_j=B_0j\quad(1\ls j\ls4),
 \qquad E_{\rm const}(c)=\prod_{j=1}^4e_j(c),
\end{equation}
with
\[
 \gcd(e_i(c),e_j(c))=1\ (i\ne j)\ \ \t{and}\ \ 
 \gcd(c,E_{\rm const}(c))=1.
\]
Here $B_0$ is a sufficiently large fixed multiple of the parent slopes,
dyadic moduli and prescribed fixed small primes. The rowwise classes
can be chosen as $g\equiv1+Q_0/2\pmod{Q_0}$, with a fixed power
of two $Q_0\gs8$, and class
$1$ at later rows. Subject to the marked and center-parent divisibilities,
the true phases lie in the inner window for all sufficiently large
admissible slow scales, after $w$ is sufficiently large.
\end{lemma}

\begin{proof}
Write $x=\rho w$ in either module, where $\rho=c$ or $\rho=1$.
The complete forward list is
\[
\begin{array}{c|c}
 \text{phase}&\text{value}\\ \hline
 u^\vee&2-c\\
 m_+&(\rho w+c)/2\\
 m_-&(\rho w-c+2)/2\\
 a_\varepsilon&\rho w+\varepsilon(c-1)\quad(\varepsilon=\pm1)\\
 S_\varepsilon&a_\varepsilon^2\\
 R&K(a_+^2+2)\\
 P&1+2\rho w(c-1)\\
 G'&2\rho w-1\\
 z&c\rho w .
\end{array}
\]
The marked raw operands are exactly
$a_\varepsilon-T,a_\varepsilon+T,S_\varepsilon-T^2$.
Their nonconstant factors are
\begin{equation*}
 \rho w+\varepsilon(c-1)+\sigma T
 \qquad(\varepsilon,\sigma\in\{1,-1\}).
\end{equation*}
In particular $S_\varepsilon-T^2$ is the product of its two
corresponding affine factors. Finite repetitions of these factors
are retained in the marked product.

The ordinary and shifted centers at $x,m_+,m_-,P,G',z$ are affine.
The centers at $S_-$ and at the third reciprocal position factor
as $1\pm Da_\varepsilon$, with $D=B$ or $2B$; the center at $R$
factors as $1\pm KBa_+$. All gains, offsets and exponents in these
formulas are fixed before $c$ is specialized. The coefficients of
the affine factors depend polynomially on $c$. At a source phase
$gv_i$, the original center is $1+bcv_iw$, with constant term $1$.

Here is the complete list of possible content primes for
$\rho=c$. Each entry refers to primes dividing the displayed
fixed nonzero integer:
\[
\begin{array}{c|c}
 \text{affine factor}&\text{possible content source}\\ \hline
 1+bx,\ 1+bz&\text{none}\\
 1+bm_+,\ 1+B(m_--1)&\text{none}\\
 1+B(P-1)&\text{none}\\
 1+bG'&b-1\\
 a_\varepsilon+\sigma T&T-1,\ T+1\\
 1+\beta(a_\varepsilon+\sigma T),\quad\beta=b,2b
     &1+\beta(\sigma T-\varepsilon)\\
 1\pm Da_\varepsilon&D-1,\ D+1\\
 1\pm KBa_+&KB-1,\ KB+1 .
\end{array}
\]
For $\rho=1$ every listed affine polynomial is primitive.
For $\rho=c$, a common prime of the leading coefficient and
constant term, if it exists, must divide $c$: a prime dividing
the gain leaves constant term $1$. Substitution of $c=0$ modulo
that prime gives the displayed list. At the midpoint centers
the coefficients are integral because the gains are even, and
the two coefficients for $\rho=c$ differ by $1$ up to sign.
The shifted $P$ center has constant term $1$.
Every integer in the right column is nonzero since
$T\gs4$, $\beta,D\gs2$ and $K\gs3$.

After the finite raw gain menus have been fixed, choose the fixed
input step $M$ to contain all prime factors in this table for
every menu member, as well as the required dyadic and fixed
small-prime factors, and put $c=1+M(a+1)$.
A possible content prime would then divide $c$ and also satisfy
$c\equiv1$ modulo that prime, a contradiction. Source gains
chosen subsequently cause no new content condition because
their centers have constant term $1$. This proves the stated
primitive affine-factor description without a circular choice
of $M$.

Choose $B_0$ divisible by $2,3$ and large enough for all constant
center bounds. If a prime divides both $e_i(c)$ and $e_j(c)$,
it is coprime to $c$ and divides $B_0(i-j)$. Since
$1\ls|i-j|\ls3$, that prime divides $B_0$, but then every
$e_j(c)$ is $1$ modulo it. Thus the centers are pairwise
coprime. Their coprimality with $c$ follows directly from
\eqref{uni-constant-centers}. Fixed additional unit primes may
also be included in $B_0$.

Place $u,w$ and the source inputs before all midpoint rows,
each binding output after its input, and each reciprocal partner,
center, center partner and affine-read copy after its source
rows. Each midpoint then has a dyadic modulus whose double
divides both input moduli. Its true value is consequently $1$
modulo its own modulus. Subsequent square, shifted and affine
bindings preserve the later row classes. The original source
phases $g,y$ may be used as already existing operands of the
last three-position equations; they need not be binding outputs.
There is thus no cycle of bindings.

Take $Q_0\mid M$. Then $c\equiv1\pmod{Q_0}$, and choosing
$w\equiv\gamma\pmod{Q_0}$ gives the required class for $g=cw$.
Since $\gamma\equiv1\pmod{Q_0/2}$, all later input and midpoint
classes agree. The choices of $T,K$ and the gains preserve every
remaining later row class. Dividing $s$ by a marked operand,
or its parent by a center, also preserves the relevant later
class. All phases are $1$ modulo $4$, so no marked denominator
or genuine row phase is zero.

Finally fix $c$ and the source values. All nonconstant marked
raw operands grow in absolute value with $w$, and so do all
nonconstant centers. Their reciprocal and center partners have
slopes in $s$ tending to zero. The fixed multiples used in
affine reads cause no change to this conclusion. Direct phases,
including their squares, are independent of $s$ once $w$ is
fixed.

For a constant center, submit its product in the order
$e_jp_j=\tau_j$. The window construction adds only copies of
the first product operand, so it copies $e_j$, not $p_j$.
No affine read in the present layout uses $p_j$. If $a_j$
is its positive parent slope, choose $\eta_j>4a_j$.
Then, on every true branch with $c>1$ and $s\gs1$,
\[
 0<p_j=\frac{1+a_j(s-1)}{1+\eta_jc}
 \ls\frac{a_j}{1+\eta_jc}s<\frac{s}{4}.
\]
All other slopes can first be made smaller than $1/4$ by taking
$w$ sufficiently large. Increasing the admissible slow scale
then absorbs all fixed intercepts and places every row in
$|r_i|\ls s/2-C_{\rm box}$. This proves the claimed inner-window
property. The simultaneous existence of admissible scales and
compatible fast classes is supplied by Proposition
\ref{uni-two-scales}, after the finite-menu choices of Lemma
\ref{uni-finite-menus}.
\end{proof}

In particular, the two raw modules force
\[
 y=gu\ \ \t{and}\ \ g=wu.
\]
Since all three of $g,u,w$ are nonzero integers, they imply
$u\mid g$ and $|u|\ls|g|$, independently of their signs.
These are the exact arithmetic conclusions used by the cubic
input reader.

\subsection{Cofinal choices with affine prime factors}


\begin{lemma}\label{uni-rank-tail}
Fix a Lucas base $A\gs3$, and retain $\Delta,\lambda,D_j,T_j$.
Let $\ell(W)=aW+b\in\Z[W]$ with $a\ne0$, and let
$F\in\Z[W]$ be nonzero and squarefree, of degree $d\gs1$.
Fix $C,R\in\Z^+$. For each odd prime $p\nmid\Delta$, put
$h_p=\operatorname{ord}(\lambda_p^2)$, and suppose that a positive
integer $m_p$ satisfies
\[
 m_p\mid p-\varepsilon_p,\qquad \varepsilon_p\in\{1,-1\},
 \qquad h_p\mid Cm_p^R.
\]
Consider a fixed progression on which $F(w)$ is a unit at every prime
dividing its modulus. Its unit locks shall include the prime divisors
of the leading coefficient and discriminant of $F$.
The events
\[
 p\mid\ell(w),\qquad m_p\mid F(w),\qquad p>Y
\]
have relative upper density tending to zero as $Y$ tends to infinity.
One may add unit locks at all primes at most $Y$ before fixing the
progression. The assertion holds simultaneously for finitely many
such pairs of conditions.
\end{lemma}

\begin{proof}
Take $Y$ above the prime divisors of the initial progression modulus
and of the nonzero coefficient $a$. Any additional unit locks used
below are at primes at most $Y$.
Lemma \ref{sch-rank-bounds} gives
\[
 h_p>\frac{\log p}{\log\lambda}\ \ \t{and}\ \ 
 m_p>\left(\frac{\log p}{C\log\lambda}\right)^{1/R}.
\]
If $m_p$ contains a locked prime, the event is empty. Otherwise all
roots of $F$ at its prime factors are simple. Unique lifting of simple
roots gives, for every fixed $0<\varepsilon<1$,
\begin{equation}\label{uni-root-count}
 \rho_F(m_p)\ls d^{\omega(m_p)}\ls C_{F,\varepsilon}m_p^\varepsilon.
\end{equation}
The last estimate follows by separating finitely many small primes.
For a surviving event, $m_p$ is coprime to the progression modulus,
and $p>Y$ is coprime to that modulus and to $a$. Since
$\gcd(p,m_p)=1$, its relative main density is at most
$\rho_F(m_p)/(pm_p)$. Thus the tail is bounded, independently of
the added unit locks, by a constant times
\begin{equation}\label{uni-rank-density}
 \sum_{p>Y}\frac1{p(\log p)^{(1-\varepsilon)/R}}.
\end{equation}
This converges: the elementary prime bound used in
\eqref{sch-prime-tail}, applied on dyadic intervals, proves
$\sum_p1/(p(\log p)^\alpha)<\infty$ for every $\alpha>0$.

We must also control the counting errors. Choose
\[
 \frac{dR}{dR+1}<\theta<1\ \ \t{and}\ \  0<\varepsilon<\frac1\theta-1.
\]
For $p\ls N^\theta$, the total error from
\eqref{uni-root-count} is
\[
 O\bigl(N^{\theta(1+\varepsilon)}\bigr)=o(N),
\]
because $m_p\ls p+1$.
For $p>N^\theta$, discard the possible zero of $\ell$ and write
\[
 aw+b=kp,
 \qquad 0<|k|\ls C_1N^{1-\theta}.
\]
The fixed polynomials
\[
 P_\varepsilon(K)=a^dF\left(\frac{\varepsilon K-b}{a}\right)
 \in\Z[K]\qquad(\varepsilon=1,-1)
\]
are nonzero. Reduction modulo $m_p$ gives
\[
 m_p\mid P_{\varepsilon_p}(k),\qquad
 h_p\mid C P_{\varepsilon_p}(k)^R,
 \qquad p\mid D_{C P_{\varepsilon_p}(k)^R}.
\]
No inverse of $a$ is used in this implication.
If $P_\varepsilon(k)\ne0$, Binet's formula gives
\[
 \log|D_{C P_\varepsilon(k)^R}|=O((1+|k|)^{dR}).
\]
Thus it has at most
$O((1+|k|)^{dR}/\log N)$ different prime divisors exceeding
$N^\theta$. Each pair $(k,p)$ determines at most one $w$. Summation
over $k$ gives
\[
 O\left(\frac{N^{(dR+1)(1-\theta)}}{\log N}\right)=o(N).
\]
There are only finitely many integer zeros of the two
$P_\varepsilon$. For each such $k$, the bound $p\ls C_2N$ gives
at most $O(\pi(C_2N))=o(N)$ additional values of $w$.
The progression is fixed before $N$ tends to infinity, so these errors
also have vanishing relative density. Together with
\eqref{uni-rank-density}, this proves the assertion.
\end{proof}

\begin{remark}\label{uni-rank-multiplicities}
Repeated affine factors cause no difficulty in
Lemma \ref{uni-rank-tail}. Suppose that an integer polynomial
$H(W)$ divides $C_0F(W)^R$, where $F$ is squarefree and $C_0>0$.
If $h_p\mid H(w)$, put
\[
 m_0=\frac{h_p}{\gcd(h_p,C_0)}\ \ \t{and}\ \ 
 \widehat m_p=
 \prod_\ell\ell^{\lceil\nu_\ell(m_0)/R\rceil}.
\]
Then
\[
 \widehat m_p\mid F(w),\quad
 \widehat m_p\mid m_0\mid h_p\mid p-\varepsilon_p,
 \quad h_p\mid C_0\widehat m_p^R.
\]
For a pure halftrace condition, assume that $H(w)$ is odd on the
progression under consideration. Write
$\operatorname{ord}(\lambda_p)=2^{q_p}k_p$ with $k_p$ odd. Then
\[
 p\mid T_{2^fH(w)}
 \iff q_p=f+2\ \text{and}\ k_p\mid H(w).
\]
In this case $h_p=2^{f+1}k_p$. Applying the same construction to
$k_p$ multiplies $C_0$ by $2^{f+1}$. The application below uses
$H(w)=G(w)$, whose oddness is one of the hypotheses.
Constant targets involve only the prime divisors of finitely many
fixed Lucas values and are handled by finite locks.
\end{remark}

\begin{proposition}\label{uni-two-scales}
Fix different positive even parent slopes $A_1,\ldots,A_m$, a finite
set of distinct pure depths $\mathcal F\subseteq\{2,3,\ldots\}$,
and put
\[
 \tau_j(s)=1+A_j(s-1)\ \ \t{and}\ \ K_f(s)=T_{2^fs}.
\]
Let $L$ contain $2\Delta$ and all prime divisors of the parent
slopes, offsets and nonzero slope differences.
Let $c,V$ be positive odd integers. Some center rows have positive
constant centers $e_j=1+\eta_jc\gs3$, with product $E_c$; assume
that they are pairwise coprime and that
\begin{equation}\label{uni-constant-data}
 \gcd(cE_c,L)=1,\quad A\equiv0\pmod{cE_c},\quad
 \gcd\bigg(V,cE_cL\prod_{j\ {\rm constant}}D_{e_j}\bigg)=1.
\end{equation}
The other centers $e_j(w)$ are, up to sign, products of primitive
nonconstant integer affine polynomials. Let
\[
 G(w)=cV\prod_\nu\ell_\nu(w)^{r_\nu}\ \ \t{with}\ r_\nu\gs1,
\]
where the $\ell_\nu$ are primitive nonconstant integer affine
polynomials. A center factor shall have no common rational root
with a factor of another center or of $G/(cV)$.
Repetitions within $G$ are allowed.

Let $F_*$ be the product of all different nonconstant affine factors.
Assume that all centers and $G$ are odd on a prescribed odd class
$w\equiv\gamma\pmod Q$, where $Q\gs2$ is a power of two, and that
for every odd prime $p$ there is a class with $F_*(w)\not\equiv0
\pmod p$.
Then there are cofinally many positive $w\equiv\gamma\pmod Q$
such that, for every such $w$, there are cofinally many positive $s$
with
\begin{equation*}
 s\equiv1\pmod L,\qquad G(w)\mid s,
 \qquad e_j\mid\tau_j(s)
\end{equation*}
at every center, and
\begin{equation}\label{uni-scheduled-coprimalities}
 \begin{gathered}
 \tau_jD_{\tau_j}\text{ are pairwise coprime for different }j,\\
 \gcd\bigg(\tau_jD_{\tau_j},s\prod_{f\in\mathcal F}K_f(s)\bigg)=1\ \ \t{and}\ \ 
 \gcd(\tau_j,D_s)=1.
 \end{gathered}
\end{equation}
All nonconstant centers may also be required to have absolute value
at least three.
\end{proposition}

\begin{proof}
We extend Proposition \ref{sch-two-scales}, keeping its two stages
separate. For any odd prime $p\mid cE_c$, we have
\[
 \Delta\equiv-1\pmod p,\qquad
 \lambda_p^2=-1,\qquad h_p=2.
\]
It therefore divides no odd-index ordinate and no
$T_{2^fr}$ with $r$ odd and $f\gs2$.
For $p\mid V$, \eqref{uni-constant-data} already excludes
$p\mid D_{e_j}$ at constant centers.

\emph{First scale.}
Choose $Y$ above all prime divisors of $cVE_cL$, of the constant
values $D_{e_j}$, and of $h_p$ for $p\mid V$.
Include the prime divisors of every nonzero resultant between
different center factors or between a center factor and a factor of
$G/(cV)$, and the leading coefficients and discriminants of the
squarefree target polynomials.
At every odd prime $p\ls Y$, choose a class making $F_*(w)$ a
unit, and combine these classes with $w\equiv\gamma\pmod Q$.
We increase $Y$ below before finally fixing this progression.
The resultant locks and \eqref{uni-constant-data} give
\[
\begin{gathered}
 \gcd(e_i,e_j)=1\ (i\ne j),\ \ 
 \gcd(E,GL)=1,\ \ \gcd(G,L)=1,\
 E=\prod_j|e_j|.
\end{gathered}
\]
The locks at prime factors of $h_p$, for $p\mid V$, also exclude
$h_p\mid e_j(w)$ at every nonconstant center.

For $p>Y$, exclude
\[
 \begin{array}{ll}
 p\mid e_j(w),\ h_p\mid e_i(w)&(i\ne j),\\
 p\mid G(w),\ h_p\mid e_i(w),&\\
 p\mid e_j(w),\ h_p\mid G(w),&\\
 p\mid e_j(w),\ k_p\mid G(w)&(q_p=f+2,\ f\in\mathcal F).
 \end{array}
\]
Constant carriers and constant targets have already been treated.
Every remaining prime carrier is a fixed affine factor.
Remark \ref{uni-rank-multiplicities} reduces each target to
Lemma \ref{uni-rank-tail}. Increase $Y$ so that the total relative
upper density is less than $1/2$, and only then fix the unit
progression. Cofinally many $w$ remain. Discarding finitely many
zeros and small center values, we have
\begin{equation}\label{uni-first-scale-coprimalities}
 \begin{gathered}
 \gcd(e_i,D_{e_j})=1\ (i\ne j),\\
 \gcd(G,D_{e_j})=1,\ 
 \gcd(e_j,D_G)=1,\\
 \gcd(e_j,T_{2^fG})=1\ (f\in\mathcal F).
 \end{gathered}
\end{equation}

\emph{Second scale.}
Fix such a $w$, and put $e_j=1$ on rows without a center.
Impose $s\equiv1\pmod L$. At primes of $G$, impose
\[
 s\equiv|G|\pmod{p^{\nu_p(G)+1}}.
\]
At a prime $p\mid e_i$, whose owner $i$ is unique, impose
\[
 \tau_i(s)\equiv|e_i|\pmod{p^{\nu_p(e_i)+1}}.
\]
These conditions are compatible. They fix the exact corresponding
valuations and make $s$ and every other parent a unit at an owner
prime. As in the seed progression of Proposition
\ref{sch-two-scales}, they give
\[
 \gcd(s,\tau_j)=1,\qquad
 \gcd(\tau_i,\tau_j)=1\ (i\ne j),\qquad
 \gcd(\tau_j,\Delta)=1.
\]

The forced-prime argument of that proposition uses only the first,
second and fourth conditions in
\eqref{uni-first-scale-coprimalities}; it does not require $G$ or
the centers to have been affine in the first-scale variable.
For precision, a failed divisibility $h_p\nmid e_j$ supplies a
prime $\ell$ with $\nu_\ell(h_p)>\nu_\ell(|e_j|)$.
The exact owner valuation, a previously fixed unit class, or a new
lock $s\equiv1\pmod\ell$ then excludes $h_p\mid\tau_j$.
The same argument with $k_p\nmid G$ excludes $k_p\mid s$ at
owner primes relevant to a pure depth.

There is one additional requirement. For every $p\mid e_i$,
the third condition in \eqref{uni-first-scale-coprimalities}
gives $h_p\nmid G$. Choose $\ell$ with
$\nu_\ell(h_p)>\nu_\ell(G)$.
If $\ell\mid G$, its exact valuation in $s$ excludes
$h_p\mid s$. At an owner prime or an existing unit lock, $s$ is
a unit. Otherwise add $s\equiv1\pmod\ell$.
This excludes $p\mid D_s$. Every new lock is placed at a previously
unlocked prime and makes both $s$ and all parents units there, so
all the locks remain compatible. Denote the resulting progression
by $s\equiv s_0\pmod{b_0}$.

Now fix $Y'$ above all prime divisors of $b_0$, and add $s\equiv1$
at every still unlocked prime at most $Y'$. Let their product be
$W'$. The remaining events are the three families in the last stage
of Proposition \ref{sch-two-scales}, together with
\[
 p\mid\tau_j(s),\qquad h_p\mid s\qquad(p>Y').
\]
Each event gives at most one class modulo $ph_p$ or $pk_p$.
If its rank modulus meets $W'$, it is empty; otherwise the common
factor with the progression modulus is at most $b_0$.
The total relative upper density is bounded by
\[
 C_2\sum_{p>Y'}\frac1{p\log p}+o(1).
\]
The constant $C_2$ depends on the already fixed $b_0$ but not on
$Y'$. The carriers are affine in $s$, so their counting errors total
$O(\pi(C_3N))=o(N)$.
Choose $Y'$ to make the displayed main bound less than $1/2$, and
only then fix $W'$. Cofinally many $s$ remain.
Strong divisibility, the odd-index ordinate and halftrace
coprimalities, and the excluded events give exactly
\eqref{uni-scheduled-coprimalities}.
\end{proof}

\begin{lemma}\label{uni-finite-menus}
For the raw multiplication requests of Lemma
\ref{uni-raw-multiplication} and the fixed source arithmetic requests,
the affine-factor and local-unit hypotheses of Proposition
\ref{uni-two-scales} can be arranged by fixed finite gain menus.
The raw menus are chosen before the source step $M$.
The source center menus may be chosen after $M$.
No menu depends on the external input or on a source solution.
\end{lemma}

\begin{proof}
Use the forward values in Lemma \ref{uni-raw-forward}, with
$x=kw$, $k\in\{1,c\}$, and
$a_\pm=kw\pm(c-1)$.
The marked raw denominators have affine factors
$kw\pm(c-1)\pm T$.
The square centers have factors $1\pm Ba_\pm$ and
$1\pm2Ba_\pm$, and an $R$-center has factors
$1\pm KBa_+$.
The other centers are affine. In particular, use
\[
 1+B(m_--1)\ \ \t{and}\ \ 
 1+B(P-1)=1+2Bkw(c-1)
\]
at the two shifted positions.

When $k=1$, all these factors are primitive. When $k=c$, their
possible contents have prime divisors among the fixed nonzero
integers
\[
 T\pm1,\quad
 1+\beta(\sigma T-\varepsilon),\quad
 B\pm1,\quad 2B\pm1,\quad KB\pm1,\quad b-1,
\]
where $\beta\in\{b,2b\}$ and $\sigma,\varepsilon\in\{1,-1\}$.
The midpoint and shifted-$P$ centers are already primitive.
Include these primes for every raw menu candidate in $M$.
Then $c=1+M(a+1)$ is a unit at each such prime, and all factors
are primitive. The source centers $1+bcv_iw$ are always primitive,
so their later gains do not add a content condition on $M$.

Let $D_G,D_E$ bound the numbers of affine factors of the variable
part of $G$ and of all centers. Each center group contains at most
four factors of the form $1+\varepsilon B H(w)$, where $H$ is
nonconstant affine and $\varepsilon$ is a fixed nonzero multiplier.
For each prior rational root, at most four gain values make one of
these factors vanish there. Menus of more than $4(D_G+D_E)$
different admissible gains therefore permit successive choices
avoiding all roots of $G$ and all earlier center roots. Roots within
each group are different. Repeated factors of $G$ are retained
with their multiplicities.

Let $D_*$ exceed the total number of different nonconstant affine
factors. Before choosing $M$, make $T$ and all raw gains divisible
by every odd prime at most $D_*$. Impose the same fixed divisibility
on the later source gains, and include those primes in $M$.
At these primes, $c\equiv1$, and the class $w\equiv1$ makes every
marked raw factor and every center factor a unit. At $p>D_*$,
primitivity makes each affine factor a nonzero polynomial modulo
$p$, with at most one root. Their union has fewer than $p$ roots.
This proves the local-unit hypothesis at every odd prime; the
prescribed odd dyadic class handles the prime two.

Constant centers are kept separate. For the four constant raw
positions, choose $\eta_j=B_0j$ for $1\ls j\ls4$, with $B_0$
divisible by $2,3$ and the fixed required factors. A common prime
of $1+\eta_ic$ and $1+\eta_jc$ would divide $B_0(i-j)$, hence
$B_0$, which is impossible. These centers are also coprime to $c$.
Their compatibility with the variable base and $L$, and the choice
of source translations making
\eqref{uni-constant-data} hold, are the separate constant-data
conditions of Proposition \ref{uni-two-scales}.

All menu lengths depend only on the layout. The raw numerical
choices precede the finite content enlargement of $M$, and source
gains can then exceed the fixed source coefficients.
For each fixed source solution the preceding root avoidance chooses
one of these fixed charts. Taking the product of their output
polynomials realizes the finite alternative without an additional
unknown, as in Remark \ref{arith-finite-alternative}.
\end{proof}

\begin{corollary}\label{uni-cofinal-coverage}
Assume the constant-data conditions
\eqref{uni-constant-data}, the raw and source dyadic conditions,
and the fixed menus of Lemma \ref{uni-finite-menus}.
The true source values and the two true raw multiplication modules
can be realized with all row phases in $|r_j|\ls s/4$ at cofinally
many first and second scales. Their ordinary and pure port classes
are compatible with the cubic reader of Lemma \ref{uni-cubic-reader}.
\end{corollary}

\begin{proof}
Apply Proposition \ref{uni-two-scales} with $g=cw$ and with $G$
containing every marked denominator with its required multiplicity.
For fixed $w$, all direct phases and centers are independent of $s$.
The marked source denominators have a factor $g$, and every marked
raw denominator is a nonconstant affine function of $w$ or a product
of two such functions. Thus all reciprocal slopes tend to zero as
$w$ tends to infinity. The same is true of $A_j/e_j(w)$ for a
nonconstant center.

Only a constant center partner has a nonvanishing limiting slope.
Submit its product in the order $e_jp_j=\tau_j$, so the three
window copies are copies of the center. The partner is not used
in an affine read. Choose $\eta_j>8A_j$ in the fixed raw menu.
Then, for $c>1$ we have
\[
 0<p_j=\frac{1+A_j(s-1)}{1+\eta_jc}
 \ls\frac{A_j}{1+\eta_jc}s<\frac{s}{8}.
\]
No raw constant input is given a reciprocal partner.
All other fixed affine-read multiples of reciprocal slopes tend to
zero with $w$. First take $w$ sufficiently large, then take $s$
sufficiently large in its permitted progression. This places every
row in $|r_j|\ls s/4$. The prescribed rowwise dyadic classes are
unaffected by the added odd-prime locks.

For the fast classes put $H=D_s$ and $d=D_g$.
The cubic reader has period $2s(H/d)^2$ and extends
$n\equiv g\pmod{2s}$. Its gcd with the row-zero main period
$2^{d_0+2}s$ is $2s$.
By \eqref{uni-scheduled-coprimalities} and strong divisibility,
every nonzero parent and every ordinary winding period has odd
part coprime to $sH$. Its gcd with the new period is therefore 2.
For a pure period $2^{f+2}sK_f(s)/T_{2^fg}$, the odd-index
ordinate $H$ is coprime to $K_f(s)$, so the gcd is $2s$.
The two residues agree there, both being $g$.
The remaining compatibilities are those already checked in
Theorem \ref{wire-compiler}. Hence all these classes have a common
fast lift, with no additional integer choice.
\end{proof}

\subsection{An exact free input}

We first record the local reading condition used at the row-zero
ordinate port. All indices occurring in the implementation below are
fixed multiples of row indices.

\begin{lemma}\label{uni-cubic-reader}
Let $A\equiv9\pmod{18}$, $A\gs3$, put $\Delta=A^2-1$, and write
$\lambda^j=T_j+\sqrt\Delta D_j$, where $\lambda=A+\sqrt\Delta$.
Let $s>0$ be odd, $\gcd(s,\Delta)=1$, let $g\mid s$ be a nonzero
signed divisor, and let $y$ be odd. Put $H=D_s$, $d=D_g$ and $L=H/d$.
Suppose that
\[
 S/2\equiv A\pmod{H^3},\qquad X=u_n(S),\qquad n=g+2sz.
\]
For any integer $c$, the condition
\begin{equation}\label{uni-cubic-test}
 H^3\mid X^3-d^3-H(D_y-cd)
\end{equation}
is soluble in $z$ if and only if
\begin{equation*}
 g\mid y\ \ \t{and}\ \  D_g\mid y/g-c.
\end{equation*}
When soluble, it specifies exactly one class of $z$ modulo $L^2$,
and hence one class of $n$ modulo $2sL^2$ extending
$n\equiv g\pmod{2s}$.
\end{lemma}

\begin{proof}
The odd-index identities give $\gcd(H,6\Delta)=1$ and
$\gcd(H,T_sT_g)=1$. Put $b=2T_sT_g$. Expanding the norm-one unit
$\lambda^{2sz}$ modulo $H^3$, for positive or negative $z$, gives
\[
 X\equiv D_n\equiv d+Hbz+2\Delta H^2dz^2\pmod{H^3}.
\]
Consequently \eqref{uni-cubic-test} is equivalent to
\[
 H^2\mid3d^2bz+H(6\Delta d^3+3db^2)z^2-(D_y-cd).
\]
It first requires $d^2\mid D_y-cd$. Strong divisibility then gives
$g\mid y$, including the immediate cases $g=\pm1$. Write $y=gu$;
$u$ is odd. The binomial expansion of $\lambda^{gu}$ and
$T_g^2=1+\Delta d^2$ give
\[
 D_{gu}\equiv ud\pmod{d^3}
\]
for every odd signed $u$. Thus $d^2\mid D_y-cd$ is equivalent to
$d\mid u-c$.

Under this condition put $b_0=(D_y-cd)/d^2$. Dividing the preceding
congruence by $d^2$ leaves
\[
 3bz+3L(b^2+2\Delta d^2)z^2\equiv b_0\pmod{L^2}.
\]
Since $\gcd(3b,L)=1$, there is a unique solution modulo $|L|$.
Replacing it by $z+Lt$ changes the left side modulo $L^2$ by $3bLt$,
so its lift modulo $L^2$ is also unique. This includes $|L|=1$.
\end{proof}

For a polynomial target $c=c(a)$, this test has a fixed polynomial
implementation. Add the port $H^4$ to the masked interpolation list,
and prescribe the linear measurement
\begin{equation}\label{uni-cubic-measurement}
 \mathcal L=H(D_{3g}-3D_g)+4\Delta H^2(D_y-c(a)D_g).
\end{equation}
The identity
\[
 D_{3g}=D_{4-3g}+2T_2D_{3g-2},\qquad
 D_{3g}-3D_g=4\Delta D_g^3
\]
uses two allowed copies $4-3g=1-3(g-1)$ and
$3g-2=1+3(g-1)$. If $F_0^{\rm port}$ is its masked measurement
factor, append
\begin{equation}\label{uni-cubic-compiled}
 H^4\mid4\Delta F_0^{\rm port}HX^3-E.
\end{equation}
Row zero is reserved for the gauge and has no ordinary port in the
original layout; $H^4$ is its only ordinate port here. The automatic
locks give $\gcd(s,\tau_i)=1$ for $i>0$, and the dyadic-order
separation makes $H$ coprime to all halftrace supports. Thus the
other support factors, and hence $4\Delta F_0^{\rm port}$, are
units modulo $H$. The fixed fourth power is included when choosing
the support degrees and window constants.
Substitution of \eqref{uni-cubic-measurement} into
\eqref{uni-cubic-compiled}, followed by cancellation of this unit
and one factor $H$, gives precisely \eqref{uni-cubic-test}.
The free input occurs only in the polynomial weight $c(a)$.
The extra port is positive and nonzero on the required branches, and
its compatibility with all other fast classes is included in the
strengthened two-scale construction above.

\begin{lemma}\label{uni-exact-input}
Use the raw modules
\[
 \operatorname{Mul}(g,u,y),\qquad\operatorname{Mul}(w,u,g),
\]
the cubic port with target $c(a)>0$, and a polynomial base
$A(a)>c(a)$ for $a\in\N$. Let the row-zero period be $Q\gs8$,
put $\gamma=1+Q/2$, and impose
\[
 T_0\equiv1\pmod Q\ \ \t{and}\ \  Q\mid X-\gamma.
\]
Every passing branch satisfies $u=c(a)$ and $y=c(a)g$.
\end{lemma}

\begin{proof}
The raw multiplication lemma gives $gu=y$ and $uw=g$. All these
phases are nonzero odd integers. Therefore $u\mid g$ and
$|u|\ls|g|$. The fast recurrence modulo $Q$ gives
$X\equiv n\pmod Q$, and the oriented row-zero class gives
$g\equiv n\equiv\gamma\pmod Q$. In particular $g\ne\pm1$ and
$|g|\gs3$.

For every $A\gs3$, the sequence $D_j-j$ is strictly increasing for
$j\gs3$. Moreover,
\[
 D_3-3=4A^2-4>c(a).
\]
It follows that
\[
 |u-c(a)|\ls|g|+c(a)<D_{|g|}=|D_g|.
\]
Lemma \ref{uni-cubic-reader} gives $D_g\mid u-c(a)$. The displayed
strict bound forces $u=c(a)$, and $gu=y$ gives the second assertion.
\end{proof}

\subsection{Uniform reduction and the number of unknowns}

\begin{proposition}\label{uni-uniform-reduction}
From any fixed $F\in\Z[a,Z_1,\ldots,Z_m]$ one can effectively
construct
\[
 P_F\in\Z[a,h,x,\ell,t]\ \ \t{and}\ \ 
 Q_F\in\Z[a,h,x,\ell,v,t]
\]
such that, for every $a\in\N$,
\begin{align*}
 &\exists\mathbf Z\in\N^m\ [F(a,\mathbf Z)=0]\\
 &\quad\iff\exists(h,x,\ell,t)\in\Z^3\times\N\
       [P_F(a,h,x,\ell,t)=0]\\
 &\quad\iff\exists(h,x,\ell,v,t)\in\Z^5\
       [Q_F(a,h,x,\ell,v,t)=0].
\end{align*}
\end{proposition}

\begin{proof}
We give the construction and both implications, including the order
of the constant choices. A constant source polynomial is immediate.
The source witnesses are nonnegative integers. For a nonconstant
source, apply the fixed arithmetic layout and exactness of Proposition
\ref{arith-direct-reduction} to the paired polynomial below. The
internal paired variables are signed integers and provide the free
translations needed for unitization.

Replace the input and every source coordinate by differences, and
use the fixed internal source
\begin{equation}\label{uni-paired-source}
 F(A^+-A^--1,Z_1^+-Z_1^-,\ldots,Z_m^+-Z_m^-).
\end{equation}
All these are internal arithmetic values. Reserve the usual promoted
inputs $X_i^\pm$, a normalized input row $y$, the two raw multiplication
modules, the cubic port, and all their centers and copies. The normalized
gauge has value $1$ and physical phase $g$. Couple the promoted input
pair to $y/g$ by two homogeneous three-position equations on physical
phases, which in normalized values read
\begin{equation}\label{uni-input-coupling}
 2b=X_0^++1,\qquad 2b=X_0^-+y/g.
\end{equation}
The value $b$ is unmarked. For every source coordinate introduce
unmarked normalized wires $\widehat X_i,b_i$ and impose
\[
 2b_i=X_i^++1,\qquad 2b_i=X_i^-+\widehat X_i
 \quad(1\ls i\ls m).
\]
They give $\widehat X_i=1+M(Z_i^+-Z_i^-)$. Their physical phases
are $\zeta_i=g\widehat X_i$. Apply Lemma
\ref{uni-positive-phase} to $g,\zeta_1,\ldots,\zeta_m$.
Reserve all these rows and the guards' binding copies in the layout.
Normalization ports are applied only to the designated source
arithmetic rows, including $\widehat X_i,b_i$. They are not applied
to the raw rows $u,w$, to positivity guards, or to the guards'
auxiliary copies. The guards also lie outside the reciprocal and
center lists.

The complete layout determines the row periods, all support depths,
the bounds for the numbers of affine factors, and the total degree
of the marked source values in the translating variables. Choose the
raw shift $T$, the constant $K$, all raw gain menus, and the four
constant gains first. The latter are
$\eta_j=B_0j$ for $1\ls j\ls4$, with a sufficiently large fixed
$B_0$ satisfying the divisibility requirements above. Choose the
final promotion step $M$ only afterwards. It contains every required
dyadic and small-prime factor, the primes of $V_0(0)$, and all the
nonzero fixed content integers arising from all candidates in the
raw menus. Increase its size so that $M>2T+2$, and set
\[
 c(a)=1+M(a+1)\ \ \t{and}\ \  E_c(c)=\prod_{j=1}^4(1+\eta_jc).
\]
The source arithmetic coefficients and source gain menus can now
be fixed. Their centers have constant term $1$ and introduce no
additional raw content conditions.

Choose the polynomial base and automatic slow locking polynomial
as above. In particular one may take
\begin{equation*}
 A(a)=A_{\rm seed}c(a)^2E_c(c(a))^2
          \bigl(1+18K_*(a+1)^2\bigr),
\end{equation*}
where $A_{\rm seed},K_*>0$ are fixed,
$A_{\rm seed}\equiv9\pmod{18}$,
$A_{\rm seed}\equiv1\pmod Q$, and $Q\mid K_*$.
The choices of $M$ and $B_0$ include $18Q$.
Thus $A\ge3$ at every integer input, $A>c>0$ on $\N$,
$A\equiv0\pmod{cE_c}$, and $cE_c$ is coprime to the effective
slow progression modulus. All these formulas have fixed exponents.

Use the automatic monic slow equation and its polynomial derived
coordinates $H,R$. Let $H_\star(a)$ be the fixed polynomial cutoff
from the uniform window lemma, and put
\begin{equation}\label{uni-final-sign}
\begin{gathered}
 A_\star=(H-H_\star(a))B^2
             -16E^2H^{2(\kappa-J)},\\ 
 E=X\sum_i V_iB_i-B\ell,\  \ X=2x+1.
\end{gathered}
\end{equation}
Program the fast trace with the whole-seed inverses. Choose its
fixed polynomial denominator $F_0(a)>0$ and use the monic fast
root equation. In the side tests use the integer-valued rational
coordinate $W/F_0(a)$; no factor $F_0(a)$ is attached to a test
modulus. The sign test on this coordinate has modulus $3$.
Require $Q\mid X-\gamma$, with $\gamma=1+Q/2$.

The rational-side version of the branch certificate, with no
ordered choices, has parameters $(a,h,x,\ell)$ and two monic roots.
Its single sign is $A_\star\gs0$. The denominator hypotheses hold
on every integral root trajectory and every complex branch at
integer parameters by the variable-base lemmas. It therefore gives
one polynomial in $(a,h,x,\ell,t)$, with $t\in\N$, for each fixed
menu chart.

\emph{Reverse implication.} A zero with $a\in\N$ yields an integral
root trajectory satisfying all tests. Formula \eqref{uni-final-sign}
gives $H\gs H_\star(a)>0$ and the required short window. The
automatic slow parameterization already has $R>0$, so
$(H,R)=(D_s,T_s)$ with $s>0$.

The programmed halftrace $T_0$ is an integer at least $A$ and is
$1$ modulo $3$. The monic fast equation makes $W/F_0$ an integer,
and $3\mid W/F_0-1$ selects the positive halftrace. Lemma
\ref{lem:pell-lucas} gives
\[
 X=u_n(2T_0),\qquad W/F_0=v_n(2T_0)/2
\]
for a signed nonzero integer $n$. Since $T_0\equiv1\pmod Q$,
the condition $Q\mid X-\gamma$ gives $n\equiv\gamma\pmod Q$.

The window proof applies to this signed index. Folding reduces $n$
modulo $2L_i$, and orientation is determined modulo $4L_i$;
both operations apply to every integer $n$. All size estimates
concern the absolute values of the centered row phases. The binding
and product formulas are identities of units, hence hold for signed
exponents. The ordinary, pure and cubic detector congruences also
hold for signed $n$. Thus the short window and all binding tests
recover the signed phases, and the normalization ports recover
the normalized source arithmetic. The raw square and multiplication
lemmas give $gu=y$ and $uw=g$. Lemma \ref{uni-exact-input} then
gives $y/g=c(a)$.

The original input congruences recover integer source coordinates
with $X_i^\pm=1+MZ_i^\pm$. From
\eqref{uni-input-coupling} we have
\[
 1+M(A^+-A^-)=y/g=1+M(a+1).
\]
Hence $A^+-A^--1=a$. The positivity guards give $g>0$ and
$\zeta_i>0$, so
\[
 1+M(Z_i^+-Z_i^-)=\zeta_i/g>0.
\]
The differences are integers and $M>0$; therefore
$Z_i^+-Z_i^-\gs0$ for every $i$. Exactness of the source arithmetic
applied to \eqref{uni-paired-source} now gives
$F(a,Z_1^+-Z_1^-,\ldots,Z_m^+-Z_m^-)=0$ with nonnegative source
witnesses.

\emph{Forward implication.} Fix $a\in\N$ and a source solution
$Z\in\N^m$. Set
\[
 A^+=t_0+a+1,\quad A^-=t_0,\qquad
 Z_i^+=t_i+Z_i,\quad Z_i^-=t_i.
\]
The new wires $\widehat X_i,b_i$ are unmarked, so the product of
marked reciprocal operands and its finite-field avoidance argument
are unchanged. The source unitization lemma permits the translating
integers $t_i$ to be chosen so that the product $V$ of the absolute
values of all marked normalized source values is coprime to
\[
 cE_cL\prod_{j=1}^4 D_{1+\eta_jc}.
\]
These are positive integers now that $a$ is fixed. Choose one chart
from the fixed menus whose center factors have the required
distinct rational roots. The verified content and finite-field
conditions allow the strengthened two-scale lemma to choose
arbitrarily large $w\equiv\gamma\pmod Q$ and cofinally many slow
scales $s$. Put
\[
 u=c(a),\qquad g=c(a)w,\qquad y=c(a)g,
\]
and fill every source and raw row by its specified true value.
All requested products and linear equations hold. Every marked
denominator divides $s$, and every center divides its parent.
The rowwise dyadic conditions hold. The bounds for reciprocal rows
and constant-center partners allow $w$, and then $s$, to be chosen
so that all original rows lie in $|r_i|\ls s/4$.
The gauge is positive, and $\widehat X_i=1+MZ_i\gs1$, so every
$\zeta_i=g\widehat X_i$ is positive and independent of $s$ after
$w$ has been fixed. Fill the positivity guards by
\eqref{uni-positive-guard}. Lemma \ref{uni-positive-phase} puts
these additional rows in $|r_i|\ls s/2-C_{\rm in}$ and preserves
the compatible oriented row classes.

At these scales, Corollary \ref{uni-cofinal-coverage} gives a common
fast class for the ordinary and pure tests and the cubic test, the
last being soluble because $u=c(a)$. Fix a sufficiently large
permitted scale and its true row tuple, and put
$E_0=\sum_iV_iB_iD_{r_i}$. Lemma \ref{uni-positive-phase}
makes $A_\star>0$ at this exact residual, with the guards included. Evaluate $T_0$ at
$(a,H,R,E_0)$ and choose a positive fast index in the common
class. Put
\[
 \begin{gathered}
 X=u_n(2T_0),\qquad x=(X-1)/2,\\
 \ell=\frac{X\sum_iV_iB_i-E_0}{B},\qquad
 W=F_0v_n(2T_0)/2.
 \end{gathered}
\]
The main congruences make $\ell$ integral and give $E=E_0$.
Thus the programmed trace at the completed tuple is the one used
to define $X$. The integral root trajectory passes all tests,
and the certificate supplies $t\in\N$.

\emph{Five integer unknowns.} Use the trace change of Lemma
\ref{uni-dyadic-and-five}, with
\[
 \mathcal U=24Q B\prod_\nu M_\nu\ \ \t{and}\ \
 N=1+4(4A_\star+2)\mathcal U^2(2v+1)^2,
\]
where the raw support list includes the cubic port $H^4$. Use the
monic fast root scaled by the same $F_0$, retain all previous side
tests with fast coordinate $W/F_0$, and append
$N^2\mid N(X^2+1)$. This construction imposes no inequality.

In the reverse direction, Lemma \ref{uni-dyadic-and-five} gives
$A_\star\gs0$, $H\gs H_\star(a)>0$, $R>0$, and $T'>1$.
It also gives a signed nonzero fast index in the required class
modulo $Q$. The signed-index argument above applies with $T'$
because every prescribed trace residue is preserved. The exact
tests therefore recover the same normalized source solution and
force its internal input to be $a$.

For the forward direction, choose the chart, the gauge and a
sufficiently large permitted slow scale as above, before choosing
any fast index. Fix its true row tuple, including the positivity
guards, and
\[
 E_0=\sum_iV_iB_iD_{r_i},
\]
with $A_\star>0$ at this residual. The slow data and $\mathcal U$
are now fixed. The constituent fast periods are
\[
 4L_i,\qquad
 \frac{2\tau D_\tau}{|D_e|},\qquad
 \frac{2^{f+2}sT_{2^fs}}{T_{2^fg}},\qquad
 2s\left(\frac{H}{D_g}\right)^2,
\]
for the main rows, ordinary ports, pure ports and cubic port,
respectively. Their local classes depend only on the fixed slow
data and row phases, provided the prescribed trace residues are
retained. They therefore do not depend on the eventual numerical
value of $T'$. Corollary \ref{uni-cofinal-coverage} gives their common
class $n\equiv n_0\pmod P$, where $P>0$ is the least common
multiple of these periods. The row-zero period includes $Q$, so
this class includes $n\equiv\gamma\pmod Q$.

Apply Proposition \ref{prop:positive-modulus} to the fixed integers
$A_\star>0$, $\mathcal U>0$ and $P$. It supplies an odd integer
$q_*$ and an integer $r$ such that
\[
 N=1+4(4A_\star+2)\mathcal U^2q_*^2,\qquad
 \gcd(N,P)=1,\qquad N\mid r^2+1.
\]
Put $v=(q_*-1)/2$. Evaluate $T_0$ at the fixed residual $E_0$,
and then set
\[
 T'=1+N(T_0-1).
\]
The Chinese remainder theorem supplies a positive integer $n$ with
\[
 n\equiv n_0\pmod P\ \ \t{and}\ \ n\equiv r\pmod N.
\]
Choose one such $n$ and put
\[
 \begin{gathered}
 X=u_n(2T'),\qquad x=(X-1)/2,\\
 \ell=\frac{X\sum_iV_iB_i-E_0}{B},\qquad
 W=F_0v_n(2T')/2.
 \end{gathered}
\]
The main classes give $X\equiv D_{r_i}\pmod{N_i}$, so $\ell$
is integral and the residual at the completed parameters is
exactly $E_0$. Thus $A_\star$, $N$ and $T'$ at this completed
tuple agree with the values used to construct it. All previous
tests pass because their trace residues and local fast classes
were preserved. Finally, $T'\equiv1\pmod N$ and
\eqref{eq:index-cong} give
\[
 X=u_n(2T')\equiv u_n(2)=n\equiv r\pmod N.
\]
Hence $N\mid X^2+1$, which is the appended test. The auxiliary
integer $r$ is used only to prove existence of the fast index;
it is not a coordinate of the output polynomial.

Apply the unsigned form of Lemma \ref{uni-rational-certificate}
with parameters $(a,h,x,\ell,v)$ and the same two monic roots
$Y,W$. It adds one unrestricted integer $t$. Lemma
\ref{uni-dyadic-and-five} verifies the denominator conditions
on every integer parameter specialization, before recovering any
sign. Thus the output has exactly five integer witnesses
$h,x,\ell,v,t$. All coefficient operations use fixed exponents.
The positive-modulus proposition is used only to obtain a forward
witness and requires no height bound in constructing this
polynomial.

Finally take the product over the finite list of charts, separately
on the two witness domains. Each factor is an integer polynomial
in the displayed free input and witnesses. Every choice of layout,
gain, support index, clearing exponent and certificate exponent
was made from the fixed source polynomial. Parameter-dependent
Lucas periods and finite prime sets were used only to prove
existence of witnesses. They do not occur as exponents or
additional coefficients chosen after specializing $a$.
All side conditions used here are divisibilities. For each chart,
use the effective polynomial root bound of Lemma
\ref{uni-rational-certificate} and the rank-four norm certificate
of Lemma \ref{uni-rank-four-norm}. The finite products are the
two fixed polynomials asserted in the proposition.
\end{proof}

\begin{proposition}\label{uni-positive-witnesses}
For $P_F$ in Proposition \ref{uni-uniform-reduction} and every $a\in\N$, we have
\begin{align*}
 &\exists\mathbf Z\in\N^m\ [F(a,\mathbf Z)=0]\\
 &\quad\iff\exists(h,x,\ell,t)\in(\zp)^4\
       [P_F(a,h,x,\ell,t)=0]\\
 &\quad\iff\exists(h,x,\ell,t)\in\N^4\
       [P_F(a,h,x,\ell,t)=0].
\end{align*}
\end{proposition}

\begin{proof}
The constant source case is immediate.  Otherwise only the forward
implication requires verification.  In the forward
construction of Proposition \ref{uni-uniform-reduction}, choose the
permitted slow scale $s>1$ sufficiently large.  In the notation of
Lemma \ref{uni-slow-parameter}, its positive index $j=(s-1)/C$ gives
$h=D_j/V>0$.  At fixed input and chart, the weight asymptotics in
\eqref{lw-weight-limit}, as extended in Lemma
\ref{uni-polynomial-window}, give $V_i>0$ for every row.  Every main
support is positive, so $B_i>0$ and
\[
 Z_0:=\sum_iV_iB_i>0.
\]
Fix this slow data and its true residual $E_0$.  The programmed
halftrace $T_0$ is now fixed.  The common fast class contains
arbitrarily large positive indices $n$, and $u_n(2T_0)$ tends to
infinity along this class.  Choose $n$ so that
$X=u_n(2T_0)>1$ and $XZ_0>E_0$.  The construction then gives
\[
 x=(X-1)/2>0\ \ \t{and}\ \ 
 \ell=(XZ_0-E_0)/B>0.
\]
Both are integers by the main congruences.  The terminal sign is
positive at the chosen true residual, so the terminal value supplied
by Lemma \ref{uni-rational-certificate} is a positive integer $t$.
Thus one chart polynomial vanishes at a positive quadruple, and the
product over all charts vanishes at the same quadruple.  The reverse
implication is already part of Proposition
\ref{uni-uniform-reduction}, since $\N^4\se\Z^3\times\N$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{Th1.1}]
By the Diophantine representation theorem \cite{M70}, there is a
fixed polynomial $F\in\Z[a,Z_1,\ldots,Z_m]$ such that, for every
$a\in\N$ we have
\[
 a\in\Acal\iff\exists\mathbf Z\in\N^m\ [F(a,\mathbf Z)=0].
\]
Let $P_F$ and $Q_F$ be the two polynomials supplied by Proposition
\ref{uni-uniform-reduction}, and put
\[
 \begin{aligned}
 P_{\Acal}(a,w,x,y,z)&=P_F(a,w,x,y,z),\\
 Q_{\Acal}(a,w,x,y,z,t)&=Q_F(a,w,x,y,z,t).
 \end{aligned}
\]
The mixed-domain equivalence in that proposition gives
\[
 a\in\Acal
 \iff\exists(w,x,y,z)\in\Z^3\times\N\
 [P_{\Acal}(a,w,x,y,z)=0],
\]
which proves \eqref{eq:nonnegative-four}.

For the five-integer representation, the same proposition gives
\[
 a\in\Acal
 \iff\exists(w,x,y,z,t)\in\Z^5\
 [Q_{\Acal}(a,w,x,y,z,t)=0],
\]
which proves \eqref{QA}. The unsigned certificate used in its
five-integer construction leaves the terminal variable $t$
unrestricted. Thus the witnesses are exactly the five integers
$w,x,y,z,t$. Both polynomials are fixed before specializing the
free input $a$.

Moreover, Proposition \ref{uni-positive-witnesses} shows that the
same $P_{\Acal}$ also represents $\Acal$ on $\N^4$, with positive
witnesses whenever a zero exists.
\end{proof}

\noindent{\bf Use of AI}. The first version of the 4-unknown solution to HTP on natural numbers was generated by the second-named author using an OpenAI model through Peking University's Pharos system, and was later checked, reorganized, and strengthened by the first-named author. This laid the foundation of this paper. The second-named author was motivated by two things: first, a recent talk in his joint Arakelov geometry seminar with Xinyi Yuan on the recent proof that the integers are Diophantine over the rationals; and second, learning that the first-named author had recently solved the 8-unknown case (see \cite{S-few}). Out of curiosity, he asked the AI whether the number of unknowns could be reduced and this finally led to $4$ unknowns for HTP over $\mathbb N$.


\begin{thebibliography}{99}


\bibitem{CH20}
Y.~Cao and Z.~Huang,
\emph{Arithmetic purity of strong approximation for semi-simple simply connected groups},
Compos. Math. \textbf{156} (2020), 2628--2649.

\bibitem {C80} N. Cutland, {\it Computability: An Introduction to Recursive Function Theory}, Cambridge Univ. Press, Cambridge, 1980.

\bibitem{DPR}
M.~Davis, H.~Putnam and J.~Robinson,
\emph{The decision problem for exponential Diophantine equations},
Ann.\ of Math. (2) \textbf{74} (1961), 425--436.

\bibitem {J82} J. P. Jones,  {\it Universal Diophantine equation},
 J. Symbolic Logic 47 (1982), 549--571.


\bibitem{M70}
Y.~Matiyasevich,
\emph{Enumerable sets are Diophantine},
Dokl. Akad. Nauk SSSR \textbf{191} (1970), 279--282;
English translation, Soviet Math. Dokl. \textbf{11} (1970), 354--357.

\bibitem {M77}  Y. Matiyasevich, {\it Some purely mathematical results inspired by mathematical logic},
in: Logic, Foundations of Mathematics and Computability Theory
(London, Ont., 1975). Reidel, Dordrecht, 1977, Part I, 121--127.

\bibitem {M81} Y. Matiyasevich,  {\it Primes are nonnegative values of a polynomial in 10 variables}.
 J. Soviet Math. {\bf 15} (1981), 33--44.
 
\bibitem {MS} Y. Matiyasevich and Z.-W. Sun, {\it Undecidability on Diophantine equations over $\mathbb Z[i]$ with 20 unknowns}, J. Number Theory {\bf 290} (2027), 210--219.

\bibitem {MPR} A. B. Matos, L. Paolini, L. Roversi,
{\it The fixed point problem of a simple reversible language},
Theoret. Comput. Sci. {\bf 813} (2020), 143--154.

\bibitem {N96} M. B. Nathanson, Additive Number Theory: The
Classical Bases, Grad. Texts in Math., vol. 164,
New York: Springer, 1996.

\bibitem {P69} H. Putnam, {\it An unsolvable problem in number theory},
 J. Symbolic Logic {\bf 25} (1960), 220--232.

 \bibitem{RGK}   J. Richter-Gebert, U. H. Kortenkamp,
 {\it  Complexity issues in dynamic geometry},
in: Foundations of Computational Mathematics (Hong Kong, 2000),
World Sci., New Jersey, 2002, pp.\, 355--404.

\bibitem{Sun92}
Z.-W.~Sun,
\emph{Reduction of unknowns in Diophantine representations},
Sci. China Ser. A \textbf{35} (1992), no.~3, 257--269.

\bibitem {S92b} Z.-W. Sun, {\it  A new relation-combining theorem and its application},
 Z. Math. Logik Grundlag. Math. {\bf 38} (1992), 209--212.


\bibitem{Sun21}
Z.-W.~Sun,
\emph{Further results on Hilbert's tenth problem},
Sci. China Math. \textbf{64} (2021), no.~2, 281--306.


\bibitem{S24}
Z.-W. Sun,
Fibonacci Numbers and Hilbert's Tenth Problem,
Harbin Institute of Technology Press, Harbin, 2024.

\bibitem{S-few} Z.-W.~Sun,
\emph{On Hilbert's tenth problem over the integers with few unknowns},
arXiv:2609.01594, 2026.

\bibitem {T85} S. P. Tung,  {\it On weak number theories},
 Japan. J. Math. (N.S.) {\bf 11} (1985), 203--232.

\end{thebibliography}
 \end{document}